\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{edgeink}{RGB}{24,58,86}
\definecolor{accentink}{RGB}{166,65,17}
\definecolor{cylinderink}{RGB}{21,106,104}
\tikzset{
  diagram/.style={draw=edgeink,line width=.85pt,line join=round,
    line cap=round,every node/.style={font=\small}},
  vertex/.style={circle,fill=edgeink,inner sep=1.75pt},
  port mark/.style={circle,fill=accentink,inner sep=2.5pt}
}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newcommand{\papertitle}{Equivalent Large Deviation Problems for Lee--Yang Zeros and Local Statistics of Random Cubic Graphs}
\hypersetup{pdfauthor={Yusuke Watanabe},pdftitle={\papertitle}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{inputthm}[theorem]{Input}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{{\mathbb R}}
\newcommand{\Z}{{\mathbb Z}}
\newcommand{\N}{{\mathbb N}}
\newcommand{\C}{{\mathbb C}}
\newcommand{\E}{{\mathbb E}}
\renewcommand{\P}{{\mathbb P}}
\newcommand{\T}{{\mathbb T}}
\newcommand{\D}{{\mathbb D}}
\newcommand{\Sym}{{\mathfrak S}}
\newcommand{\Fr}{{F}}
\newcommand{\cX}{{\mathcal X}}
\newcommand{\cG}{{\mathcal G}}
\newcommand{\cP}{{\mathcal P}}
\newcommand{\cR}{{\mathcal R}}
\newcommand{\cU}{{\mathcal U}}
\newcommand{\cW}{{\mathcal W}}
\newcommand{\cV}{{\mathcal V}}

\newcommand{\bx}{{\mathbf x}}
\newcommand{\bsigma}{{\boldsymbol\sigma}}
\newcommand{\bpi}{{\boldsymbol\pi}}
\newcommand{\one}{{\mathbf 1}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Sub}{\operatorname{Sub}}

\newcommand{\dom}{\operatorname{dom}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\pfull}[1]{[\![#1]\!]}
\newcommand{\sdim}{s}
\newcommand{\lsdim}{\underline{s}}

\title{{\small Statistical Mechanics on the Space of Graph Covers, III}\\[6pt]Equivalent Large Deviation Problems for Lee--Yang Zeros\\and Local Statistics of Random Cubic Graphs}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $H$ be a uniformly random labelled $M$-sheeted cover of a finite
connected simple graph with positive Ising couplings. The empirical
measure of its Lee--Yang zeros converges to a limit determined by the
universal covering tree. Does it satisfy a large deviation principle
at speed $\log(M!)$ for every base and every choice of couplings?

We prove that this question is equivalent to three open problems.
Do the upper and lower counting exponents for pairs of permutations
agree at every attainable local law? Do the upper and lower sofic
dimensions agree for every sofic probability-measure-preserving
equivalence relation generated by finitely many automorphisms?
Does the empirical distribution of rooted neighbourhoods in a uniform
labelled simple cubic graph satisfy a large deviation principle at
speed $n\log n$? The equivalences persist if a single positive Ising
coupling is fixed across all edges and all bases.

We identify the permutation exponents with sofic dimensions by marking
the vertices independently and moving the root. To pass from two
permutations to a cubic graph, we replace each point by a unit of
$104$ vertices and bound the multiplicity of approximate encodings.
We prove the large deviation principle for bases of cycle rank one
and equality of the permutation exponents when short cycles form
finite blocks. A counterexample would force polynomial gaps in the
sizes of good approximations.

For rectangular tori we compute the probability of mixtures of the
tree, cylinder and torus zero measures to orders $M\log M$ and $M$.
Four Fourier coefficients at one low temperature suffice. If we also
observe the zero measure at the weak coupling used to weight covers,
even the best choice of a real power of the partition function leaves
a positive cost at scale $M\log M$ for every strictly positive mixture.

\end{abstract}

\begingroup
\fontsize{10}{11.5}\selectfont
\let\contentsgap\addvspace
\renewcommand{\addvspace}[1]{\contentsgap{.4em}}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
\label{sec:intro}

A finite connected simple graph $G$ with positive couplings has, for every $M$, a
uniformly random labelled $M$-sheeted cover $H$, obtained by placing an
independent uniform permutation of the sheets on every edge.  Each cover is
again a ferromagnetic Ising model, so by the Lee--Yang theorem
\cite{leeYang1952lattice} the zeros of its partition function in the
activity $z=e^{2h}$ lie on the unit circle.  Their empirical measure $\nu_H$
converges to a measure $\nu_\infty$ determined by the universal cover tree,
and leaving any fixed neighbourhood of $\nu_\infty$ requires linearly
many short cycles. For a base containing a cycle, any open set meeting
the attainable measures and with closure avoiding $\nu_\infty$ therefore
has probability $\exp(-\Theta(M\log M))$ (Proposition~\ref{prop:speed}).  The natural question is whether these
probabilities have exponential rates: \emph{does $\nu_H$ satisfy a large
deviation principle (LDP) at speed $\log M!$?}

\subsection{A first example}

When $G$ has a single cycle the answer is complete.  After relabelling the
sheets along a spanning tree there is one uniform permutation, and the
components of $H$ correspond to its cycles: a cycle of length $j$ produces
the unique connected $j$-sheeted cover $H_j$, with zero measure $\nu_j$.

\begin{maintheorem}[Cycle rank one; Theorem~\ref{thm:rank-one}]
\label{thm:A-rank-one}
Let $G$ have cycle rank one and fix $0<J_e<\infty$ on each edge.
Then $\nu_H$ satisfies an LDP at speed $s_M=\log(M!)$ with good rate
\[
 I(\nu)=\min\Big\{\sum_{j\ge1}\frac{x_j}{j}:x_j\ge0,\ \sum_jx_j\le1,\
 \nu=\nu_\infty+\sum_jx_j(\nu_j-\nu_\infty)\Big\},
\]
where $\min\varnothing=+\infty$.
\end{maintheorem}

Here $x_j$ is the fraction of sheets in components with $j$ sheets, and
$x_j/j$ is the cost of producing $x_jM/j$ cycles of length $j$ in a uniform
permutation. The remaining mass $1-\sum_jx_j$ represents sheets in
components whose sizes tend to infinity.

Theorem~\ref{thm:rank-one} also computes the corresponding Laplace limit.
At activity $z>0$, let $g>g'>0$ be the eigenvalues of the transfer
matrix around the cycle for the activity polynomial $P_H$
in~\eqref{eq:activity}. For every real $\lambda$,
\[
 \lim_{M\to\infty}\frac{1}{s_M}\log\E_0 P_H(z)^{\lambda s_M/M}
 =\lambda\log g+\big(\lambda\log(1+g'/g)-1\big)_+ .
\]
The change of slope occurs when the gain from a fixed point pays its
unit cost. At higher cycle rank a single permutation no longer classifies
the components. We must study several permutations together.

\subsection{The main theorem}

Let $\cX_r$ be the closure of the set of local laws of finite $r$-tuples of
permutations (the co-sofic invariant random subgroups of the free group
$\Fr_r$; Section~\ref{sec:local-laws}).  For $\nu\in\cX_r$ let $h^+(\nu)$
and $h^-(\nu)$ be the upper and lower exponential growth rates, at scale
$\log M!$, of the number of tuples in $\Sym_M^r$ whose local law lies in a
small neighbourhood of $\nu$ (Definition~\ref{def:h}).  Consider:

\begin{itemize}[leftmargin=3.2em]
\item[$(\mathrm Z)$] for every finite connected simple base and all
positive couplings, $\nu_H$ satisfies an LDP at speed $\log M!$;
\item[$(\mathrm P)$] $h^+(\nu)=h^-(\nu)$ for every $\nu\in\cX_2$;
\item[$(\mathrm R)$] every sofic probability-measure-preserving (pmp) equivalence relation generated by
finitely many measure-preserving automorphisms is approximation regular,
i.e.\ its upper and lower sofic dimensions agree
\cite[Definition~2.12]{dykemaKerrPichot2012sofic};
\item[$(\mathrm G)$] for a uniform simple cubic graph on $n$ labelled
vertices ($n$ even), the empirical distribution of rooted neighbourhoods
satisfies an LDP at speed $n\log n$.
\end{itemize}

Write $(\mathrm Z_{G,J})$ for the assertion about a given base and its
couplings, $(\mathrm P_r)$ for the permutation statement on $\cX_r$ and
$(\mathrm G_d)$ for the graph statement in degree $d$, with $n>d$ and
$nd$ even.  Thus $(\mathrm P)=(\mathrm P_2)$ and $(\mathrm G)=(\mathrm G_3)$.

\begin{maintheorem}[Theorem~\ref{thm:main-proof}]\label{thm:main}
The four statements $(\mathrm Z)$, $(\mathrm P)$, $(\mathrm R)$ and
$(\mathrm G)$ are equivalent.  The following three assertions are also
equivalent to $(\mathrm Z)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(\mathrm Z_J)$ holds for a single fixed $J>0$, common to all edges
of all bases.
\item $(\mathrm P_r)$ holds for all integers $r\ge1$.
\item $(\mathrm G_d)$ holds for all integers $d\ge3$.
\end{enumerate}
\end{maintheorem}

In (ii) any one fixed $r\ge2$ suffices, whereas $(\mathrm P_1)$ holds
unconditionally (Proposition~\ref{prop:two-permutations} and the discussion
following it).  In (iii) the converse uses degree three.  We do not
assert that a single prescribed degree $d>3$ suffices.

We do not know whether the four statements are true.
Table~\ref{tab:arrows} lists for each
implication the sizes along which limits are taken and the multiplicity of
the coding.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
implication & sizes & multiplicity of the coding\\
\midrule
$(\mathrm Z_J)\Rightarrow(\mathrm P_r)$ & same $M$ & one defect-free extension per tuple\\
$(\mathrm P_r)\Rightarrow(\mathrm Z_{G,J})$ & same $M$ & contraction for a base of cycle rank $r$\\
$(\mathrm P_2)\Rightarrow(\mathrm P_r)$ & $N=(r+2)m$ & $(dm)!/m!$ marked partitions, $d=r+2$\\
$(\mathrm P_r)\Rightarrow(\mathrm P_2)$, $r\ge2$ & same $M$ & $(M!)^{r-2}$ extensions of each pair\\
$(\mathrm P)\Leftrightarrow(\mathrm R)$ & all $M$; $N=3m+l$ for colours & $N!/(m!\,l!)$; colourings $K^M=e^{o(s_M)}$\\
$(\mathrm P)\Rightarrow(\mathrm G_d)$ & all $n$ with $nd$ even & edge colourings: between $1$ and $(2d-1)^{dn/2}$\\
$(\mathrm G)\Rightarrow(\mathrm P)$ & $n=104M$ & numberings of squares $M!$, gadgets $e^{O(n)}$\\
\bottomrule
\end{tabular}
\caption{Sizes and multiplicities in the proof of Theorem~\ref{thm:main}.}
\label{tab:arrows}
\end{table}

\subsection{The question of Dykema, Kerr and Pichot}

Sofic dimension counts sofic approximations of a measured equivalence
relation at scale $d\log d$, taking a $\limsup$ for the upper and a
$\liminf$ for the lower dimension \cite{dkp2011orbit,dykemaKerrPichot2012sofic,grahamPichot2013free}.
Dykema, Kerr and Pichot proved that the value on a finite dynamical
generating set is an invariant of the relation, and that treeable ergodic
relations are regular; in \cite[Remark~2.9]{dkp2011orbit} they note that
they know no finite generating set that is not regular.

\begin{maintheorem}[Corollary~\ref{cor:DKP}]\label{thm:B-DKP}
$(\mathrm Z)$ holds if and only if every finite dynamical generating set of
every ergodic pmp equivalence relation is regular.  Thus the large deviation
problem for Lee--Yang zeros over all bases is equivalent to the question of
Dykema, Kerr and Pichot, for dynamical generating sets of ergodic relations.
\end{maintheorem}

The bridge is an exact identity: for every $\nu\in\cX_r$,
$h^\pm(\nu)$ equal the upper and lower sofic dimensions of the relation
obtained by moving the root of a $\nu$-random Schreier graph whose vertices
carry independent uniform marks (Theorem~\ref{thm:h-equals-s}).

\subsection{Exact codings and unconditional results}

\begin{maintheorem}\label{thm:C-codings}
The following hold without any hypothesis.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $h^+(\nu)=\sdim(\cR_\nu)$ and $h^-(\nu)=\lsdim(\cR_\nu)$ (Theorem~\ref{thm:h-equals-s}),
and for a relation generated by finitely many automorphisms the dimensions
are the infima of the exponents of its finitely coloured local laws
(Proposition~\ref{prop:colourings}).
\item A coloured local law $\eta$ is coded by an uncoloured one with
$h^\pm(\widehat\eta)=\frac23+\frac13h^\pm(\eta)$
(Proposition~\ref{prop:colour-coding}).
\item There is a continuous map $\Psi$ from two-permutation laws to laws of
simple cubic graphs such that
\[
 a^\pm_{3,104}(\Psi\nu)=1+\frac{h^\pm(\nu)-1}{104}
 \qquad\text{(Theorem~\ref{thm:cubic-gadget}).}
\]
Here $a^\pm_{3,104}$ are the upper and lower counting exponents for
labelled simple cubic graphs in shrinking neighbourhoods of the given
law, normalized by $\log(n!)$ along $n=104M$.
\item If, for every $\ell$, the edge-sharing clusters of cycles of length at
most $\ell$ at the root are almost surely finite, then
$h^+=h^-=r-\sup_\ell D_\ell$, an explicit density of cycle rank
(Theorem~\ref{thm:blocks}); laws of subexponential growth satisfy
$h^\pm=1-\E[1/|C|]$ (Proposition~\ref{prop:slow-growth}).
\item If $(\mathrm P)$ fails, there is an ergodic counterexample of exponential
growth.  It has $1\le h^-<h^+<2$ and, for some fixed $\ell$, the root
belongs with positive probability to an infinite edge-sharing cluster of
cycles of length at most $\ell$.  Its good approximating sizes have
polynomial gaps (Propositions~\ref{prop:ergodic}, \ref{prop:slow-growth}
and~\ref{prop:size-gap}, and Theorem~\ref{thm:blocks}).
\end{enumerate}
\end{maintheorem}

To see the two terms in (iii), replace each of the $M$ points by a
unit of $104$ vertices. Labelling the output contributes $n!$ choices,
and forgetting the numbering of the units divides by $M!$, up to a
factor $e^{O(n)}$. Thus the exponent for exact codes comes from
\[
 \frac{\log |S|+s_n-s_M}{s_n}
 =1+\frac{s_M}{s_n}\left(\frac{\log |S|}{s_M}-1\right),
 \qquad \frac{s_M}{s_n}\longrightarrow\frac1{104},
\]
where $S$ is the relabelling-invariant set of input pairs.
The key step in Section~\ref{sec:P-G} is to control the additional
graphs whose local statistics only approximate those of a code.

\subsection{Computable costs}

\emph{From the tree to the base.}
For a base of cycle rank $r\ge2$, consider the target
$x\nu_G+(1-x)\nu_\infty$ simultaneously at all positive couplings.
In the shrinking neighbourhoods of Theorem~\ref{thm:segment} its
probability is $\exp(-rxM\log M+Mg(x)+o(M))$. We prove the lower
bound directly. The upper bound uses the wiring count of
Part~I \cite{watanabe2026partI}.

\emph{A second coordinate on the torus.}
On $G=C_u\square C_v$ with $5\le u\le v$, put $T=uv$ and introduce
the short cylinder $C_u\square\Z$. Give the tree, cylinder and base
weights $1-x$, $x-y$ and $y$, respectively, where $0\le y\le x\le1$.
Four Fourier coefficients of the zero measure at one low temperature
control the wiring defects (Proposition~\ref{prop:Ystar}).
The closed-square count of Part~II \cite{watanabe2026partII} then
gives a cost of $(Tx+y)M\log M$ and an explicit correction of order $M$
(Theorem~\ref{thm:triangle}).

\emph{Can weighting the covers remove this cost?}
Select covers with probability proportional to a real power of $Z_H$
at a sufficiently weak coupling and a fixed real field. If the
observation includes the zero measure at this coupling within
$M^{-\kappa}$ in the metric of Section~\ref{sec:segment}, for sufficiently
small $\kappa>0$, it determines the pressure per sheet to $o(1/\log M)$,
even at zero field. Theorem~\ref{thm:selection} computes the optimal
cost to both orders. Even after mixing over all powers, the leading
cost is positive whenever all three weights are positive.

\subsection{Relation to existing results}

\emph{Local large deviations.}  Bordenave and Caputo
\cite{bordenaveCaputo2016neighborhood} and Baldasso, Pereira and Reis
\cite{baldassoPereiraReis2026marked} prove LDPs at speed $n$ for empirical
neighbourhood distributions of sparse random graphs.  At that speed every
law that is not tree-like (in particular every deviation considered here)
has infinite rate.  Statement $(\mathrm G)$ concerns the next scale
$n\log n$.  On that scale, van der Hoorn, Lippner and Mossel
\cite{vanDerHoorn2021triangles} determine the leading cost of many
triangles in random regular graphs; for cubic graphs the probability of at
least $cn$ triangles, for fixed $0<c<1$, is $\exp(-(\frac{3c}4+o(1))n\log n)$.  This is one
functional; $(\mathrm G)$ asks for the full principle.

\emph{Sofic entropy and free entropy.}  Counting all models of a structure,
rather than models over a fixed approximation, goes back to Voiculescu's
free entropy; Shlyakhtenko \cite{shlyakhtenko1999microstates} defined a
microstate free dimension for equivalence relations generated by finitely
many automorphisms and compared it with cost, and Dykema, Kerr and Pichot
\cite{dkp2011orbit,dykemaKerrPichot2012sofic} defined sofic dimension.  The
exponents $h^\pm$ count labelled tuples of permutations at scale
$M\log M$; Theorem~\ref{thm:h-equals-s} identifies them with sofic
dimensions.  When $h=r$ (free actions), the next scale $M$ carries Bowen's
$f$-invariant, which is expressed through the expected number of good
colourings over uniformly random permutations
\cite{bowen2010fInvariant}; Shriver \cite{shriver2023typical} studies typical
sofic entropy over random sofic approximations.  Sofic equivalence relations
were introduced by Elek and Lippner \cite{elekLippner2009sofic}, and entropy
for sofic groupoids by Bowen \cite{bowen2012soficGroupoids}.

\emph{Approximability.}  The two papers
\cite{bowenEtAl2024subgroup,bowenChapmanVidick2025undecidability}
give a negative answer to the Aldous--Lyons question via invariant
random subgroups of free groups that are not co-sofic. For the relation
to permutation stability see \cite{beckerLubotzkyThom2018stability}.  Our problem is different: within
$\cX_r$ it asks whether the counts of approximations have exponential rates.

\emph{Zeros.}  Large deviations for zeros of random polynomials with
independent coefficients \cite{ghoshZeitouni2015zeros} concern a different
randomness and speed.  Benjamini--Schramm continuity of root moments of graph
polynomials is due to Csikv\'ari and Frenkel \cite{csikvariFrenkel2015moments}
and Ab\'ert and Hubai \cite{abertHubai2013chromatic}; for the Ising activity
polynomial we compute the moments directly.

\subsection{Reading order}

Section~\ref{sec:setting} fixes notation and proves two general lemmas: an
LDP on a compact space is equivalent to equality of local upper and lower
exponents, and, for affine observables of permutations, to convergence of
linear Laplace functionals. The route to Theorem~\ref{thm:main} starts
with the affine map from local laws to zero measures in
Proposition~\ref{prop:affine-map} of Section~\ref{sec:zeros}.
Section~\ref{sec:Z-P} uses it to prove
$(\mathrm Z)\Leftrightarrow(\mathrm P)$ and reduces tuples to pairs
in Proposition~\ref{prop:two-permutations}. Using this reduction,
Section~\ref{sec:P-R} proves
$(\mathrm P)\Leftrightarrow(\mathrm R)$ and Section~\ref{sec:P-G}
proves $(\mathrm P)\Leftrightarrow(\mathrm G)$.
Section~\ref{sec:partial}
contains the unconditional results and Section~\ref{sec:examples} the
examples; neither is used in the proof of Theorem~\ref{thm:main}.
Appendix~\ref{app:relations} treats relations and computability.
Appendix~\ref{app:free} describes the limiting measure using free probability.
Appendix~\ref{app:triangle} proves the four-coefficient test and the
counting and selection formulas for the torus in Section~\ref{sec:examples}.

\begin{samepage}
\paragraph{Scope of the Lean formalization.}
The companion library (Lean and Mathlib v4.37.0) proves the circle
theorem and Theorem~\ref{thm:A-rank-one} in continuous test coordinates,
deriving the limit from connected cyclic covers. It also verifies the
joint fixed-point calculation in replica coordinates and counts exact
encodings of tuples, colours and cubic graphs. The identification with
the universal tree, the transfer-matrix formula in Theorem~\ref{thm:rank-one},
the repair of approximate codes and the full equivalence in
Theorem~\ref{thm:main} remain outside the formalization. The tagged
version lists the declarations and their hypotheses.
\begin{center}
\url{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.2.0}
\end{center}
\end{samepage}

\section{Setting and preliminaries}
\label{sec:setting}

Throughout, $s_M=\log M!$; we use $s_M=M\log M-M+O(\log M)$ and, for
fixed $\alpha>0$, $s_{\lfloor\alpha M\rfloor}/s_M\to\alpha$.  A large
deviation principle (LDP) at speed $s_M$ is the same as an LDP at speed
$M\log M$ with the same rate function.

\subsection{Covers, the Ising activity polynomial and Lee--Yang zeros}
\label{sec:covers}

A \emph{base} is a finite connected simple graph $G=(V,E)$ with $n=|V|$
vertices and cycle rank $r=|E|-n+1$.  We orient every edge once.  For
$\bpi=(\pi_e)_{e\in E}\in\Sym_M^{E}$ the \emph{labelled $M$-sheeted cover}
$H=H(\bpi)$ has vertex set $V\times[M]$ and, for every edge $e=(u,v)$ and
every $i\in[M]$, an edge between $(u,i)$ and $(v,\pi_e(i))$.  The
covering projection is $\pi:H\to G$, $\pi(v,i)=v$. The graph $H$ may
be disconnected.
Under the \emph{uniform law} $\P_0$ the permutations $\pi_e$ are independent
and uniform.  We write $N=nM=|V(H)|$.

\paragraph{Alignment along a spanning tree.}
Fix a spanning tree $T_G$ of $G$ and enumerate the $r$ edges outside $T_G$
as $f_1,\dots,f_r$.  Relabelling each fibre $\{v\}\times[M]$ by the
composite of the tree permutations along the path from a fixed root is an
isomorphism of covers after which all tree edges carry the identity.  The
remaining permutations $\bsigma=(\sigma_1,\dots,\sigma_r)$, carried by
$f_1,\dots,f_r$, are independent and uniform under $\P_0$, and the map
$\bpi\mapsto\bsigma$ is $(M!)^{n-1}$-to-one.  Every quantity below that is
invariant under isomorphism of covers is therefore a function of
$\bsigma\in\Sym_M^r$; we write $H_{\bsigma}$ for the aligned cover.

\paragraph{Couplings and the activity polynomial.}
Each edge $e$ of $G$ carries a ferromagnetic coupling $0<J_e<\infty$, lifted
to all edges above it, and we put $a_e=e^{-2J_e}\in(0,1)$.  For a finite
graph $H$ with lifted couplings let
\begin{equation}\label{eq:activity}
  P_H(z)=\sum_{S\subseteq V(H)} z^{|S|}\prod_{e\in\partial S}a_e ,
\end{equation}
where $\partial S$ is the set of edges with exactly one endpoint in $S$.
With zero background field and a common external field $h\in\R$,
\[
  Z_H(J,h)=\sum_{\sigma\in\{\pm1\}^{V(H)}}
     \exp\Big(\sum_{xy\in E(H)}J_{xy}\sigma_x\sigma_y+h\sum_x\sigma_x\Big)
   =e^{\sum_{E(H)}J_e-hN}\,P_H(e^{2h}),
\]
since $S$ is the set of plus spins.  Thus $P_H$ is normalized by the
all-minus configuration: $P_H(0)=1$, $P_H$ is monic of degree $N$, and spin
reversal gives $z^NP_H(1/z)=P_H(z)$.

\begin{theorem}[Lee--Yang circle theorem {\cite{leeYang1952lattice}}]
\label{thm:lee-yang}
For every finite graph $H$ with couplings $0<J_e<\infty$, all zeros of $P_H$
lie on the unit circle $\T$.  More generally, the multi-affine polynomial
$P_H(\bx)=\sum_S\prod_{x\in S}x_x\prod_{e\in\partial S}a_e$ does not vanish
on the open polydisc $\D^{V(H)}$.
\end{theorem}

The multivariate form follows from the single-edge polynomials
$1+a(x+y)+xy$ by Asano contraction \cite{asano1970leeYang}; see
\cite[Appendix~A]{ruelle2010characterization} for a modern account.  For
completeness we recall the two-line argument in the proof of
Lemma~\ref{lem:coefficient-bound}.

\begin{definition}[Zero measure]
For a cover $H$ we let
\[
   \nu_H=\frac1N\sum_{\zeta:\,P_H(\zeta)=0}\delta_\zeta\in\cP(\T)
\]
be the empirical measure of the zeros counted with multiplicity.  It is
invariant under complex conjugation.  We equip $\cP(\T)$ with the weak
topology.
\end{definition}

Since $P_H(0)=1$ and all zeros lie on $\T$, for $|z|<1$
\begin{equation}\label{eq:log-coefficients}
  \log P_H(z)=\sum_{\zeta}\log(1-z/\zeta)
  =-\sum_{j\ge1}\frac{z^j}{j}\sum_\zeta\zeta^{-j},
  \qquad
  \int\zeta^{-j}\,d\nu_H(\zeta)=-\frac{j}{N}\,[z^j]\log P_H(z).
\end{equation}
The measure $\nu_H$ is determined by these moments.

\begin{definition}[Statement $(\mathrm Z)$]\label{def:Z}
For a base $G$ and couplings $J\in(0,\infty)^E$ we say that
\emph{$(\mathrm Z_{G,J})$ holds} if, under $\P_0$, the law of $\nu_H$
satisfies an LDP on $\cP(\T)$ at speed $s_M$.  Statement $(\mathrm Z)$
asserts $(\mathrm Z_{G,J})$ for every base $G$ and every
$J\in(0,\infty)^E$; statement $(\mathrm Z_J)$, for a fixed $J>0$, asserts
$(\mathrm Z_{G,J\one})$ for every base $G$ with all couplings equal to $J$.
\end{definition}

That $s_M$ is the correct speed is shown in Proposition~\ref{prop:speed}:
every open set meeting the closure of the set of zero measures of finite
covers has probability at least $(M!)^{-r}$, while every closed set avoiding
the limiting measure has probability $\exp(-\Omega(s_M))$.

\subsection{Permutation tuples and their local laws}
\label{sec:local-laws}

Let $\Fr_r$ be the free group on letters $1,\dots,r$.  For
$\bsigma\in\Sym_M^r$ and $w\in\Fr_r$, $w(\bsigma)\in\Sym_M$ is the
corresponding product.  For a finite set $W\subset\Fr_r$ put
\[
  t_W(\bsigma)=\frac1M\,\#\{x\in[M]:\ w(\bsigma)x=x\ \text{for all }w\in W\},
  \qquad t_\varnothing=1,
\]
and $\mathrm T(\bsigma)=(t_W(\bsigma))_W\in[0,1]^{\cW}$, where $\cW$ is the
countable set of finite subsets of $\Fr_r$.

\begin{definition}[Local laws]\label{def:Xr}
$\cX_r$ is the closure in the product topology of
$\{\mathrm T(\bsigma):M\ge1,\ \bsigma\in\Sym_M^r\}$.  Its elements are
called \emph{(approximable) local laws}.
\end{definition}

\paragraph{Schreier graphs and invariant random subgroups.}
The tuple $\bsigma$ defines the Schreier graph on $[M]$ with an arrow
$x\to\sigma_ix$ of colour $i$ for every $x$ and $i$.  The rooted
isomorphism class of the component of $x$ is encoded by the stabilizer
$\mathrm{Stab}_{\bsigma}(x)=\{w:w(\bsigma)x=x\}\in\Sub(\Fr_r)$, and
$U(\bsigma)=M^{-1}\sum_x\delta_{\mathrm{Stab}_{\bsigma}(x)}$ is the
\emph{empirical local law}.  Since
$t_W=U(\{\Gamma:\Gamma\supseteq W\})$ and the sets
$\{\Gamma:W\subseteq\Gamma,\ W'\cap\Gamma=\varnothing\}$ form a
$\cap$-stable basis of clopen sets of the compact space $\Sub(\Fr_r)$,
inclusion--exclusion identifies $\cX_r$ homeomorphically with the weak
closure of $\{U(\bsigma)\}$ in $\cP(\Sub(\Fr_r))$.  Its elements are
conjugation-invariant, i.e.\ invariant random subgroups; in the terminology
of \cite{beckerLubotzkyThom2018stability} $\cX_r$ is the set of
\emph{co-sofic} invariant random subgroups of $\Fr_r$.  In graph language $\nu\in\cX_r$ is a
rooted Schreier law obtained as a local limit of finite tuples with a
uniform root. It is invariant under moving the root along the arrows.
We require finite approximability throughout.  We freely pass between the
coordinates $t_W$, rooted Schreier graphs, and subgroups.  Frequencies of fixed-radius balls, retaining or forgetting
the arrow colours, are finite linear combinations of the $t_W$.
Additional vertex marks require the corresponding marked statistics.

\paragraph{Disjoint unions.}
For $\bsigma\in\Sym_{M_1}^r$ and $\bsigma'\in\Sym_{M_2}^r$ the disjoint union
satisfies
$\mathrm T(\bsigma\sqcup\bsigma')=(M_1\mathrm T(\bsigma)+M_2\mathrm T(\bsigma'))/(M_1+M_2)$.
In particular $\cX_r$ is convex.

\begin{lemma}[Approximation at all sizes]\label{lem:all-sizes}
Let $\nu\in\cX_r$ and let $\cU\ni\nu$ be open.  There are an open
$\cU'\ni\nu$ and $M_0$ such that for every $M\ge M_0$ some
$\bsigma\in\Sym_M^r$ has $\mathrm T(\bsigma)\in\cU'\subseteq\cU$.
\end{lemma}

\begin{proof}
A basic neighbourhood constrains finitely many coordinates to within
$\epsilon$.  Choose $\bsigma_0\in\Sym_{M_1}^r$ with these coordinates within
$\epsilon/2$, and for $M=kM_1+j$, $0\le j<M_1$, take $k$ copies of
$\bsigma_0$ and $j$ common fixed points.  Each coordinate moves by at most
$M_1/M<\epsilon/2$ once $M$ is large.
\end{proof}

\subsection{Counting exponents}
\label{sec:exponents}

\begin{definition}[Upper and lower exponents]\label{def:h}
For $\nu\in[0,1]^{\cW}$ let
\begin{gather*}
  h^{+}(\nu)=\inf_{\cU\ni\nu}\limsup_{M\to\infty}
    \frac{\log\#\{\bsigma\in\Sym_M^r:\mathrm T(\bsigma)\in\cU\}}{s_M},
  \\
  h^{-}(\nu)=\inf_{\cU\ni\nu}\liminf_{M\to\infty}
    \frac{\log\#\{\bsigma\in\Sym_M^r:\mathrm T(\bsigma)\in\cU\}}{s_M},
\end{gather*}
the infima over open neighbourhoods, with $\log0=-\infty$.
Statement $(\mathrm P_r)$ asserts $h^+(\nu)=h^-(\nu)$ for every
$\nu\in\cX_r$; statement $(\mathrm P)$ is $(\mathrm P_2)$.
\end{definition}

By Lemma~\ref{lem:all-sizes}, $0\le h^-\le h^+\le r$ on $\cX_r$, and both
are $-\infty$ off $\cX_r$.  Since $\P_0(\mathrm T(\bsigma)\in\cU)=
\#\{\cdots\}/(M!)^r$, the quantity $r-h^\pm$ is the corresponding upper or
lower local rate of the probability.  We count labelled tuples; division by
the simultaneous conjugation action of $\Sym_M$ is never performed
implicitly.  The function $h^+$ is upper semicontinuous: if $\cU$ is open
and $\nu'\in\cU$ then $h^+(\nu')$ is at most the $\limsup$ attached to
$\cU$.

\begin{lemma}[Blocks]\label{lem:blocks}
Let $M=M_1+\dots+M_k$.  The probability that a uniform $\bsigma\in\Sym_M^r$
preserves a fixed partition of $[M]$ into blocks of sizes $M_1,\dots,M_k$
equals $(\prod_iM_i!/M!)^r=\exp(-O(M))$, and conditionally the restrictions
to the blocks are independent and uniform.  Consequently, for
$\nu_1,\nu_2\in\cX_r$ and $p\in[0,1]$,
\[
  h^-(p\nu_1+(1-p)\nu_2)\ \ge\ p\,h^-(\nu_1)+(1-p)\,h^-(\nu_2).
\]
\end{lemma}

\begin{proof}
The first two statements are immediate, and $\log\binom{M}{M_1,\dots,M_k}
=O(M)$ for fixed $k$.  For the inequality take $M_1=\lfloor pM\rfloor$,
$M_2=M-M_1$; the tuples that preserve $[M_1]$ and whose restrictions lie in
small neighbourhoods of $\nu_1$, $\nu_2$ have local law in a prescribed
neighbourhood of $p\nu_1+(1-p)\nu_2$, and $s_{M_i}/s_M\to p,1-p$.
\end{proof}

\subsection{Large deviations on compact spaces}
\label{sec:ldp-compact}

The following local characterization of an LDP on a compact metric space is
standard (compare \cite[\S4.1]{demboZeitouni1998}); we include the short
proof because it is used for three different families of measures.

\begin{lemma}\label{lem:ldp-compact}
Let $Y$ be a compact metric space, $\mu_M\in\cP(Y)$ and $s_M\to\infty$.
Put
\[
 \ell^{+}(y)=\inf_{\cU\ni y}\limsup_M\frac{\log\mu_M(\cU)}{s_M},\qquad
 \ell^{-}(y)=\inf_{\cU\ni y}\liminf_M\frac{\log\mu_M(\cU)}{s_M}.
\]
Then $(\mu_M)$ satisfies an LDP at speed $s_M$ if and only if
$\ell^+=\ell^-$ on $Y$.  In that case the (good) rate function is
$I=-\ell^+$, and the same LDP holds along every subsequence of $M$.
\end{lemma}

\begin{proof}
Suppose $\ell^+=\ell^-$.  The function $\ell^+$ is upper semicontinuous, so
$I=-\ell^+$ is lower semicontinuous and, $Y$ being compact, good.  For a
closed $F$ and $\epsilon>0$ cover $F$ by finitely many open sets $\cU_y$,
$y\in F$, with $\limsup s_M^{-1}\log\mu_M(\cU_y)\le\ell^+(y)+\epsilon$;
this gives the upper bound $-\inf_FI+\epsilon$.  For an open $G\ni y$,
$\liminf s_M^{-1}\log\mu_M(G)\ge\ell^-(y)=-I(y)$.  Conversely, let the LDP
hold with rate $I$.  For $y\in Y$ and $\epsilon>0$ lower semicontinuity gives
an open ball $\cU\ni y$ with $\inf_{\overline{\cU}}I\ge I(y)-\epsilon$, so
$\ell^+(y)\le-I(y)+\epsilon$, while every open $\cU\ni y$ has
$\liminf s_M^{-1}\log\mu_M(\cU)\ge-I(y)$.  Hence
$\ell^+\le-I\le\ell^-\le\ell^+$.  The last assertion follows because
$\limsup$ decreases and $\liminf$ increases along subsequences.
\end{proof}

Applied to the law of $\mathrm T(\bsigma)$ on the compact set $\cX_r$
(whose complement in $[0,1]^{\cW}$ is never charged), $\ell^\pm=h^\pm-r$.

\begin{corollary}\label{cor:P-iff-LDP}
$(\mathrm P_r)$ holds if and only if, for uniform $\bsigma\in\Sym_M^r$, the
empirical local law $\mathrm T(\bsigma)$ satisfies an LDP on $\cX_r$ at
speed $s_M$.  The rate function is then $r-h$, where $h=h^+=h^-$.
\end{corollary}

\subsection{Laplace functionals of affine observables}
\label{sec:laplace}

An LDP on a compact set implies, by Varadhan's lemma, that the normalized
logarithmic Laplace transform of every continuous function converges.  For
the observables of this paper the converse holds for \emph{linear}
functionals, because disjoint unions make the set of attainable values
convex at no cost on the scale $s_M$.

\begin{lemma}[Linear Laplace functionals determine the LDP]
\label{lem:gartner-ellis}
Let $A:\cX_r\to[-1,1]^{\N}$ be continuous and affine (for the convex
structure of disjoint unions), let $\bsigma$ be uniform in $\Sym_M^r$ and
$Y_M=A(\mathrm T(\bsigma))$.  The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Y_M$ satisfies an LDP on $[-1,1]^{\N}$ (product topology) at speed
$s_M$.
\item For every finitely supported $\theta\in\R^{(\N)}$ the limit
$\Lambda(\theta)=\lim_M s_M^{-1}\log\E\exp\big(s_M\langle\theta,Y_M\rangle\big)$
exists.
\end{enumerate}
In that case the rate function is $\Lambda^*$, it is convex, it is at most
$r$ on $A(\cX_r)$ and $+\infty$ elsewhere.
\end{lemma}

\begin{proof}
(i)$\Rightarrow$(ii) is Varadhan's lemma \cite[Theorem~4.3.1]{demboZeitouni1998}, the
functional being bounded and continuous.

(ii)$\Rightarrow$(i).  Fix $k$ and let $Y^k_M\in\R^k$ be the first $k$
coordinates; they range in the compact convex set $K_k$, the projection of
$A(\cX_r)$.  The function $\Lambda_k=\Lambda|_{\R^k}$ is finite and convex.
The upper bound for closed sets with rate $\Lambda_k^*$ is the usual
exponential Chebyshev argument together with compactness.  For the lower
bound we proceed in three steps.

(a) \emph{Exposed points.}  If $\Lambda_k$ is differentiable at $\theta$
with gradient $y$, then $\liminf s_M^{-1}\log\P(Y^k_M\in B(y,\epsilon))\ge
-\Lambda_k^*(y)$ for every $\epsilon>0$: tilting by
$\exp(s_M\langle\theta,\cdot\rangle)$ and applying the upper bound to the
tilted laws (whose limiting log-Laplace transform is
$\Lambda_k(\theta+\cdot)-\Lambda_k(\theta)$), these concentrate near $y$,
as in the proof of the G\"artner--Ellis theorem
\cite[\S2.3]{demboZeitouni1998}.

(b) \emph{Convex combinations.}  Let $y=\sum_{i=1}^m\alpha_iy_i$ with
$\alpha_i>0$, $\sum\alpha_i=1$ and $y_i$ as in (a).  Split $[M]$ into blocks
of sizes $M_i$ with $M_i/M\to\alpha_i$.  By Lemma~\ref{lem:blocks}, at cost
$\exp(-O(M))=\exp(-o(s_M))$ the tuple preserves the blocks and the
restrictions are independent and uniform; since $A$ and $\mathrm T$ are
affine, $Y^k_M=\sum_i(M_i/M)Y^{k,(i)}_{M_i}$.  As $s_{M_i}/s_M\to\alpha_i$,
$\liminf s_M^{-1}\log\P(Y^k_M\in B(y,2\epsilon))\ge-\sum_i\alpha_i
\Lambda_k^*(y_i)$.

(c) \emph{All points.}  The differentiability points of $\Lambda_k$ are dense
\cite[Theorem~25.5]{rockafellar1970convex}; if $\theta_j\to\theta$ are such
points and $y_j=\nabla\Lambda_k(\theta_j)\in K_k$, then
$\Lambda_k(\theta)=\lim_j(\langle\theta_j,y_j\rangle-\Lambda_k^*(y_j))$.
Hence the function equal to $\Lambda_k^*$ at gradients and $+\infty$
elsewhere has conjugate $\Lambda_k$, so the closure of the
convex hull of its epigraph is the epigraph of $\Lambda_k^*$, by
biconjugation. Consequently every $(y,c)$ with $c>\Lambda_k^*(y)$ can
be approximated by points $(\sum_i\alpha_i y_i,\sum_i\alpha_i c_i)$,
where the $y_i$ are gradients and $c_i\ge\Lambda_k^*(y_i)$. Choose the
first coordinate inside the prescribed open neighbourhood of $y$.
Part (b) bounds the cost there by $\sum_i\alpha_i\Lambda_k^*(y_i)
\le\sum_i\alpha_i c_i$. Letting the approximation error tend to zero
and then $c\downarrow\Lambda_k^*(y)$ proves the lower bound.

Thus $Y^k_M$ satisfies the LDP with rate $\Lambda_k^*$, and the
Dawson--G\"artner theorem \cite[Theorem~4.6.1]{demboZeitouni1998} gives (i)
with rate $\sup_k\Lambda_k^*\circ p_k=\Lambda^*$.  Every point of
$A(\cX_r)$ has, for all large $M$, some $\bsigma$ in each of its
neighbourhoods (Lemma~\ref{lem:all-sizes}), hence probability at least
$(M!)^{-r}$, so $\Lambda^*\le r$ there; off the compact set $A(\cX_r)$ the
rate is $+\infty$.
\end{proof}

The identity map ($A=\mathrm T$ composed with an enumeration of $\cW$) and
the zero measure of a fixed base (Proposition~\ref{prop:affine-map}) are the
two cases used below.

\subsection{Sofic dimension and approximation regularity}
\label{sec:sofic-def}

Let $(X,\mu)$ be a standard probability space and $\cR\subseteq X\times X$ a
discrete probability-measure-preserving (pmp) equivalence relation.  Its
\emph{pseudo full group} $\pfull{\cR}$ consists of the partial
measure-preserving isomorphisms $\phi:\dom\phi\to\ran\phi$ whose graph lies in
$\cR$, modulo null sets; it is an inverse semigroup with trace
$\tau(\phi)=\mu\{x\in\dom\phi:\phi(x)=x\}$ and distance
$|\phi-\psi|$, the measure of the set where $\phi$ and $\psi$ differ
(including points in exactly one domain).  The model on $d$ points is the
inverse semigroup $\pfull{d}$ of partial permutations of $[d]$ with the
normalized counting measure.

For finite $F\subseteq\pfull{\cR}$, $n\in\N$ and $\delta>0$, let
$\mathrm{SA}(F,n,\delta,d)$ be the set of unital maps
$\phi:\pfull{\cR}\to\pfull{d}$ such that
$|\phi(s_1\cdots s_k)-\phi(s_1)\cdots\phi(s_k)|<\delta$ and
$|\tau(\phi(s))-\tau(s)|<\delta$ for all products of at most $n$ elements of
$F\cup F^{-1}\cup\{1\}$.  For finite $E\subseteq\pfull{\cR}$ write
$|\mathrm{SA}(F,n,\delta,d)|_E$ for the number of distinct restrictions to $E$.
Following \cite[Definitions~2.2--2.3]{dykemaKerrPichot2012sofic} and
\cite[Definitions~3 and~6]{grahamPichot2013free},
\[
 \sdim(\cR)=\sup_E\ \inf_{F,n,\delta}\ \limsup_{d\to\infty}
   \frac{\log|\mathrm{SA}(F,n,\delta,d)|_E}{d\log d},
\]
with $E,F$ finite, and $\lsdim(\cR)$ is defined with $\liminf$; a
$\limsup$ (resp.\ $\liminf$) of $\log0$ is $-\infty$.  The relation is
\emph{sofic} if for each $F,n,\delta$ there exists a $d$ with
$\mathrm{SA}(F,n,\delta,d)\ne\varnothing$
\cite{elekLippner2009sofic}; otherwise both dimensions are $-\infty$.

\begin{definition}[{\cite[Definition~2.12]{dykemaKerrPichot2012sofic}}]
\label{def:approx-regular}
$\cR$ is \emph{approximation regular} if $\sdim(\cR)=\lsdim(\cR)$.
(This is called $s$-regularity in \cite[Definition~7]{grahamPichot2013free};
for a finite set $F$ the corresponding notion is regularity of $F$ in
\cite[Definition~2.8]{dkp2011orbit}.)
\end{definition}

\paragraph{Comparison with the linear tests.}\label{par:linear-tests}
For clarity we give the conversion to the linear maps used in
\cite[\S2, pp.~5--6]{dykemaKerrPichot2012sofic}.  For partial permutation
matrices the squared normalized Hilbert--Schmidt distance lies between
the Hamming distance and twice that distance, by counting differing
columns.  A linear test containing the identity thus gives our test on
the prescribed finite list, after replacing the almost full-trace image
of the identity by the identity and defining the map arbitrarily off
the list.  The error tends to zero with the test tolerance.

For the reverse conversion, fix the finite list of partial maps to be
observed or tested, including all required words and the identity.
Partition the union of their graphs into the non-null atoms of the
finite Boolean algebra they generate there.  Each atom is the graph of
a partial isomorphism.  Include in our test these atoms, their inverses,
their domain and range projections, zero, and the products below.
As the tolerance tends to zero the images preserve inverses up to
vanishing Hamming error, by testing $aa^{-1}a=a$ and its reverse
\cite[Lemma~3.1(8)]{dkp2011orbit}.  In particular domain and range
projections agree up to vanishing error with those of the images,
and the image of zero has negligible domain by idempotence and trace.
Two atoms in the same listed map have disjoint domains and disjoint
ranges.  The corresponding products of projections have image close
to zero.  Delete the exceptional arrows from the atom images for all
such pairs at once.  For every listed map $s$, the remaining images
of its atoms have a disjoint union close to the original image of $s$:
on each atom $a$ this follows from $sa^{-1}a=a$, and the domain
measures add up by the trace tests on the projections.

The indicators of the atoms are linearly independent since their graph
supports are disjoint.  Assigning them the trimmed matrices and extending
linearly, then extending to the full linear span by a vector space basis,
gives a linear map sending every listed word to a partial permutation.
Its multiplicativity and trace errors tend to zero.  For a fixed finite
observation set $E$ both conversions change the restriction count by at
most a Hamming ball factor $2^{|E|d}(d+1)^{\epsilon |E|d}$, for any
$\epsilon>0$ once the input tolerance is small enough.  Taking the
upper or lower exponent, then $\epsilon\downarrow0$, proves equality
for both dimensions and also equivalence of existence of models.

\begin{definition}[Statement $(\mathrm R)$]\label{def:R}
Statement $(\mathrm R)$ asserts: every sofic discrete pmp equivalence
relation on a standard probability space that is generated (as an
equivalence relation) by finitely many measure-preserving automorphisms is
approximation regular.
\end{definition}

\paragraph{The marked root relation of a local law.}
Let $\nu\in\cX_r$.  Let $\Omega_r$ be the space of rooted Schreier graphs of
$r$ letters whose vertices carry marks in $[0,1]$, up to rooted isomorphism
preserving colours and marks, and let $\hat\nu$ be the law obtained from
$\nu$ by attaching independent uniform marks.  Almost surely all marks are
distinct, so distinct vertices give distinct points of $\Omega_r$.  The
letter $i$ acts by moving the root along its outgoing arrow of colour $i$;
by root-invariance of $\nu$ and the conditional independence of the marks,
these maps $T_1,\dots,T_r$ are measure-preserving automorphisms of
$(\Omega_r,\hat\nu)$.  The equivalence relation $\cR_\nu$ they generate is
the \emph{marked root relation} of $\nu$.  A word $w$ fixes a point exactly
when $w$ returns the root to itself, so the joint fixed-point frequencies of
$(T_1,\dots,T_r)$ are those of $\nu$.  This is the construction of a
graphing from a unimodular limit with independent labels; compare
\cite{hatamiLovaszSzegedy2014limits}.  For a normal subgroup
$\nu=\delta_N$, $\cR_\nu$ is the orbit relation of the Bernoulli action of
$\Fr_r/N$, not the (trivial) orbit relation of the conjugation action on
$\Sub(\Fr_r)$.

\subsection{Random regular graphs}
\label{sec:regular-graphs}

For $d\ge3$ let $\cG_{n,d}$ be the set of simple $d$-regular graphs on the
vertex set $[n]$, for $nd$ even and $n>d$; disconnected graphs are allowed.
Let $\cG^\bullet_d$ be the compact metrizable space of rooted connected
graphs of maximum degree at most $d$ up to rooted isomorphism, with the
local topology, and for $\Gamma\in\cG_{n,d}$ let
$L(\Gamma)=n^{-1}\sum_{v}\delta_{[\Gamma(v),v]}\in\cP(\cG^\bullet_d)$, where
$\Gamma(v)$ is the component of $v$; the vertex labels are forgotten.  For
$\mu\in\cP(\cG^\bullet_d)$ put
\[
 a_d^{\pm}(\mu)=\inf_{\cU\ni\mu}\ \mathop{\mathrm{Lim}^{\pm}}_{n}
     \frac{\log\#\{\Gamma\in\cG_{n,d}:L(\Gamma)\in\cU\}}{s_n},
\]
where $\mathrm{Lim}^+=\limsup$, $\mathrm{Lim}^-=\liminf$ and $n$ runs over
admissible sizes.

\begin{lemma}\label{lem:count-regular}
$\log|\cG_{n,d}|=\tfrac d2\,s_n+O_d(n)$ over admissible $n$.
\end{lemma}

\begin{proof}
The upper bound is the number $(dn-1)!!$ of perfect matchings of $dn$
half-edges.  For even $n$, place $d$ independent bijections between two
halves of $[n]$; the expected number of pairs of coinciding edges is
$\binom d2$, so for at least half of the $((n/2)!)^d$ choices at most
$O_d(1)$ edges are lost when multiple edges are merged; a merged graph
arises from at most $(2^d)^{dn/2}=e^{O_d(n)}$ choices (record for each of
its edges the set of bijections containing it), and the completion
of Lemma~\ref{lem:completion} below restores $d$-regularity with
$n^{O_d(1)}$-to-one changes.  For odd $n$ (so $d$ even) put a $K_{d+1}$ on
$d+1$ vertices and use the even case for the rest.  Precise asymptotics are
classical \cite{bollobas1980probabilistic}.
\end{proof}

Hence $\P(L(\Gamma)\in\cU)$ for uniform $\Gamma\in\cG_{n,d}$ has upper and
lower local rates $d/2-a_d^\pm$.

\begin{definition}[Statement $(\mathrm G)$]\label{def:G}
$(\mathrm G_d)$ asserts that for uniform $\Gamma\in\cG_{n,d}$ the empirical
local law $L(\Gamma)$ satisfies an LDP on $\cP(\cG^\bullet_d)$ at speed
$s_n$ (equivalently $n\log n$) over all admissible $n$.  Statement
$(\mathrm G)$ is $(\mathrm G_3)$: $n$ even, $n\ge4$.
\end{definition}

By Lemma~\ref{lem:ldp-compact}, $(\mathrm G_d)$ is equivalent to
$a_d^+=a_d^-$ on $\cP(\cG^\bullet_d)$, the rate being $d/2-a_d$.

\section{Lee--Yang zeros as local observables}
\label{sec:zeros}

This section shows that for a fixed base the zero measure is a continuous
affine image of the local law of the aligned permutations, identifies the
correct speed, and rewrites the Laplace functionals of $\nu_H$ as mixed
moments of the partition function at real activities.  A quantitative
one-point test closes the section; it is not used in the proof of the
equivalence theorem.

\subsection{A uniform bound on logarithmic coefficients}

For a finite graph $B$ with $b$ vertices and couplings $a_e\in(0,1)$, and a
cover $H$ of $B$, let $P_H(\bx)$, $\bx=(x_v)_{v\in V(B)}$, be the activity
polynomial in which every lift of $v$ carries the variable $x_v$, and
\[
  c_\alpha(H)=M^{-1}[\bx^\alpha]\log P_H(\bx),\qquad \alpha\in\N^{V(B)}\setminus\{0\}.
\]

\begin{lemma}\label{lem:coefficient-bound}
$|c_\alpha(H)|\le b/|\alpha|$ for every cover $H$ of $B$ and every
$\alpha\ne0$.
\end{lemma}

\begin{proof}
First, $P_H$ does not vanish on the open polydisc (Theorem~\ref{thm:lee-yang}).
We recall the argument.  Give the two ends of every edge separate variables;
the edge factor $1+a(x+y)+xy$ is non-zero for $|x|,|y|<1$ because
$|a+x|<|1+ax|$.  To identify two variables of a polynomial
$A+Bx+Cy+Dxy$ that is non-zero on the polydisc, replace it by $A+Dz$; fixing
the other variables, the one-variable polynomial obtained at $x=y$ shows
$|A|\ge|D|$ and $A\ne0$, so $A+Dz$ is non-zero for $|z|<1$.  Repeating this
contraction at every vertex yields $P_H$ (an isolated vertex contributes
$1+x$).  Now fix $u\in\T^{V(B)}$.  The polynomial $t\mapsto P_H(tu)$ has
degree at most $bM$, value $1$ at $0$, and all roots in $|t|\ge1$, so the
$k$-th coefficient of its logarithm is bounded by $bM/k$.  Extracting
$[\bx^\alpha]$ by integration over $u\in\T^{V(B)}$ gives the claim.
\end{proof}

\subsection{Locality and the affine map}

\begin{proposition}[Zero measure as an affine image of the local law]
\label{prop:affine-map}
Fix a base $G$ with $r\ge0$, a spanning tree, and couplings $J$.  There is a
continuous affine map $\Phi=\Phi_{G,J}:\cX_r\to\cP(\T)$ such that
$\nu_{H_{\bsigma}}=\Phi(\mathrm T(\bsigma))$ for every $M$ and every
$\bsigma\in\Sym_M^r$. For every $j\ge1$ the moment
$\int\zeta^{-j}\,d\Phi(\xi)(\zeta)$ is a finite linear combination
of the joint fixed-point coordinates $t_W(\xi)$ of the local law
$\xi\in\cX_r$.
\end{proposition}

\begin{proof}
We use only the finite-graph identities and bounds of
Lemma~\ref{lem:shares-general}(a)--(c) below, which are independent of
the limiting law. By \eqref{eq:log-coefficients} it suffices to treat
$M^{-1}[z^j]\log P_H(z)$ for $j\ge1$. Let $\rho_x(z)$ be the occupation
probability of $x$ at common activity $z$. Part (a) gives
\[
 \frac1M[z^j]\log P_H(z)=\frac1{jM}\sum_{x\in V(H)}[z^j]\rho_x(z).
\]
Each summand has modulus at most one and depends only on the rooted
ball of radius $j$ with its couplings, by (b) and (c).
After alignment, the ball of radius $j$ around $(v,i)$, together with its
projection, is determined by which words of length at most $2j+1$ in the
non-tree letters, read along closed walks of $G$ based at $v$, fix $i$.
Hence $M^{-1}[z^j]\log P_{H_{\bsigma}}$ is a finite linear combination of the
$t_W(\bsigma)$, with coefficients depending on $(G,J,j)$ only.  The same
linear combinations define moments on $\cX_r$; they are limits of moments of
probability measures on the compact set $\T$, which are determined by their
moments, so $\Phi$ is well defined, affine and continuous.
\end{proof}

\begin{remark}
The coefficients in Proposition~\ref{prop:affine-map} are computed directly
from the expansion; we do not use general results on graph polynomials.
For polynomials of exponential type, Benjamini--Schramm continuity of root
moments is proved in \cite[Theorem~1.10]{csikvariFrenkel2015moments}, and
\cite{abertHubai2013chromatic} treats chromatic roots; there the
convergence of moments need not determine a limiting planar measure, whereas
here all roots lie on $\T$.
\end{remark}

\begin{proposition}[Speed]\label{prop:speed}
Let $\nu_\infty=\Phi(\delta_{\{1\}})$ be the zero measure of the universal
cover tree (the image of the free local law).  For every base $G$ with
$r\ge1$ and couplings $J$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every open set meeting $\Phi(\cX_r)$ has probability at least
$(M!)^{-r}$ for all large $M$;
\item every closed set not containing $\nu_\infty$ has probability
$\exp(-\Omega(s_M))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) follows from Lemma~\ref{lem:all-sizes}.  For (ii), let $k_R(H)$ be the
least number of edges of $H$ meeting all simple cycles of length at most
$R$.  Then $\P_0(k_R\ge k)\le e^{O_{G,R}(M)}M^{-k}$: in a minimal cutting
set every edge lies on a short cycle avoiding the other cut edges; choose
which inputs of which permutations are hidden ($2^{|E|M}$ choices); after
exposing the rest, each hidden image lies in a ball of bounded radius, so
for $k_e$ hidden inputs over edge $e$ the missing images are
uniformly matched to those inputs. Thus the conditional probability
is at most $C_R^{\sum k_e}/\prod_e k_e!$, and
$\sum_e\log k_e!\ge(\sum k_e)\log M-O(M)$.  If $\nu_H$ is outside a fixed
neighbourhood of $\nu_\infty$, then $k_R\ge\delta M$ for some fixed $R$ and
$\delta>0$: otherwise there would be covers with $k_R/M\to0$ for every $R$,
hence with a vanishing fraction of non-tree balls of every fixed radius, and
their zero measures converge to $\nu_\infty$ by
Proposition~\ref{prop:affine-map} (the moments of $\nu_\infty$ are those of
the tree law).
\end{proof}

\subsection{Mixed moments at real activities}

\begin{proposition}\label{prop:mixed-moments}
For a base $G$ and couplings $J$, $(\mathrm Z_{G,J})$ holds if and only if,
for all finite families of distinct $0<z_i<1$ and real $\lambda_i$, the
limit
\begin{equation}\label{eq:mixed-moments}
 \lim_{M\to\infty}\frac1{s_M}\log\E_0\prod_i P_H(z_i)^{\lambda_is_M/M}
\end{equation}
exists.  If so, the rate function is convex, vanishes only at
$\nu_\infty$, is at most $r$ on $\Phi(\cX_r)$ and is $+\infty$ elsewhere.
\end{proposition}

\begin{proof}
If $r=0$, then $H$ consists of $M$ copies of the tree $G$.  Thus
$P_H=P_G^M$, the limit in \eqref{eq:mixed-moments} is
$\sum_i\lambda_i\log P_G(z_i)$, and the rate is zero at
$\nu_G=\nu_\infty$ and infinite elsewhere.  Suppose $r\ge1$.

Since $P_H$ is monic with zeros on $\T$,
$M^{-1}\log P_H(z_i)=n\int\log|z_i-\zeta|\,d\nu_H$, so \eqref{eq:mixed-moments}
is the normalized Laplace functional of $f=n\sum_i\lambda_i\log|z_i-\zeta|$,
a continuous function on $\T$.  For real $z\in(0,1)$,
$\log|z-\zeta|=-\sum_kz^k\cos(k\theta)/k$, so finite linear combinations of
such functions at small $z_i$ approximate any fixed $\cos(k\theta)$
uniformly (a Vandermonde system with a uniformly small remainder), and
constants are free.  Normalized Laplace functionals are $1$-Lipschitz in the
sup norm, so \eqref{eq:mixed-moments} for all families is equivalent to the
convergence for all trigonometric polynomials.  Apply
Lemma~\ref{lem:gartner-ellis} with $A$ the sequence of Fourier coefficients
of $\Phi$ (Proposition~\ref{prop:affine-map}); conjugation-invariant
measures on $\T$ are determined by their cosine moments, and measures that
are not conjugation-invariant are separated from the support by a linear
functional.  The zero of the rate is unique by Proposition~\ref{prop:speed}.
\end{proof}

The activity $z=1$ (zero field) is excluded in
Proposition~\ref{prop:mixed-moments}: $\log|1-\zeta|$ is not continuous on
$\T$ and is not used in the density argument.

\subsection{A one-point test against the tree law}
\label{sec:one-point}

The following quantitative statement is not needed for the main theorem; it
shows how a single real pressure controls the distance of the whole family
of zero measures from the tree law.  Let $Z_B^*(G;J,h)$ be the global Bethe
partition function of the base, $p_B(J,h)=\log Z_B^*(G;J,h)$, and
\[
 \Delta_H(J,h)=M^{-1}\log Z_H(J,h)-p_B(J,h)
\]
for an $M$-sheeted cover $H$; by
\cite[Corollaries~4.2--4.3]{ruozzi2012bethe}, $\Delta_H\ge0$ for
ferromagnetic couplings and real fields.  For probability measures on $\T$
we use the Wasserstein distance for arc length in its dual form,
$W_1(\sigma,\tau)=\sup_f\abs{\int f\,d\sigma-\int f\,d\tau}$ over
$1$-Lipschitz $f:\T\to\R$ (Kantorovich--Rubinstein duality identifies it with
the transport distance; we only use the dual form).  For a graph $H$ and
$K\ge1$, $b_K(H)$ is the fraction of vertices of $H$ whose induced ball of
radius $K$ is not a tree.  We write $\nu_H(J')$, $\nu_\infty(J')$ when the
couplings $J'$ used to define the zero measures must be displayed;
$\nu_\infty(J')=\Phi_{G,J'}(\delta_{\{1\}})$ is the image of the free local
law, as in Proposition~\ref{prop:speed}.

\begin{proposition}\label{prop:one-point}
Let $G$ have $r\ge1$, fix ferromagnetic couplings $J\in(0,\infty)^E$ and a
real field $h$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $C=C_{G,J,h}$ such that for every cover $H$ of $G$
\[
 \sup_{J'\in(0,\infty)^E}W_1\big(\nu_H(J'),\nu_\infty(J')\big)\le
 \frac{C}{\log(2+1/\Delta_H(J,h))},
\]
the right side being read as $0$ when $\Delta_H(J,h)=0$.
\item Conversely, for every cover $H$, every $J'\in(0,\infty)^E$ and every
real $h'\ne0$,
\[
 \Delta_H(J',h')\le\frac{n}{4\abs{\sinh h'}}\,
 W_1\big(\nu_H(J'),\nu_\infty(J')\big).
\]
\item The order in (a) is optimal: if $G=C_g$ is a cycle with uniform
coupling $J>0$, $h=0$, and $H=C_{gM}$ is its connected $M$-sheeted cover,
then $\Delta_H(J,0)=M^{-1}\log(1+(\tanh J)^{gM})$, while
$W_1(\nu_H(J),\nu_\infty(J))\ge c_J/(gM)$ for $gM\ge16$, with
$c_J=\pi\sqrt{2(1-e^{-4J})}/32$.
\end{enumerate}
\end{proposition}

Parts (b) and (c) use the identification of the pressure of locally
tree-like covers with the Bethe pressure
\cite[Lemma~2.5(b)]{watanabe2026partI}. Part (a) uses the short-cycle
estimate and the local moment bounds proved below.
The proof occupies the rest of this subsection; it rests on three lemmas.

\begin{lemma}[Short cycles raise the pressure]\label{lem:short-cycles}
Let $J\in(0,\infty)^E$ and $h\in\R$, and put
$\kappa=\max_v(\abs h+\sum_{e\ni v}J_e)$, $\delta=(1+e^{2\kappa})^{-1}$ and
$d=2\delta^2\min_e\tanh(2J_e)\in(0,1)$.  For every cover $H$ of $G$ and
every family $\mathcal C$ of vertex-disjoint simple cycles of $H$,
\[
 2M\Delta_H(J,h)\ \ge\ \sum_{C\in\mathcal C}d^{\abs C}.
\]
\end{lemma}

This is Lemma~2.4 of Part~I; we include the proof.

\begin{proof}
Choose one edge $e_C$ on each $C\in\mathcal C$, and let $\widehat H$ be the
double cover of $H$ that is crossed exactly at the chosen edges: its vertex
set is $V(H)\times\{1,2\}$, an unchosen edge $xy$ is lifted to
$(x,i)(y,i)$, $i=1,2$, and a chosen edge to $(x,1)(y,2)$ and $(x,2)(y,1)$.
It is a $2M$-sheeted cover of $G$, so $Z_{\widehat H}\ge(Z_B^*)^{2M}$
\cite[Corollaries~4.2--4.3]{ruozzi2012bethe}, and it suffices to show
\begin{equation}\label{eq:double-cover-ratio}
 \frac{Z_{\widehat H}}{Z_H^2}\le\exp\Big\{-\sum_{C\in\mathcal C}d^{\abs C}\Big\},
\end{equation}
because then $2Mp_B\le\log Z_{\widehat H}\le2\log Z_H-\sum_Cd^{\abs C}$.

A configuration of $\widehat H$ is a pair $(\sigma,\tau)$ of configurations
of $H$ (the two layers).  Put $D=\{x:\sigma_x\ne\tau_x\}$; then
$(\sigma,\tau)\mapsto(D,\sigma)$ is a bijection.  The weight of an unchosen
edge $xy$ in $\widehat H$ is $J_{xy}(\sigma_x\sigma_y+\tau_x\tau_y)$; it is
$2J_{xy}\sigma_x\sigma_y$ if $x,y$ are on the same side of $D$ and $0$
otherwise.  The weight of a chosen edge,
$J_{xy}(\sigma_x\tau_y+\tau_x\sigma_y)$, is the same except that it equals
$-2J_{xy}\sigma_x\sigma_y$ when $x,y\in D$.  The fields contribute
$2h\sigma_x$ for $x\notin D$ and $0$ for $x\in D$.  The same bookkeeping
for the pair $(\sigma,\tau)$ under the weight of $H\sqcup H$ gives the same
expressions with $+2J_{xy}\sigma_x\sigma_y$ on all edges inside $D$.  Fix
$D$ and $\sigma|_{V(H)\setminus D}$ and sum over $\sigma|_D$: the factor
coming from outside $D$ is common to both, and we obtain
\[
 \frac{Z_{\widehat H}}{Z_H^2}=\E\Big[\frac{Z^-_D}{Z^+_D}\Big],
\]
where the expectation is over two independent samples $\sigma,\tau$ of the
Gibbs measure of $H$ at $(J,h)$, $Z^+_D$ is the zero-field partition function
of the induced graph $H[D]$ with couplings $2J_e$, and $Z^-_D$ is the same
with the sign of the coupling reversed on the chosen edges inside $H[D]$.
Expand both in even subgraphs $S$ of $H[D]$ (high-temperature expansion)
with weights $u^S=\prod_{e\in S}u_e$, $u_e=\tanh2J_e$, after removing the
common factor $2^{\abs D}\prod_{e\in E(H[D])}\cosh2J_e$; the term of $S$ in
$Z^-_D$ carries the sign $(-1)^{\abs{S\cap X}}$, where $X$ is the set of
chosen edges.  Let $\mathcal C_D=\{C\in\mathcal C:V(C)\subseteq D\}$.  The
group $\{0,1\}^{\mathcal C_D}$ acts freely on the even subgraphs of $H[D]$ by
symmetric differences with the cycles of $\mathcal C_D$.  These cycles are
vertex-disjoint and each contains exactly one chosen edge, so along an orbit
the edges outside $\bigcup\mathcal C_D$ are fixed and the orbit sums
factorize: with $a_C=u^{S\cap C}$ and $b_C=u^{C\setminus S}$, so that
$a_C,b_C\in[u_C,1]$ and $a_Cb_C=u_C:=\prod_{e\in C}u_e$, the orbit of $S$
contributes $\pm\omega\prod_{C\in\mathcal C_D}(a_C-b_C)$ to $Z^-_D$ and
$\omega\prod_{C\in\mathcal C_D}(a_C+b_C)$ to $Z^+_D$ for a common
$\omega\ge0$.  Since
$\abs{a_C-b_C}/(a_C+b_C)=\abs{a_C^2-u_C}/(a_C^2+u_C)$ and $s\mapsto\abs{s-u_C}/(s+u_C)$
is at most $(1-u_C)/(1+u_C)$ on $[u_C^2,1]$ (its maximum on this interval is
attained at an endpoint, where it equals $(1-u_C)/(1+u_C)$), summing over
orbits gives $Z^-_D/Z^+_D\le\prod_{C\in\mathcal C_D}(1-q_C)$ with
$q_C=2u_C/(1+u_C)\ge u_C$.  Hence
\[
 \frac{Z_{\widehat H}}{Z_H^2}\le\E\prod_{C\in\mathcal C}
 \Big(1-q_C\one_{\{V(C)\subseteq D\}}\Big).
\]
Conditionally on both samples at all other vertices, $\sigma_x=+1$ has
probability $e^{L}/(e^L+e^{-L})$ with $\abs L\le\kappa$, hence in
$[\delta,1-\delta]$, and the same holds for $\tau_x$ independently; so
$x\in D$ with conditional probability at least $2\delta^2$.  By the chain
rule over the vertices of $C$,
$\P(V(C)\subseteq D\mid\text{both samples off }V(C))\ge(2\delta^2)^{\abs C}$.
The factors of the other cycles are functions of the samples off $V(C)$, so
conditioning successively on the cycles of $\mathcal C$ gives
\[
 \frac{Z_{\widehat H}}{Z_H^2}\le\prod_{C\in\mathcal C}
 \big(1-(2\delta^2)^{\abs C}u_C\big)\le
 \exp\Big\{-\sum_{C}(2\delta^2\min_eu_e)^{\abs C}\Big\},
\]
which is \eqref{eq:double-cover-ratio}.
\end{proof}

For a finite graph $H$ with couplings in $(0,\infty)$ and a vertex $x$, let
$P_H(\bx)$ be the multi-affine polynomial of Theorem~\ref{thm:lee-yang} and
\[
 \rho_x(t)=\Big(x_x\frac{\partial}{\partial x_x}\log P_H\Big)(t,\dots,t)
 =\frac{\sum_{S\ni x}t^{\abs S}\prod_{e\in\partial S}a_e}{P_H(t)},
\]
the occupation probability of $x$ at the common activity $t$.

\begin{lemma}[Local shares with edge-dependent couplings]\label{lem:shares-general}
Let $H$ be a finite graph with couplings in $(0,\infty)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_{x}[t^j]\rho_x=j\,[t^j]\log P_H$ for every $j\ge1$.
\item $\abs{[t^j]\rho_x}\le1$ for every $x$ and $j\ge1$.
\item $[t^j]\rho_x$ depends only on the induced ball $B_j(x)$ as a rooted
graph with couplings.
\item Let $H$ be an $M$-sheeted cover of a base $G$ and
$J'\in(0,\infty)^E$.  There are numbers $\tau_j(v)=\tau_j(v;G,J')$,
$v\in V$, with $\abs{\tau_j(v)}\le1$, such that $[t^j]\rho_x=\tau_j(\pi(x))$
whenever $B_j(x)$ is a tree, and for all $1\le j\le K$,
\[
 \int\zeta^{-j}d\nu_\infty(J')=-\frac1n\sum_{v\in V}\tau_j(v),\qquad
 \Big\lvert\int\zeta^{-j}d\nu_H(J')-\int\zeta^{-j}d\nu_\infty(J')\Big\rvert
 \le2b_K(H).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Summing the Euler derivatives $x_x\partial_{x_x}$ over $x$ and
restricting to the diagonal gives $t\,(\log P_H)'(t)$.

(b) Write $P_H(\bx)=A+x_xB$, where $A,B$ do
not involve $x_x$, and let $A(t),B(t)$ be their values at $x_y=t$
($y\ne x$).  By Theorem~\ref{thm:lee-yang}, for $\abs t<1$ the function
$z\mapsto A(t)+zB(t)$ has no zero in $\abs z<1$, so $A(t)\ne0$ and
$\abs{B(t)}\le\abs{A(t)}$.  Hence $g(t)=tB(t)/A(t)$ is analytic in the unit
disc with $\abs g<1$, $\rho_x=g/(1+g)$ satisfies $\operatorname{Re}\rho_x<\frac12$
and $\rho_x(0)=0$, and $1-2\rho_x$ has positive real part and value $1$ at
$0$.  For completeness let $f=1-2\rho_x$. On the circle of radius
$0<R<1$ the non-negative function $\operatorname{Re} f(Re^{i\theta})$
has mean $1$, and for $j>0$ its $j$-th Fourier coefficient is
$R^j[t^j]f/2$. Its modulus is bounded by the mean. Taking $R\uparrow1$
gives $\abs{[t^j]\rho_x}\le1$.

(c) Consider $\log P_H(\bx)$ as a formal power series in the variables
$x_y$ (it is well defined since $P_H(0)=1$).  If the support $U$ of a
monomial $\bx^\alpha$ is not connected in $H$, the coefficient of
$\bx^\alpha$ vanishes: it equals the coefficient in $\log P_H|_U$, where
$P_H|_U$ is obtained by setting $x_y=0$ for $y\notin U$, and if
$U=U_1\sqcup U_2$ with no edge between $U_1$ and $U_2$, then
$P_H|_U=P_H|_{U_1}\cdot P_H|_{U_2}$ (for $S=S_1\sqcup S_2$, $S_i\subseteq U_i$,
$\partial S=\partial S_1\sqcup\partial S_2$), so $\log P_H|_U$ has no mixed
monomials.  Now $[t^j]\rho_x=\sum_\alpha\alpha_x[\bx^\alpha]\log P_H$ over
$\alpha$ with $\abs\alpha=j$ and $\alpha_x\ge1$.  The support of such a
monomial is a connected set of at most $j$ vertices containing $x$, hence
lies in $B_{j-1}(x)$, and its coefficient is determined by $P_H|_U$, i.e.\
by the graph $H[U]$, its couplings, and the couplings of the edges from $U$
to the outside; all of these are visible in $B_j(x)$.

(d) Let $\mathcal T$ be the universal cover tree of $G$ with lifted
couplings $J'$; it is also a universal cover of $H$.  A covering map
$\mathcal T\to H$ maps the ball of radius $j$ around a lift $\tilde x$ of
$x$ onto $B_j(x)$, preserving couplings.  If $B_j(x)$ is a tree, this map is
an isomorphism of rooted graphs: two vertices of the tree ball with the same
image, or an edge of $B_j(x)$ whose lift at a vertex of the tree ball leaves
it, would give a non-backtracking closed walk of positive length inside the
tree $B_j(x)$.  Let $\tau_j(v)$ be
$[t^j]\rho$ of the root of the finite tree $B_j^{\mathcal T}(\tilde v)$, for
any $\tilde v$ over $v$; by (c), $[t^j]\rho_x=\tau_j(\pi(x))$, and by (b),
$\abs{\tau_j(v)}\le1$.  By \eqref{eq:log-coefficients} and (a),
$\int\zeta^{-j}d\nu_H=-N^{-1}\sum_x[t^j]\rho_x$.  The vertices with a tree
ball of radius $K\ge j$ contribute $\tau_j(\pi(x))$, each fibre has $M$
elements, and the remaining fraction $b_K(H)$ of the vertices changes the
average by at most $2b_K(H)$ by (b).  Hence
$\abs{\int\zeta^{-j}d\nu_H+n^{-1}\sum_v\tau_j(v)}\le2b_K(H)$.  Finally, take
uniform random $M$-sheeted covers: the ball of radius $K$ of a fixed vertex
is a tree unless, when the at most $\abs V\Delta_G^{K+1}$ permutation values
that determine it are exposed one by one ($\Delta_G$ the maximal degree),
some value hits an already exposed vertex, which has probability
$O_{G,K}(1/M)$; so $\E b_K=O_{G,K}(1/M)$, and a diagonal choice gives covers
$H_k$ with $b_K(H_k)\to0$ for every $K$.  For such covers the local law
tends to the free law $\delta_{\{1\}}$: if a reduced word $w\ne1$ in the
non-tree letters fixes a point $i$, the corresponding non-trivial reduced
closed walk of $G$ at the root lifts to a closed walk at $(\text{root},i)$,
which forces a cycle in the ball of radius equal to its length, so
$t_{\{w\}}\le n\,b_{\abs w_G}(H_k)\to0$, $\abs w_G$ the length of that walk.
By Proposition~\ref{prop:affine-map}, $\nu_{H_k}(J')\to\nu_\infty(J')$, and
the moments converge to $-n^{-1}\sum_v\tau_j(v)$.
\end{proof}

\begin{lemma}[Moments control $W_1$]\label{lem:jackson}
Let $A=(1+\pi^4)\pi^4/32$.  For probability measures $\sigma,\tau$ on $\T$
and every integer $K\ge1$,
\[
 W_1(\sigma,\tau)\le\frac{4A}K+\pi\sum_{k=1}^K
 \Big\lvert\int\zeta^{-k}d\sigma-\int\zeta^{-k}d\tau\Big\rvert .
\]
\end{lemma}

\begin{proof}
Parametrize $\T$ by $\theta\in(-\pi,\pi]$.  For $l\ge1$ let
$F_l(t)=\abs{\sum_{k=0}^{l-1}e^{ikt}}^4=\big(\sin(lt/2)/\sin(t/2)\big)^4$ and
$\mathcal K_l=F_l/\big(\frac1{2\pi}\int_{-\pi}^\pi F_l\big)$, a non-negative
trigonometric polynomial of degree $2(l-1)$ with
$\frac1{2\pi}\int\mathcal K_l=1$, so that its Fourier coefficients have
modulus at most $1$.  We claim
\begin{equation}\label{eq:jackson-kernel}
 \frac1{2\pi}\int_{-\pi}^{\pi}\abs t\,\mathcal K_l(t)\,dt\le\frac Al .
\end{equation}
For $\abs t\le1/l$ we have $\abs{\sin(lt/2)}\ge l\abs t/\pi$ (as
$l\abs t/2\le\pi/2$) and $\abs{\sin(t/2)}\le\abs t/2$, so $F_l\ge(2l/\pi)^4$
there and $\int_{-\pi}^\pi F_l\ge32l^3/\pi^4$.  For $\abs t\le\pi$ we have
$F_l\le l^4$ and, as $\abs{\sin(t/2)}\ge\abs t/\pi$, $F_l\le(\pi/t)^4$, so
$\int_{-\pi}^\pi\abs tF_l\le2\big(\int_0^{1/l}l^4t\,dt+\int_{1/l}^\infty
\pi^4t^{-3}dt\big)=(1+\pi^4)l^2$.  Dividing gives
\eqref{eq:jackson-kernel}.

Let $f$ be $1$-Lipschitz for arc length.  Its oscillation is at most $\pi$,
so after subtracting a constant (which does not change
$\int fd\sigma-\int fd\tau$) we may assume $\abs f\le\pi/2$.  Put
$f_l=f*\mathcal K_l$, $f_l(\theta)=\frac1{2\pi}\int f(\theta-t)\mathcal
K_l(t)dt$.  Since $\abs{f(\theta-t)-f(\theta)}\le\abs t$ for
$\abs t\le\pi$, \eqref{eq:jackson-kernel} gives
$\norm{f-f_l}_\infty\le A/l$.  Moreover
$f_l(\theta)=\sum_{\abs k\le2l-2}c_ke^{ik\theta}$ with
$c_k=\hat f(k)\hat{\mathcal K}_l(k)$, $\abs{c_k}\le\norm f_\infty\le\pi/2$.
With $m_k(\sigma)=\int\zeta^{-k}d\sigma$ we have $\int e^{ik\theta}d\sigma
=\overline{m_k(\sigma)}$ for $k\ge1$ and $=m_{\abs k}(\sigma)$ for $k\le-1$,
and the constant terms cancel, so
\[
 \Big\lvert\int fd\sigma-\int fd\tau\Big\rvert\le\frac{2A}l+
 \frac\pi2\sum_{0<\abs k\le2l-2}\abs{m_{\abs k}(\sigma)-m_{\abs k}(\tau)}
 =\frac{2A}l+\pi\sum_{k=1}^{2l-2}\abs{m_k(\sigma)-m_k(\tau)}.
\]
Take $l=\lfloor K/2\rfloor+1$, so that $2l-2\le K$ and $l>K/2$.
\end{proof}

The constant $4A$ is far from optimal (numerically, the left side of
\eqref{eq:jackson-kernel} is below $1.6/l$), but only its finiteness
matters here.

\begin{proof}[Proof of Proposition~\ref{prop:one-point}]
(a) Write $\Delta=\Delta_H(J,h)$, let $D_G\ge2$ be the maximal degree of $G$
and $d$ the constant of Lemma~\ref{lem:short-cycles}.

\emph{Step 1: non-tree balls.}  If the induced ball $B_K(x)$ is not a tree,
an edge of it outside a breadth-first spanning tree of the ball rooted at
$x$ closes a simple cycle of length at most $2K+1$ inside $B_K(x)$.  Let
$\mathcal C$ be a maximal family of vertex-disjoint simple cycles of $H$ of
length at most $2K+1$, and $k=\abs{\mathcal C}$.  Every short cycle meets a
member of $\mathcal C$; if $B_K(x)$ is not a tree, a short cycle inside
$B_K(x)$ meets $\bigcup\mathcal C$, so $x$ lies within distance $K$ of
$\bigcup\mathcal C$.  There are at most
$k(2K+1)\sum_{i=0}^{K}D_G^i\le k(2K+1)D_G^{2K+1}$ such vertices, and
Lemma~\ref{lem:short-cycles} gives $kd^{2K+1}\le2M\Delta$.  Hence
\begin{equation}\label{eq:bK-Delta}
 b_K(H)\le\frac{2(2K+1)}n\Big(\frac{D_G}d\Big)^{2K+1}\Delta .
\end{equation}

\emph{Step 2: moments.}  By Lemma~\ref{lem:shares-general}(d) and
Lemma~\ref{lem:jackson}, for every $J'\in(0,\infty)^E$ and $K\ge1$,
\begin{equation}\label{eq:W1-bK}
 W_1\big(\nu_H(J'),\nu_\infty(J')\big)\le\frac{4A}K+2\pi Kb_K(H).
\end{equation}
The constants do not depend on $J'$.

\emph{Step 3: choice of $K$.}  If $\Delta=0$, then $b_K(H)=0$ for all $K$ by
\eqref{eq:bK-Delta}, and \eqref{eq:W1-bK} with $K\to\infty$ gives
$W_1=0$.  Let $\Delta>0$ and $\beta=2\log(D_G/d)$, so that
$(D_G/d)^{2K+1}=e^{\beta(K+1/2)}$.  Since $\delta<\frac12$ we have $d<\frac12$,
and $D_G\ge2$, so $\beta>2\log4$ and $e^{-2\beta}<\frac12$.  Put
$K_0=\lfloor\log(1/\Delta)/(2\beta)\rfloor\in\Z$.  This integer may be
negative: $\Delta$ is a pressure difference per sheet and can exceed $1$.
For instance, let $G$ be a chain of $20$ triangles in which consecutive
triangles are joined by a bridge and the two bridges at an inner triangle
end at different vertices, and let $H=G$ ($M=1$), $h=0$ and $\tanh J_e=2/5$
for all $e$, so that $t_J=2/5$ and the maximal degree is $3$.  The even
subgraphs of $G$ are the unions of triangles, so
$\log Z_G=\abs V\log2+\sum_e\log\cosh J_e+20\log(1+t_J^3)$.  On the other
hand $p_B=\abs V\log2+\sum_e\log\cosh J_e$: for a cover $H'$ of $G$, every
even subgraph is an edge-disjoint union of simple cycles, so
$1\le\sum_St_J^{\abs S}\le\exp\sum_Ct_J^{\abs C}$ over simple cycles $C$; there
are at most $3\cdot2^{\ell-1}$ simple cycles of length $\ell$ through a
vertex, and every vertex of a cycle of length $\ell\le2K+1$ has a non-tree
ball of radius $K$.  Thus for an $M'$-sheeted cover $H'$,
\[
 \frac1{M'}\sum_Ct_J^{\abs C}\le\frac{3n}{2}
 \left(b_K(H')\sum_{\ell=1}^{2K+1}(2t_J)^\ell
       +\sum_{\ell>2K+1}(2t_J)^\ell\right).
\]
Letting $M'\to\infty$ and then $K\to\infty$, covers with $b_K\to0$ for every fixed $K$ have
pressure tending to $\abs V\log2+\sum_e\log\cosh J_e$, which is $p_B$ by
Part~I, Lemma~2.5(b).  Hence $\Delta=20\log(1+(2/5)^3)>1$.  (The example is
not used below; only its identification of $p_B$ relies on Part~I.)  We distinguish
two cases.

\emph{Case $K_0\ge1$.}  Then $\Delta\le e^{-2\beta}<\frac12$.  Take $K=K_0$:
then $e^{\beta K}\le\Delta^{-1/2}$, and
\eqref{eq:bK-Delta}--\eqref{eq:W1-bK} give
\[
 W_1\le\frac{4A}{K}+\frac{4\pi(2K+1)K}ne^{\beta/2}\Delta^{1/2}
 \le\frac1K\Big(4A+\frac{12\pi e^{\beta/2}}n\sup_{s>0}s^3e^{-s}\,
 (2\beta)^{-3}\cdot 8\Big),
\]
using $(2K+1)K^2\le3K^3$ and $K\le\log(1/\Delta)/(2\beta)$, so that
$K^3\Delta^{1/2}\le(2\beta)^{-3}(\log(1/\Delta))^3\Delta^{1/2}
\le8(2\beta)^{-3}\sup_{s>0}s^3e^{-s}$.  Since $K\ge\log(1/\Delta)/(4\beta)$
(as $\lfloor s\rfloor\ge s/2$ for $s\ge1$), and
$\log(1/\Delta)\ge\frac12\log(2+1/\Delta)$ because $1/\Delta\ge2$, this is at
most $C/\log(2+1/\Delta)$.

\emph{Case $K_0\le0$.}  Then $\log(1/\Delta)<2\beta$, i.e.\
$\Delta>e^{-2\beta}$; this case contains every $\Delta\ge1$.  A
$1$-Lipschitz function on $\T$ has oscillation at most $\pi$, so
$W_1\le\pi$ for any two probability measures, and since
$1/\Delta<e^{2\beta}$ we get $W_1\le\pi\le C/\log(2+1/\Delta)$ as soon as
$C\ge\pi\log(2+e^{2\beta})$.  The bound uses neither Step~1 nor Step~2.

All constants depend only on $(G,J,h)$.

(b) Let $x=e^{2h'}\ne1$ and $f_x(\theta)=\log\abs{x-e^{i\theta}}$.  Since
$\abs{x-e^{i\theta}}^2=(1-x)^2+4x\sin^2(\theta/2)\ge4\abs{1-x}\sqrt x
\abs{\sin(\theta/2)}$ and $\abs{x\sin\theta}\le2x\abs{\sin(\theta/2)}$,
\[
 \abs{f_x'(\theta)}=\frac{\abs{x\sin\theta}}{\abs{x-e^{i\theta}}^2}
 \le\frac{\sqrt x}{2\abs{1-x}}=\frac1{4\abs{\sinh h'}} .
\]
$P_H$ is monic of degree $N=nM$ with zeros on $\T$ and $P_H(x)>0$, so
$M^{-1}\log P_H(x)=n\int f_x\,d\nu_H(J')$ and
\begin{equation}\label{eq:pressure-functional}
 M^{-1}\log Z_H(J',h')=\sum_{e\in E}J'_e-nh'+n\int f_x\,d\nu_H(J').
\end{equation}
By Part~I, Lemma~2.5(b), every sequence of covers $H_k$ with
$b_K(H_k)\to0$ for all $K$ (such sequences exist, see the proof of
Lemma~\ref{lem:shares-general}(d)) satisfies
$M_k^{-1}\log Z_{H_k}(J',h')\to p_B(J',h')$.  By
Lemma~\ref{lem:shares-general}(d) and Lemma~\ref{lem:jackson},
$W_1(\nu_{H_k}(J'),\nu_\infty(J'))\le4A/K+2\pi Kb_K(H_k)$, so
$\nu_{H_k}(J')\to\nu_\infty(J')$ and, $f_x$ being continuous,
\eqref{eq:pressure-functional} gives
$p_B(J',h')=\sum_eJ'_e-nh'+n\int f_x\,d\nu_\infty(J')$.  Subtracting,
$\Delta_H(J',h')=n\int f_x\,d(\nu_H(J')-\nu_\infty(J'))\le
n\,W_1/(4\abs{\sinh h'})$.

(c) Let $L=gM$, $a=e^{-2J}$, $t_J=\tanh J$.  The high-temperature expansion
of the cycle $C_L$ has only the even subgraphs $\varnothing$ and $C_L$, so
$Z_{C_L}(J,0)=(2\cosh J)^L(1+t_J^L)$.  The covers $C_{gM'}$, $M'\to\infty$,
have $b_K=0$ once $gM'>2K+1$, so by Part~I, Lemma~2.5(b),
$p_B(J,0)=\lim_{M'}(M')^{-1}\log Z_{C_{gM'}}=g\log(2\cosh J)$, and
$\Delta_H(J,0)=M^{-1}\log(1+t_J^{gM})$.

For the zeros, $P_{C_L}(z)=\operatorname{tr}\mathbf T^L$ with
$\mathbf T=\begin{psmallmatrix}1&az^{1/2}\\az^{1/2}&z\end{psmallmatrix}$
(states minus and plus).  For $z=e^{i\theta}$, $0<\theta<2\pi$,
$\mathbf T=z^{1/2}\mathbf T'$ with
$\mathbf T'=\begin{psmallmatrix}z^{-1/2}&a\\a&z^{1/2}\end{psmallmatrix}$, of
trace $2\cos(\theta/2)$ and determinant $1-a^2$.  If
$\abs{\sin(\theta/2)}\le a$ its eigenvalues are real with distinct moduli
(or a double eigenvalue $\cos(\theta/2)\ne0$), so $\operatorname{tr}\mathbf T'^L\ne0$.  Otherwise
they are $\sqrt{1-a^2}\,e^{\pm i\phi}$ with
$\cos\phi=\cos(\theta/2)/\sqrt{1-a^2}$, $\phi\in(0,\pi)$, and
$\operatorname{tr}\mathbf T'^L=2(1-a^2)^{L/2}\cos(L\phi)$ vanishes iff
$\phi=\phi_k=(2k+1)\pi/(2L)$.  The map
$\Theta(\phi)=2\arccos(\sqrt{1-a^2}\cos\phi)$ is increasing on $[0,\pi]$, so
the $L$ zeros of the degree-$L$ polynomial $P_{C_L}$ are the simple zeros
$e^{i\Theta(\phi_k)}$, $0\le k<L$.  Hence
$\nu_{C_L}=L^{-1}\sum_k\delta_{e^{i\Theta(\phi_k)}}$, and since the covers
$C_{gM'}$ have $b_K\to0$, Lemma~\ref{lem:shares-general}(d) and
Lemma~\ref{lem:jackson} identify $\nu_\infty(J)$ with the image of the
uniform probability measure on $[0,\pi]$ under $\phi\mapsto e^{i\Theta(\phi)}$.

The function
$g(\zeta)=\operatorname{dist}(\zeta,\operatorname{supp}\nu_{C_L})$
is $1$-Lipschitz and vanishes on the support, so
$W_1(\nu_{C_L},\nu_\infty)\ge\int g\,d\nu_\infty$.  On
$[\pi/4,3\pi/4]$, $\Theta'(\phi)=2\sqrt{1-a^2}\sin\phi/
\sqrt{1-(1-a^2)\cos^2\phi}\ge c_1=\sqrt{2(1-a^2)}$, and
$\Theta([\pi/4,3\pi/4])\subseteq[\pi/2,3\pi/2]$.  Let $I_k=[k\pi/L,(k+1)\pi/L]$
and call $k$ central if $I_{k-1}\cup I_k\cup I_{k+1}\subseteq[\pi/4,3\pi/4]$;
there are at least $L/2-4$ central $k$.  For central $k$ and $\phi\in I_k$
with $\abs{\phi-\phi_k}\ge\pi/(4L)$, every midpoint $\phi_j$ satisfies
$\abs{\phi-\phi_j}\ge\pi/(4L)$, and the interval of length $\pi/(4L)$ from
$\phi$ towards $\phi_j$ lies in $[\pi/4,3\pi/4]$; by monotonicity
$\abs{\Theta(\phi)-\Theta(\phi_j)}\ge c_1\pi/(4L)$.  The arc distance is the
minimum of this and $2\pi-\abs{\Theta(\phi)-\Theta(\phi_j)}\ge\pi/2\ge
c_1\pi/(4L)$.  These $\phi$ have total uniform mass at least
$(L/2-4)/(2L)\ge1/8$ for $L\ge16$, so $W_1\ge c_1\pi/(32L)$.
\end{proof}

\begin{corollary}\label{cor:one-point}
Let $G$ have $r\ge1$, and let $H_k$ be covers of $G$ with any numbers of
sheets.  The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Delta_{H_k}(J,h)\to0$ for one ferromagnetic $J\in(0,\infty)^E$ and
one $h\in\R$;
\item $b_K(H_k)\to0$ for every $K\ge1$;
\item $W_1(\nu_{H_k}(J'),\nu_\infty(J'))\to0$ for one $J'\in(0,\infty)^E$;
\item $\sup_{J'\in(0,\infty)^E}W_1(\nu_{H_k}(J'),\nu_\infty(J'))\to0$;
\item $\Delta_{H_k}(J,h)\to0$ for every $J\in(0,\infty)^E$ and every
$h\in\R$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i)$\Rightarrow$(ii) is \eqref{eq:bK-Delta}; (ii)$\Rightarrow$(iv) is
\eqref{eq:W1-bK} with $K$ fixed and then $K\to\infty$;
(iv)$\Rightarrow$(iii) and (v)$\Rightarrow$(i) are trivial;
(iii)$\Rightarrow$(i) is Proposition~\ref{prop:one-point}(b) at $(J',1)$.
(ii)$\Rightarrow$(v): for $h\ne0$ combine (ii)$\Rightarrow$(iv) with
Proposition~\ref{prop:one-point}(b).  For $h=0$, the derivative of
$h\mapsto M^{-1}\log Z_H(J,h)$ is $M^{-1}\sum_x\langle\sigma_x\rangle\in[-n,n]$,
and $p_B(J,\cdot)$, a pointwise limit of such functions along any sequence
as in (ii) (Part~I, Lemma~2.5(b)), is also $n$-Lipschitz; hence
$\Delta_{H_k}(J,0)\le\Delta_{H_k}(J,h)+2n\abs h$ for every $h$, and
$\limsup_k\Delta_{H_k}(J,0)\le2n\abs h$ for every $h\ne0$.
\end{proof}

The same equivalences hold in probability for random covers, by applying the
deterministic bounds \eqref{eq:bK-Delta}, \eqref{eq:W1-bK} and
Proposition~\ref{prop:one-point}(b) samplewise.

\section{Zeros over all bases and local statistics of permutations}
\label{sec:Z-P}

In this section we prove $(\mathrm Z)\Leftrightarrow(\mathrm Z_J)\Leftrightarrow
(\forall r\ge1,\ \mathrm P_r)\Leftrightarrow(\mathrm P)$.  The direction from
permutations to zeros uses the contraction principle. For the converse
we assume $(\mathrm Z_J)$ on \emph{all} bases at the same $J>0$.
For each finite linear test of joint fixed-point frequencies and each
prescribed accuracy, we construct one base whose zeros approximate the
penalized test. The base can depend on both choices. The question for a
single prescribed base is left open (Problem~\ref{prob:single-base}).

\subsection{Separating vertex activities by leaves}

\begin{lemma}\label{lem:leaves}
Let $B$ be a finite connected simple graph with all couplings equal to
$J>0$, $a=e^{-2J}$.  Let $\{\alpha\}$ be a finite set of non-zero
multi-indices and $(\beta_\alpha)$ real numbers.  For every $\epsilon>0$
there are a graph $B'$ obtained by attaching leaves (with coupling $J$) to
$B$, finitely many $z_0,\dots,z_{m-1}\in(0,1)$, reals $\gamma_j$ and a
constant $\kappa$ such that for every $M$ and every cover $H'$ of $B'$, with
$H$ the induced cover of $B$,
\[
 \Big|\sum_\alpha\beta_\alpha c_\alpha(H)-\kappa-\sum_j\gamma_j
   \int\log|z_j-\zeta|\,d\nu_{H'}(\zeta)\Big|\le\epsilon .
\]
The law of $H$ under the uniform cover of $B'$ is the uniform cover of $B$.
\end{lemma}

\begin{proof}
For an empty test the assertion is immediate. Otherwise let
$D=\max_\alpha|\alpha|$ be the largest total degree of the given
multi-indices, where $|\alpha|=\sum_i\alpha_i$. Choose positive integers $L_i$
($i\in V(B)$) such that the numbers $m_\alpha=\sum_iL_i\alpha_i$,
$|\alpha|\le D$, are distinct and their maximum $K$ is smaller than
$(D+1)\min_iL_i$ (e.g.\ $L_i=(D+1)^i+L$ with $L$ large).  For a positive
integer $p$ to be fixed independently of $M$, attach $pL_i$
leaves to vertex $i$.  Summing over the leaves, a lift of $i$ in $S$
contributes $(a+z)^{pL_i}$ and one outside contributes $(1+az)^{pL_i}$, so
up to the known factor $(1+az)^{Mp\sum_iL_i}$ the polynomial of $H'$ at
activity $z$ is $P_H$ evaluated at $x_i(z)=z\,f(z)^{pL_i}$, $f(z)=(a+z)/(1+az)$.

Fix $z_\circ\in(0,1)$, $h_p=f(z_\circ)^p$, let $m$ be the number of
multi-indices with $1\le|\alpha|\le D$ and, for sufficiently large
$p$, choose $z_j$ by $f(z_j)=f(z_\circ)e^{j/p}$, $0\le j<m$.
Since $f$ maps $(0,1)$ increasingly onto $(a,1)$, these points exist
and tend to $z_\circ$ as $p\to\infty$.
By Lemma~\ref{lem:coefficient-bound},
\[
 M^{-1}\log P_H(\bx(z_j))=\sum_{1\le|\alpha|\le D}z_j^{|\alpha|}
   e^{jm_\alpha}h_p^{m_\alpha}c_\alpha(H)+O(h_p^{K+1}),
\]
uniformly in $M$ and $H$.  The matrix multiplying the vector
$(h_p^{m_\alpha}c_\alpha)$ converges, up to column scaling, to a Vandermonde
matrix with distinct nodes $e^{m_\alpha}$, so its inverse is bounded and
each $c_\alpha$ is recovered with error $O(h_p)$.  The left-hand side equals
$|V(B')|\int\log|z_j-\zeta|d\nu_{H'}$ minus known constants.  Choose $p$
large enough for the prescribed error and fix it before $M\to\infty$.
\end{proof}

\subsection{Reading joint fixed points}

\begin{lemma}\label{lem:reading}
Let $r\ge1$ and $X=\sum_Wb_Wt_W$ be a finite linear combination of
coordinates on $\cX_r$.  There are a base $B$ with cycle rank $\rho\ge r$, a
spanning tree of $B$, a finite linear combination $Y$ of the constant $1$
and multilinear logarithmic coefficients $c_{\one_S}$ of $B$ (any fixed
$J>0$), a further such combination $D\ge0$, and constants $C,C'$, such that, writing
$\bsigma'\in\Sym_M^\rho$ for the aligned permutations of $B$ and
$\bsigma\in\Sym_M^r$ for $r$ of them:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every $\bsigma$ there is exactly one $\bsigma'$ extending it with
$D(\bsigma')=0$, and for it $Y=X(\bsigma)$;
\item every $\bsigma'$ with $D(\bsigma')=k/M$ satisfies $|Y-X(\bsigma)|\le
Ck/M$, and each $\bsigma$ has at most $M^{C'k}$ such extensions.
\end{enumerate}
Consequently, for $L>C+C'$,
\begin{equation}\label{eq:reading-identity}
 \frac1{s_M}\log\E_\rho e^{s_M(Y-LD)}=-(\rho-r)+\frac1{s_M}\log\E_r e^{s_MX}+o(1).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The base.}  Take a wedge of loops of length $4$, one for each free
letter and one extra loop $y_w$ for each word $w$ occurring in the sets $W$.
For each $w$, attach a mapping cylinder along $y_w^{-1}w$ and cap its
other end by a polygon. Triangulate as in the proof of
Lemma~\ref{lem:construction} in Appendix~\ref{app:relations}.
The resulting simplicial $2$-complex $K$ has $\pi_1(K)=\Fr_r$, since
the relations eliminate precisely the extra generators $y_w$.

Take $B$ to be the $1$-skeleton of the barycentric subdivision of $K$.
This subdivision is flag, so the triangles of $B$ are exactly its
$2$-simplices. Filling them recovers $K$ up to subdivision.
Each designated loop now has
length $8$, the loops meet only at the base point, and the subgraph induced
on any union of designated loops has no further edges.  Choose the spanning
tree to contain all but one edge of each free loop; the corresponding $r$
aligned permutations are $\bsigma$.

\emph{Coefficients.} To extract a square-free coefficient we may
set $x_v^2=0$ for every base vertex $v$. This retains at most one
chosen lift per vertex. For a nonempty set $S$ of chosen vertices,
factor out $\prod_{v\in S}a^{\deg_B v}$ and expand
$a^{-2}=1+(a^{-2}-1)$ on edges joining chosen lifts.
For a fixed edge set $F$, lift choices factor over the connected
components of $(S,F)$. Thus the coefficient in $P_H$ is the sum over
partitions of $S$ of products of the connected contributions on their
blocks. Taking the logarithm keeps just the one-block contribution,
giving
\begin{equation}\label{eq:multilinear-coefficient}
 c_{\one_S}=\Big(\prod_{v\in S}a^{\deg_Bv}\Big)
   \sum_{\substack{F\subseteq E(B[S])\\(S,F)\ \text{connected}}}
   (a^{-2}-1)^{|F|}\,\frac{\#\{\text{lifts of }(S,F)\}}{M},
\end{equation}
and $\#\{\text{lifts}\}/M$ is the joint fixed-point frequency of the words
read along the fundamental cycles of a spanning tree of $(S,F)$.
Indeed, a choice of sheet at the root extends uniquely along the tree.
Each remaining edge tests whether its cycle word fixes that sheet.

For a triangle $S$ the three paths
contribute constants and the triangle contributes a positive multiple of
the frequency of points fixed by its word, so the sum $D$ of the moved-point
frequencies of all triangles is an affine function of the $c_{\one_S}$.

For a union $S$ of a family of designated loops, a connected spanning $F$
keeps each loop entirely or drops exactly one of its eight edges; the term
in which a subfamily is kept is a positive multiple of the joint fixed-point
frequency of its words.  M\"obius inversion over subfamilies recovers every
such joint frequency, and $Y$ is the resulting combination reproducing $X$
with $y_w$ in place of $w$.

\emph{Extensions.}  If $D=0$, the monodromy of $B$ factors through
$\pi_1(K)=\Fr_r$, so $\bsigma'$ is determined by $\bsigma$ and every $y_w$
acts as $w(\bsigma)$; conversely every $\bsigma$ extends.  In general every
generator of $\pi_1(B)$ equals the corresponding word in the free generators
times a product of boundedly many conjugates of triangle relators, and the
Hamming distance is bi-invariant, so each extra permutation differs from the
canonical extension in at most $C_B k$ points.  Permutations within
$O(k)$ points of a given one are at most $M^{O(k)}$ in number.  This proves
(i) and (ii).  In \eqref{eq:reading-identity} the lower bound uses only the
extensions with $D=0$, which carry probability $(M!)^{-\rho}$ each, and the
upper bound sums $\sum_k M^{C'k}\exp((C-L)ks_M/M)$, whose
ratio tends to zero.
\end{proof}

\subsection{The equivalence for all bases}

\begin{theorem}\label{thm:Z-P}
For any fixed $J>0$ we have
\[
 (\mathrm Z)\ \Longleftrightarrow\ (\mathrm Z_J)\
 \Longleftrightarrow\ (\forall r\ge1,\ \mathrm P_r).
\]
\end{theorem}

\begin{proof}
Assume $(\mathrm P_r)$ for all $r\ge1$.  A cover of a tree is a disjoint
union of copies of the base, so its zero measure is deterministic.
For a base of cycle rank $r\ge1$, after alignment
$\nu_H=\Phi(\mathrm T(\bsigma))$ with $\Phi$ continuous
(Proposition~\ref{prop:affine-map}); by Corollary~\ref{cor:P-iff-LDP} and
the contraction principle $\nu_H$ satisfies an LDP.
$(\mathrm Z)\Rightarrow(\mathrm Z_J)$ is trivial.

$(\mathrm Z_J)\Rightarrow(\mathrm P_r)$: let $X$ be a finite linear
combination of coordinates, and take $B$, $Y$, $D$ from
Lemma~\ref{lem:reading} with coupling $J$.  By Lemma~\ref{lem:leaves} (the constants in $Y$ and $D$ being absorbed in $\kappa$) there
is, for each $\epsilon>0$, a leaf extension $B'$ and a continuous function
$f_\epsilon$ on $\T$ with $|Y-LD-\int f_\epsilon d\nu_{H'}|\le\epsilon$
uniformly in $M$ and in the cover.  By $(\mathrm Z_{B',J})$ and Varadhan's
lemma $s_M^{-1}\log\E e^{s_M\int f_\epsilon d\nu_{H'}}$ converges, so the
$\limsup$ and $\liminf$ of the left side of \eqref{eq:reading-identity}
differ by at most $2\epsilon$.  Letting $\epsilon\to0$, the right side
converges, i.e.\ $s_M^{-1}\log\E_re^{s_MX}$ converges for every $X$.
Lemma~\ref{lem:gartner-ellis} (with $A$ the identity) and
Corollary~\ref{cor:P-iff-LDP} give $(\mathrm P_r)$.  All sizes $M$ are the
same in every step.
\end{proof}

\subsection{Two permutations suffice}

\begin{proposition}\label{prop:two-permutations}
$(\mathrm P_2)$ implies $(\mathrm P_r)$ for every integer $r\ge1$.
\end{proposition}

\begin{proof}
\emph{Code.} Write $d=r+2$ and $N=dm+l$, $0\le l<d$.
Use $m$ cycles of $A$ of length $d$ with a designated start on each,
and fix the remaining $l$ points under both $A$ and $B$. Number the
cycles by increasing label of the start. In coordinates $(x,i)$,
where $x\in[m]$ is the cycle number and $0\le i<d$ the position,
$A$ advances $i$ by one modulo $d$. For an input
$(\sigma_1,\ldots,\sigma_r)$ define
\[
 B(x,0)=(x,1),\qquad B(x,1)=(x,0),\qquad
 B(x,j+1)=(\sigma_j x,j+1)\quad(1\le j\le r).
\]

\emph{Reading the code.}
On $A$-cycles of length $d$, the starts are exactly the points $p$
with $Bp=Ap$. The other end of a swap fails this test since $d\ge3$,
and the data positions preserve their index under $B$. In a test $X$
that is a finite linear combination of joint fixed-point indicators,
replace letter $j$ by $A^{-(j+1)}BA^{j+1}$ and its inverse by the
inverse word. This moves from a start to position $j+1$, applies
$\sigma_j$ and returns to a start. Let $Y$ be the average of this
test over all $N$ points, assigning zero off correctly marked starts.
On exact codes $Y=mX/N$.

For an arbitrary pair, let $k$ count points whose $A$-cycle fails the
bounded-radius checks (length $d$, unique start, the swap, and data
arrows going to correctly marked cycles at the same position). Both
$Y$ and $k/N$ are finite linear combinations of coordinates on $\cX_2$.

\emph{Count.}  With the $l$ fixed points prescribed, the start-marked cycle partitions
number $(dm)!/m!$: order the points in blocks of length $d$, then
forget the order of the blocks. Sorting the starts by label fixes the
numbering. Each partition admits $(m!)^r$ coded tuples. Allowing the
remainder to vary multiplies the count by $\binom Nl$.

\emph{Repair.} Keep the passing cycles with their swaps. Cut all
data arrows touching the $k$ failed points and partition these points
into $(k-l)/d$ new marked cycles and $l$ fixed points. At each data
position the retained arrows are a partial bijection. Match the
unassigned sources to the unused targets at that position, including
the new cycles on both sides. Only $k$ outputs of $A$ and at most $2k$
of $B$ need change. Choosing a deterministic completion, recording the
changed inputs and their old images bounds each fibre by $N^{C_d k}$.
The resulting exact code has test value $Y'$ with
$|Y-Y'|\le C_X k/N$, because only bounded-radius neighbourhoods of
edits are affected.

For the lower bound use exact codes with prescribed remainder
($k=l$). For the upper bound group by the repaired code. The extra
sum over $k$ is bounded by
$\sum_{k\ge0} N^{C_d k}\exp(-(K-C_X)k s_N/N)$, bounded for all large
$N$ when $K>C_X+C_d+1$. Both the remainder penalty and the logarithm
of $\binom Nl$ are $O_{d,K}(\log N)$. Dividing by $(N!)^2$ gives
\begin{equation}\label{eq:two-perm-identity}
 \frac1{s_N}\log\E_{A,B}e^{s_N(Y-Kk/N)}
 =-1+\frac{r-1}{d}+\frac1d\cdot\frac1{s_m}\log\E_re^{s_mX}+o(1),
\end{equation}
where we used $s_m/s_N\to1/d$ and $s_Nm/N-s_m=O(N)$.  Under
$(\mathrm P_2)$ the left side converges along all $N$, in particular along
$N=dm$, so the Laplace functionals on $\cX_r$ converge along all $m$, and
Lemma~\ref{lem:gartner-ellis} gives $(\mathrm P_r)$.
\end{proof}

Conversely, fix $r\ge2$.  Restricting to the coordinates $t_W$ with
$W\subset\Fr_2\subseteq\Fr_r$ gives a continuous map
$\cX_r\to\cX_2$.  It sends the empirical law of a uniform $r$-tuple to
that of its first two permutations, which form a uniform pair.  Thus
$(\mathrm P_r)$ implies $(\mathrm P_2)$ by Corollary~\ref{cor:P-iff-LDP}
and the contraction principle, at the same speed $s_M$.  For $r=1$ every
ball of radius $j$ has at most $2j+1$ vertices, so $(\mathrm P_1)$ follows
unconditionally from Proposition~\ref{prop:slow-growth}.

\subsection{Where counterexamples must live}

A local law is \emph{ergodic} if every root-invariant event has probability
$0$ or $1$.

\begin{proposition}\label{prop:ergodic}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\nu\in\cX_r$ and an invariant event $E$ has $\nu(E)=p\in(0,1)$,
then the conditional laws $\nu_1=\nu(\cdot\mid E)$, $\nu_2=\nu(\cdot\mid
E^c)$ lie in $\cX_r$ and $h^+(\nu)\le ph^+(\nu_1)+(1-p)h^+(\nu_2)$.
\item For every finite linear combination $X$ of coordinates,
\[
 \limsup_Ms_M^{-1}\log\E e^{s_MX}=\max_{\nu\in\cX_r}\{X(\nu)+h^+(\nu)-r\},
\]
and the maximum is attained at an ergodic $\nu$.
\item If $(\mathrm P_r)$ fails, there is an ergodic $\nu\in\cX_r$ with
$h^-(\nu)<h^+(\nu)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Approximate $\one_E$ in $L^1(\nu)$ within $\delta$ by an event of finite
radius.  For tuples close to $\nu$, colouring points by this local event
leaves $O_r(\delta M)$ arrows between colours, because the event changes
along an arrow with limiting probability at most $2\delta$.  For each letter, the numbers of arrows leaving and
entering each colour agree, so the retained arrows extend to a
permutation within each colour. At most $3r\delta M$ outputs need
change for all sufficiently close tuples. The proportion of the first
colour is $p+O(\delta)$. Before completion its joint frequencies with
any prescribed finite list of ball types differ from those for $E$
by $O(\delta)$; completion changes $O_{r,R}(\delta M)$ radius-$R$
balls. Thus the two conditional laws can be placed in arbitrary fixed
neighbourhoods of $\nu_1,\nu_2$, which also proves their approximability.
Record the colour set and all changed inputs and old outputs at cost
$2^M M^{O_r(\delta M)}$. The two log-factorial speeds divided by $s_M$
are $p+O(\delta)+o(1)$ and $1-p+O(\delta)+o(1)$. Taking the upper
limit, letting $\delta\downarrow0$ and shrinking the target
neighbourhoods proves (i).

  (ii) The upper bound is compactness and upper
semicontinuity of $h^+$; the lower bound uses a subsequence realizing
$h^+$ near a maximizer.  The set of maximizers is compact and, by (i) and
affinity of $X$, closed under passing to the two halves of an invariant
splitting.  Maximize successively each of the countably many coordinates;
the intersection is one point, which admits no non-trivial invariant
splitting.  (iii) By Lemma~\ref{lem:gartner-ellis} some $X$ has
$\limsup>\liminf$ of the Laplace functional; at an ergodic maximizer $\nu$
of (ii), $X(\nu)+h^+(\nu)-r=\limsup>\liminf\ge X(\nu)+h^-(\nu)-r$, the last
inequality by restricting to a neighbourhood of $\nu$.
\end{proof}

For $r=2$, Section~\ref{sec:partial} shows that such a $\nu$ must also have infinite
orbits with exponential growth, $1\le h^-(\nu)<h^+(\nu)<2$, a
gap in the set of good approximating sizes, and an infinite block of short
cycles.

\section{Counting exponents are sofic dimensions}
\label{sec:P-R}

\subsection{The marked root relation}

\begin{theorem}\label{thm:h-equals-s}
For every $\nu\in\cX_r$, the marked root relation $\cR_\nu$ is sofic and
\[
 h^+(\nu)=\sdim(\cR_\nu),\qquad h^-(\nu)=\lsdim(\cR_\nu).
\]
\end{theorem}

The marks are needed: for a normal subgroup $N\lhd\Fr_r$ the exponents of
$\delta_N$ are the sofic dimensions of the group $\Fr_r/N$
(Example~\ref{ex:normal}), whereas the orbit relation of the conjugation
action on $\Sub(\Fr_r)$ is trivial at $\delta_N$.

\begin{proof}
\emph{Upper bound} ($\sdim\le h^+$, $\lsdim\le h^-$).  Fix a finite
observation set $E\subseteq\pfull{\cR_\nu}$ and $\epsilon>0$.  Each $f\in E$
coincides, on the pieces of a countable measurable partition of $\dom f$,
with words $T_w$; discard pieces of total measure $\epsilon$ and keep finitely
many.  Let the test set contain the letters, the projections onto the
retained pieces, the partial identities $p_w=T_w|_{\Fix T_w}$ for the words
needed, and the products expressing $f=T_wp$ on each piece.  For a
microstate $\phi$ with good parameters, each $\phi(T_i)$ is a partial
permutation of almost full domain (its trace tests force $\phi(T_i^{-1}T_i)$
to be almost the identity), and we complete it to $\sigma_i\in\Sym_d$.  The
tests $p_w^2=p_w$, $T_wp_w=p_w$ and their traces force the fixed set of
$w(\bsigma)$ to agree with the domain of $\phi(p_w)$ up to $O(\delta)d$
points, and products of the $p_w$ read joint fixed points; hence
$\mathrm T(\bsigma)$ lies in a prescribed neighbourhood $\cU$ of $\nu$.
Moreover $\phi|_E$ is determined, for each $f\in E$ outside
$(\epsilon+O_{E,\epsilon}(\delta))d$ points,
by $\bsigma$ and the images of the finitely many piece projections.
Therefore
\[
 |\mathrm{SA}|_E\le\#\{\bsigma:\mathrm T(\bsigma)\in\cU\}\cdot2^{O(d)}\cdot
   (d+1)^{|E|(\epsilon+O_{E,\epsilon}(\delta))d}.
\]
Letting $\delta\to0$ and then $\epsilon\to0$, with $\limsup$ or $\liminf$ in
$d$ on both sides, gives the upper bounds.

\emph{Lower bound.}  Take $E=\{T_1,\dots,T_r\}$ and fix a finite test.
Approximate each test element within $\epsilon$ by a \emph{finite rule}:
finitely many words, each applied on a cylinder event determined by the
unmarked ball of some radius $R$ around the root and finitely many binary
digits of the marks in that ball.  Collisions (two inputs with the same
output) are detected within radius $2R$ plus twice the word length and
removed; this changes at most one extra input per wrong input, so the rule
defines a partial bijection on every finite labelled Schreier graph with
digit-marks.  Given $\bsigma\in\Sym_d^r$ with $\mathrm T(\bsigma)$ close
to $\nu$, colour the points of $[d]$ by independent uniform digits.
The local frequencies concentrate around those of $\hat\nu$ (only $O(d)$
pairs of bounded-radius balls intersect), so some colouring makes the
finite rules into a microstate.  Equality in the limit is equality of
vertices, since the marks are almost surely distinct.

There is a minor issue with coincident letters.  Retain one index for
each distinct nonidentity $T_i$ and use $\sigma_i$ exactly on those
indices, and the identity for $1$.  If $T_i=T_j$ a.e., or $T_i=1$ a.e.,
the corresponding equality holds off at most $\eta d$ points of any
tuple sufficiently close to $\nu$, by the local return tests.  A change
on that set costs at most $O(\eta)$ in any fixed finite test.  The same
choice of representatives is used for every occurrence of an element
of the test list.  Thus for each $\eta>0$ sufficiently small there is a
neighbourhood $\cU'$ such that, for every large $d$,
\[
 |\mathrm{SA}(F,n,\delta,d)|_E\ \ge\
 \frac{\#\{\bsigma:\mathrm T(\bsigma)\in\cU'\}}
 {2^{rd}(d+1)^{r\eta d}} .
\]
Indeed the denominator bounds all choices of the discarded coordinates
given the retained ones.  Take the upper or lower exponent and send
$\eta$ to zero.  This proves the lower bounds and soficity.
\end{proof}

\subsection{Testing all finite colourings}

Let $\cR$ be generated by measure-preserving automorphisms
$T_1,\dots,T_r$ of $(X,\mu)$.  For a finite measurable partition $\mathcal Q$
of $X$, let $\nu_{\mathcal Q}$ be the law of the rooted Schreier graph of
$(T_i)$ at a $\mu$-random point, with vertices coloured by the cell of
$\mathcal Q$ containing them.  Coloured local laws, the closure of coloured
finite models, and the exponents $h^\pm_{\mathcal Q}=h^\pm(\nu_{\mathcal Q})$
are defined as before, counting pairs (tuple, colouring); if
$\nu_{\mathcal Q}$ is not approximable both are $-\infty$.  Since the number
of colourings with $K$ colours is $K^M=e^{o(s_M)}$, counting tuples that admit
some admissible colouring gives the same exponents.

\begin{proposition}\label{prop:colourings}
$\sdim(\cR)=\inf_{\mathcal Q}h^+_{\mathcal Q}$ and
$\lsdim(\cR)=\inf_{\mathcal Q}h^-_{\mathcal Q}$.  In particular $\cR$ is sofic
if and only if every $\nu_{\mathcal Q}$ is approximable.
\end{proposition}

\begin{proof}
For each $\mathcal Q$, the upper bound of Theorem~\ref{thm:h-equals-s},
with the projections onto the cells and their pull-backs along words added
to the test set, shows $\sdim\le h^+_{\mathcal Q}$ and $\lsdim\le
h^-_{\mathcal Q}$.  Conversely, for a given finite test, all test elements
agree, outside measure $\epsilon$, with words on finitely many measurable
pieces; let $\mathcal Q$ be a common refinement of these pieces.  Then the
pieces are unions of colour classes, and every pair (tuple, colouring) near
$\nu_{\mathcal Q}$ defines a microstate as in the lower bound of
Theorem~\ref{thm:h-equals-s}, retaining the distinct nonidentity letters.
The loss from repeated letters and the identity is at most $r\eta$ in
the exponent, as above.  For this fixed partition the number of possible
colourings costs only $o(d\log d)$ in the logarithm, so either exponent
is bounded below by $\inf_{\mathcal Q}h^\pm_{\mathcal Q}-r\eta$.
Let $\eta\downarrow0$.
Taking infima over tests gives the claim.
If a coloured law is approximable once, repetition with a bounded remainder
makes it approximable at all large sizes.
\end{proof}

\subsection{Removing the colours}

\begin{proposition}\label{prop:colour-coding}
Let $\eta$ be a local law of $r$ permutations with at most $2^a$ colours.
There is a local law $\widehat\eta\in\cX_{r+2+a}$ with
\[
 h^\pm(\widehat\eta)=\tfrac23+\tfrac13\,h^\pm(\eta).
\]
\end{proposition}

\begin{proof}
Give the colours distinct $a$-bit labels.  Replace every point $x$ by three
points $x_0,x_1,x_2$.  A new letter $\alpha$ is the $3$-cycle
$x_0\to x_1\to x_2\to x_0$, a new letter $\beta$ swaps $x_1,x_2$ and fixes
$x_0$; the old letters act as before on layer $0$ and trivially on layers
$1,2$; the $j$-th bit letter swaps $x_0,x_1$ if bit $j$ of the colour of $x$
is $1$ and is trivial otherwise.  Layer $0$ is the fixed set of $\beta$, and
the coloured and coded local statistics determine each other within bounded
radius (decoding conditions on the root lying in layer $0$, an event of
probability $1/3$).  Let $N=3m+l$, $0\le l<3$, the $l$ extra points being
fixed by all letters.

\emph{Lower bound.}  If a set of coloured tuples on $m$ points is closed
under relabelling, the corresponding exact codes on $N$ points number
$\frac{N!}{m!\,l!}\cdot\#\{\text{coloured tuples}\}$, since the triples can
be listed by their first points and only the numbering of the triples and
of the remainder is forgotten.  With $s_m/s_N\to1/3$ this gives
$h^\pm(\widehat\eta)\ge\frac23+\frac13h^\pm(\eta)$; no residue class of $N$
is discarded.

\emph{Upper bound.}  In a small neighbourhood of $\widehat\eta$, the
$3$-cycles of $\alpha$ on which $\beta$, the bit letters and the old letters
behave correctly cover at least $(1-\epsilon)N$ points, a condition of fixed
radius.  Keep them, regroup the other points into triples and a remainder,
and assign any allowed colour to each new triple. For each old
letter keep only layer-$0$ arrows between retained triples, restoring
the identity on the other layers. The omitted sources and unused targets
in layer $0$ have equal size, at most twice the number of discarded
points, since every lost arrow from a retained triple had a distinct
discarded target. Match them bijectively.  This changes $O_{a,r}(\epsilon N+1)$ outputs, moves the
decoded local law by $O(\epsilon+1/N)$ in each fixed radius, and has at most
$N^{O(\epsilon N+1)}$ preimages, by recording the locations and old values of changed
outputs. Given a target neighbourhood of $\eta$, first take the coded
neighbourhood sufficiently small and then $N$ sufficiently large.
The exact count above gives the upper bound in both limits: every
$m$ occurs and the exponent loss is $O_{a,r}(\epsilon)$.
\end{proof}

\subsection{Proof of \texorpdfstring{$(\mathrm P)\Leftrightarrow(\mathrm R)$}{the equivalence of (P) and (R)}}

\begin{theorem}\label{thm:P-R}
$(\mathrm P)\Leftrightarrow(\mathrm R)$.  More precisely, $(\mathrm R)$ for
the relations $\cR_\nu$, $\nu\in\cX_2$, implies $(\mathrm P)$, and
$(\mathrm P_{r'})$ for all $r'$ implies $(\mathrm R)$.
\end{theorem}

\begin{proof}
If $(\mathrm R)$ holds and $\nu\in\cX_2$, then $\cR_\nu$ is sofic and
generated by two automorphisms, so $h^+(\nu)=h^-(\nu)$ by
Theorem~\ref{thm:h-equals-s}.  Conversely assume $(\mathrm P)$, hence
$(\mathrm P_{r'})$ for all $r'$ (Proposition~\ref{prop:two-permutations}).
Let $\cR$ be sofic and generated by $T_1,\dots,T_r$.  For every finite
partition $\mathcal Q$, $\nu_{\mathcal Q}$ is approximable
(Proposition~\ref{prop:colourings}), and by
Proposition~\ref{prop:colour-coding} and $(\mathrm P_{r+2+a})$,
$h^+_{\mathcal Q}=h^-_{\mathcal Q}$.  Proposition~\ref{prop:colourings} now
gives $\sdim(\cR)=\inf_{\mathcal Q}h^+_{\mathcal Q}=
\inf_{\mathcal Q}h^-_{\mathcal Q}=\lsdim(\cR)$.  Both the upper and the lower
bound in Proposition~\ref{prop:colour-coding} are used; the special case of
normal subgroups (Example~\ref{ex:normal}) would not suffice for the
converse.
\end{proof}

\subsection{The question of Dykema, Kerr and Pichot}

Dykema, Kerr and Pichot introduced the sofic dimension of a finite set of
partial isomorphisms of a pmp equivalence relation and called a finite set
$F$ regular if its upper and lower sofic dimensions agree
\cite[Definition~2.8]{dkp2011orbit}.  They showed that the sofic dimension
of a finite \emph{dynamical} generating set (finite orthogonal sums of words in $F$, inverses
and the identity approximate every element of $\pfull{\cR}$ in Hamming
distance, Definition~2.4 of \cite{dkp2011orbit}) does not depend on
the choice of such a set,
for both the upper and the lower dimension
\cite[Theorem~4.1]{dkp2011orbit}, that ergodic finitely generated relations
are dynamically finitely generated \cite[Proposition~2.6]{dkp2011orbit},
and that treeable ergodic relations are regular
\cite[Corollary~7.5]{dkp2011orbit}.  In \cite[Remark~2.9]{dkp2011orbit} they
record that they know no example of a finite generating set of an
equivalence relation that is not regular.

\paragraph{From finite dynamical generators to all tests.}\label{par:dyn-tests}
Write $s^\pm_{\mathrm{DKP}}(F)$ for the two exponents of
\cite[Definition~2.1]{dkp2011orbit}.  We show directly that for a
finite dynamical generating set $F$ they are $\sdim(\cR),\lsdim(\cR)$,
respectively.  This avoids assuming that the orthogonal sums of words
are closed under complements of projections, an additional requirement
in \cite[Definition~2.7]{dykemaKerrPichot2012sofic}.

For any finite observation $E$, take $D=F\cup E$.  Each fixed test of
\cite{dkp2011orbit} on $D$ uses only finitely many partial maps
(orthogonal sums of words of bounded length) and products.  Include them
in a test of Section~\ref{sec:sofic-def}.  Counting restrictions to $E$
costs at most counting restrictions to $D$.  After taking infima, the
two exponents for $E$ are therefore bounded above by
$s^\pm_{\mathrm{DKP}}(D)=s^\pm_{\mathrm{DKP}}(F)$ by \cite[Theorem~4.1]{dkp2011orbit}.

Conversely observe $F$ and fix any test from Section~\ref{sec:sofic-def}.
Approximate each of its finitely many elements, including all tested
products, within $\epsilon$ by an orthogonal sum of words in $F$ and
inverses.  Keep $F$ and the identity exact.  Products and inverses of
these sums are again orthogonal sums of words, by distribution.  Use a
test of \cite{dkp2011orbit} on $F$ long enough to include these expressions
and the products in the distance formula of
\cite[Lemma~3.1(1),(8)]{dkp2011orbit}.  Its microstates preserve distances
on this list up to an error tending to zero with the tolerance: inverses
are preserved by the two inverse identities, and the distance formula
uses only traces of products.  Evaluating the approximants thus passes
each product test of length $k$ with error at most
$(k+1)\epsilon+o(1)$, by contractivity of partial composition, and each
trace test with error $\epsilon+o(1)$.  Choose $\epsilon$ first, then the
tolerance.  Restrictions to $F$ have been preserved exactly, so both
exponents are bounded below by $s^\pm_{\mathrm{DKP}}(F)$.  The comparisons apply also
to empty model sets.

\begin{lemma}\label{lem:ergodic-marks}
If $\nu\in\cX_r$ is ergodic and its components are almost surely infinite,
then $\cR_\nu$ is ergodic.
\end{lemma}

\begin{proof}
Let $f=\one_A$ for an $\cR_\nu$-invariant set $A$, and let
$g=\E[f\mid\text{unmarked rooted graph}]$.  Moving the root commutes with
forgetting marks and preserves the conditional i.i.d.\ law of the marks, so
$g$ is root-invariant, hence a.s.\ equal to a constant $c$.  Choose
a local $0\le f'\le1$ of radius $k$ with $\norm{f-f'}_1<\epsilon$.
For every word $w$, $\norm{f-f'\circ T_w}_1<\epsilon$ by invariance.
Take $w$ by choosing a length uniformly from $1,\ldots,L$ and then
independent uniform letters and inverses, allowing cancellations.
Condition on both $w$ and the unmarked rooted graph.  If the two roots
are at distance greater than $2k$, the two local functions use disjoint
marks.  Their conditional means are $g'$ and $g'\circ T_w$, where
$g'$ is the conditional mean of $f'$ given the unmarked graph and
$\norm{g'-c}_1<\epsilon$.  Consequently
\[
 |c-c^2|\le 4\epsilon+\P\{\operatorname{dist}(o,T_wo)\le2k\}.
\]
Indeed $c=\E[f^2]$, replacing the two factors costs $2\epsilon$,
and replacing the conditional means by $c$ costs at most $2\epsilon$.

On each infinite component, the walk operator is a self-adjoint
contraction on $\ell^2$ of counting measure.  A fixed vector has zero
Dirichlet energy and is constant by connectivity, hence vanishes.
The range of $I-P$ is therefore dense, and the Ces\`aro averages of
$P^j$ converge strongly to zero by telescoping on this range.  Test
against the indicator of the finite $2k$-ball and use bounded convergence
over the graphs.  Letting $L\to\infty$ and then $\epsilon\downarrow0$
gives $c=c^2$.
\end{proof}

\begin{corollary}\label{cor:DKP}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(\mathrm Z)$ holds.
\item Every finite dynamical generating set of every ergodic pmp
equivalence relation is regular in the sense of
\cite[Definition~2.8]{dkp2011orbit}.
\end{enumerate}
In other words, the large deviation problem for Lee--Yang zeros over all
bases is equivalent to the question, raised in
\cite[Remark~2.9]{dkp2011orbit} for finite generating sets, restricted to
finite dynamical generating sets of ergodic relations.
\end{corollary}

\begin{proof}
(i)$\Rightarrow$(ii): let $F$ be a finite dynamical generating set of an
ergodic $\cR$.  If $\cR$ is not sofic both dimensions are $-\infty$.
Otherwise extend each partial isomorphism of $F$ to an automorphism in
the full group.  Indeed, its unmatched domain and range have equal
measure.  Enumerate the words in $F$ and inverses, matching all still
unmatched points carried by each word into the remaining range.
The two leftover sets have equal measure and no word joins them.
Since $F$ generates the relation and the saturation of any positive
measure set is conull by ergodicity, both leftovers are null.  The
extensions still generate $\cR$ as a relation.  Now
Theorems~\ref{thm:Z-P} and~\ref{thm:P-R} give approximation regularity,
hence regularity of $F$ by the finite-test comparison on
page~\pageref{par:dyn-tests}.

(ii)$\Rightarrow$(i): if $(\mathrm Z)$ fails, then $(\mathrm P_r)$ fails for
some $r$ (Theorem~\ref{thm:Z-P}), hence $(\mathrm P_2)$ fails
(Proposition~\ref{prop:two-permutations}), and
Proposition~\ref{prop:ergodic} and Proposition~\ref{prop:slow-growth} give
an ergodic $\nu\in\cX_2$ with infinite components and $h^-(\nu)<h^+(\nu)$.
By Lemma~\ref{lem:ergodic-marks} and Theorem~\ref{thm:h-equals-s},
$\cR_\nu$ is ergodic, sofic, and not approximation regular.  It has a finite
dynamical generating set $F$ \cite[Proposition~2.6]{dkp2011orbit}.
By the same finite-test comparison, the upper and lower dimensions of
$F$ are those of $\cR_\nu$ and hence differ
(see also \cite[Theorem~4.1, Definition~4.2]{dkp2011orbit}).
\end{proof}

\begin{remark}\label{rem:DKP-scope}
Remark~2.9 of \cite{dkp2011orbit} mentions finite generating sets in
general.  Corollary~\ref{cor:DKP} addresses the dynamical case for
ergodic relations.  Theorem~\ref{thm:P-R} itself applies also to
nonergodic sofic relations generated by finitely many automorphisms.
\end{remark}

\subsection{Examples and comparison with cost}

\begin{example}[Normal subgroups]\label{ex:normal}
Let $N\lhd\Fr_r$ and $\Gamma=\Fr_r/N$.  Then $\delta_N\in\cX_r$ if and only
if $\Gamma$ is sofic, and $h^\pm(\delta_N)$ equal the upper and lower sofic
dimensions of the group $\Gamma$ in the sense of
\cite[\S2--3]{dykemaKerrPichot2012sofic}.  Indeed, for each radius the
conditions ``words trivial in $\Gamma$ fix almost every point, non-trivial
words fix almost no point'' form a neighbourhood basis of $\delta_N$, and
they translate to and from the multiplicativity and trace tests of sofic
approximations of $\Gamma$ restricted to the generators; recovering the
images of the other group elements costs at most $2^MM^{\epsilon M}$.  Hence,
by \cite[Theorems~4.10, 4.12 and Corollary~4.11]{dykemaKerrPichot2012sofic},
$h=1-1/|\Gamma|$ for amenable $\Gamma$ and $h=r$ for $\Gamma=\Fr_r$, and for
the fundamental group of a closed orientable surface of genus $g\ge2$,
written as $\Fr_2*_{\Z}\Fr_{2g-2}$, the amalgamation formula gives
$h=2g-1$.
\end{example}

\begin{proposition}[Cost]\label{prop:cost}
For $\nu\in\cX_r$ let $C(\cR_\nu)$ be the cost
\cite{gaboriau2000cout}.  Then $h^-(\nu)\le h^+(\nu)\le C(\cR_\nu)$.  If
$\cR_\nu$ is ergodic and treeable, then
$h^-(\nu)=h^+(\nu)=C(\cR_\nu)=1+\beta_1^{(2)}(\cR_\nu)-\beta_0^{(2)}(\cR_\nu)$.
\end{proposition}

\begin{proof}
The inequality $h^-\le h^+$ is immediate. For $h^+\le C$ compare
\cite[Proposition~4.5]{dkp2011orbit} in the ergodic case. Here is
the counting argument without ergodicity. Fix a countable graphing
$(u_j)$ of finite cost, a finite observation set $E$ and $\epsilon>0$.
As in the upper bound of Theorem~\ref{thm:h-equals-s}, approximate
each $f\in E$ off a set of measure at most $\epsilon$ by finitely many
words in the graphing on disjoint measurable pieces. Only finitely many
$u_j$ occur. Test their domain projections and inverses as well as the
products and pieces in those expressions. If $p_j$ is the measure of
the domain of $u_j$, its microstate has domain size at most
$(p_j+o(1))d$ by multiplicativity and trace, hence at most
$2^d d^{(p_j+o(1))d}$ choices. The piece projections take $e^{O(d)}$
choices up to vanishing Hamming errors. The words now determine all
images in $E$ except on at most $(\epsilon+o(1))d$ inputs per map.
The resulting exponent is at most $\sum_j p_j+|E|\epsilon$ as the
tolerance tends to zero. Take $\epsilon\downarrow0$, then the supremum
over observations and the infimum over graphings, and use
Theorem~\ref{thm:h-equals-s}. In the treeable ergodic case
\cite[Corollary~7.5]{dkp2011orbit} gives $\sdim=\lsdim=C$, and
\cite[Th\'eor\`eme~IV.1]{gaboriau2000cout} and
\cite[Corollaire~3.23]{gaboriau2002invariants} identify the cost of a
treeable relation with $1+\beta_1^{(2)}-\beta_0^{(2)}$.
\end{proof}

The inequality $1+\beta^{(2)}_1-\beta^{(2)}_0\le C$ holds in general
\cite{gaboriau2002invariants}, but neither it nor the upper bound by the cost
compares $h^\pm$ with the $\ell^2$-Betti numbers.  When the selected relation
is the Bernoulli orbit relation of a product of two infinite countable
groups, the cost is $1$ by the preprint \cite[Theorem~1.1]{khezeli2026products},
and then $h^\pm=1$ by Proposition~\ref{prop:cost} and the lower
bound of Proposition~\ref{prop:slow-growth}, since the classes are
infinite almost surely. See also
\cite[Proposition~2.14]{dykemaKerrPichot2012sofic}. This application
depends on the fixed-price preprint.

\section{Random regular graphs}
\label{sec:P-G}

\subsection{From involutions to regular graphs}

Let $d\ge3$ and $q=2d-1$.  Let $K\subseteq\cX_q$ be the closed set of local
laws under which, almost surely, every letter is an involution, exactly $d$
letters move the root, and their $d$ images are distinct.  Deleting the fixed
loops and identifying each pair of opposite arrows with one uncoloured edge
defines a continuous map $\Pi:K\to\cP(\cG^\bullet_d)$.

\begin{lemma}[Completion]\label{lem:completion}
Let $\Gamma$ be a simple graph on $[n]$ of maximum degree $d$ whose total
deficiency $D=\sum_v(d-\deg v)$ is even and at most $c_dn$ for a small
constant $c_d>0$.  Then $\Gamma$ can be made $d$-regular and simple by
changing $O(D)$ edges.
\end{lemma}

\begin{proof}
Pick two deficient slots at $u,v$ (possibly $u=v$ with deficiency at least
two).  Since only $O_d(1)$ edges meet the closed neighbourhoods of $u$ and
$v$ and there are linearly many edges, some edge $xy$ avoids them; replace
it by $ux$ and $vy$.  This keeps the graph simple and lowers $D$ by two.
\end{proof}

\begin{proposition}\label{prop:involutions}
For every $\mu\in\cP(\cG^\bullet_d)$, without any hypothesis,
\[
 a_d^+(\mu)\le\max\{h^+(\nu):\nu\in K,\ \Pi\nu=\mu\},\qquad
 a_d^-(\mu)\ge\sup\{h^-(\nu):\nu\in K,\ \Pi\nu=\mu\}
\]
(with $\max\varnothing=-\infty$).  Consequently $(\mathrm P)$ implies
$(\mathrm G_d)$ for every $d\ge3$, with
$a_d(\mu)=\max\{h(\nu):\nu\in K,\ \Pi\nu=\mu\}$.
\end{proposition}

\begin{proof}
\emph{Upper bound.}  Every simple $d$-regular graph has a proper edge
colouring with $q$ colours, obtained greedily since at most $2d-2$ colours
are blocked at an edge.  Turning each colour class into an involution
fixing the uncovered points gives a $q$-tuple whose local law lies in $K$
and maps to $L(\Gamma)$.  Hence the number of graphs with $L(\Gamma)$ in a
closed neighbourhood $B$ of $\mu$ is at most the number of tuples with local
law in $K\cap\Pi^{-1}(B)$.  Covering this compact set by finitely many small
neighbourhoods and using the upper semicontinuity of $h^+$, then shrinking
$B$, gives the first inequality.

\emph{Lower bound.}  Let $\nu\in K$, $\Pi\nu=\mu$.  For a tuple in a small
neighbourhood of $\nu$ at most $\delta n$ points violate the defining local
conditions.  Keep the involution edges with both ends good; at most
$q\delta n$ arrows join good and bad points, so the resulting simple graph
has deficiency $O_d(\delta n)$, and Lemma~\ref{lem:completion} completes it.
In every fixed radius, outside $O_{d,R}(\delta n)$ points near violations or
edits, the uncoloured ball is the image of the coloured one, so the output
lies in a prescribed neighbourhood of $\mu$.  A tuple is recovered from its
output by recording the edits, the removed arrows and the colours of the
edges, at most $e^{O_d(n)}n^{O_d(\delta n)}$ possibilities.  Since all
sufficiently large $n$ were used, $a^-_d(\mu)\ge h^-(\nu)-O_d(\delta)$.

Under $(\mathrm P)$, $(\mathrm P_q)$ holds (Proposition~\ref{prop:two-permutations}),
so the two bounds coincide and $a^+_d=a^-_d$; Lemma~\ref{lem:ldp-compact}
gives $(\mathrm G_d)$.
\end{proof}

\subsection{Reading two permutations from an uncoloured cubic graph}

\begin{theorem}\label{thm:cubic-gadget}
There is a continuous map $\Psi:\cX_2\to\cP(\cG^\bullet_3)$ such that,
writing $a^\pm_{3,104}$ for the exponents of $\cG_{n,3}$ computed along the
subsequence $n=104M$,
\begin{equation}\label{eq:cubic-identity}
 a^\pm_{3,104}(\Psi\nu)=1+\frac{h^\pm(\nu)-1}{104}
 \qquad\text{for every }\nu\in\cX_2 .
\end{equation}
No hypothesis is needed.
\end{theorem}

\paragraph{Construction.}
Start from $\bsigma=(\sigma_1,\sigma_2)\in\Sym_M^2$.  Replace each point $x$
by a $4$-cycle (the \emph{square}) with vertices $x^1,x^2,x^3,x^4$ in
cyclic order. The first two positions send arrows and the last two
receive them (Figure~\ref{fig:cubic-unit}).

\emph{Encode the directions.} Put $(a_1,a_2,a_3,a_4)=(5,6,7,8)$.  For $i=1,2$ and every
$x$, join $x^i$ to $(\sigma_ix)^{i+2}$ by a path of length $a_i+a_{i+2}$ with
new internal vertices, and attach a pendant leaf to the internal vertex at
distance $a_i$ from $x^i$ (the \emph{mark}).  Fixed points of $\sigma_i$
still join distinct terminals $x^i\ne x^{i+2}$, and different arrows use
disjoint paths, so the intermediate graph is simple; its square vertices
and marks have degree $3$, the other internal path vertices degree $2$, the
leaves degree $1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,
  path site/.style={circle,draw=edgeink,fill=white,inner sep=1.8pt},
  leaf/.style={circle,draw=accentink,fill=white,inner sep=2.2pt,line width=1.1pt}]
  \draw (0,.83) rectangle (1.66,-.83);
  \draw[densely dashed] (-.88,.83)--(0,.83) (-.88,-.83)--(0,-.83);
  \node at (.83,0) {$x$};
  \node[vertex,label=above:$x^4$] at (0,.83) {};
  \node[vertex,label=below:$x^3$] at (0,-.83) {};
  \foreach \i/\side/\endpos/\dist/\target/\where in
    {1/1/12/5/3/above,2/-1/14/6/4/below}{
    \begin{scope}[shift={(1.66,.83*\side)},x=.59cm]
      \draw (0,0)--(\endpos,0);
      \node[vertex,label=\where:$x^\i$] at (0,0) {};
      \node[vertex,label=right:{$(\sigma_{\i} x)^{\target}$}] at (\endpos,0) {};
      \pgfmathtruncatemacro{\lastsite}{\endpos-1}
      \foreach \j in {1,...,\lastsite}{
        \ifnum\j=\dist
          \draw[draw=accentink] (\j,0)--(\j,.76*\side) node[leaf] {};
          \node[port mark] at (\j,0) {};
        \else
          \node[path site] at (\j,0) {};
        \fi
      }
      \pgfmathtruncatemacro{\farlen}{\endpos-\dist}
      \node at ({\dist/2},.42*\side) {$\dist$};
      \node at ({(\endpos+\dist)/2},.42*\side) {$\farlen$};
    \end{scope}
  }
  \draw[edgeink!30,thin] (-1,-2.04)--(11.65,-2.04);
  \begin{scope}[shift={(0,-3.18)}]
    \node[font=\small\bfseries,anchor=west] at (-1,.72) {Path vertex};
    \draw (-.94,0)--(.66,0);
    \node[path site] at (-.14,0) {};
    \node at (1.2,0) {$\longmapsto$};
    \draw (1.8,0)--(2.37,0)--(3.17,.53)--(3.97,0)--(3.17,-.53)
      --(2.37,0) (3.17,.53)--(3.17,-.53) (3.97,0)--(4.54,0);
    \foreach \x/\y in {2.37/0,3.17/.53,3.97/0,3.17/-.53}
      \node[vertex] at (\x,\y) {};
    \node[font=\small\bfseries,anchor=west] at (5.23,.72) {Pendant leaf};
    \draw[accentink] (5.37,0) node[port mark] {}--(6.28,0) node[leaf] {};
    \node at (6.88,0) {$\longmapsto$};
    \draw[accentink] (7.5,0) node[port mark] {}--(8.38,0);
    \draw (8.38,0)--(9.35,.53)--(9.56,0)--(9.35,-.53)--(8.38,0)
          (9.35,.53)--(10.76,0)--(9.35,-.53)
          (9.56,0)--(10.76,0);
    \foreach \x/\y in {8.38/0,9.35/.53,9.35/-.53,9.56/0,10.76/0}
      \node[vertex] at (\x,\y) {};
  \end{scope}
\end{tikzpicture}
\caption{One unit of the cubic code. Before expansion, each outgoing
path has a single mark with a pendant leaf. The distances to the mark
sum to $12$ or $14$. Dashed stubs receive the two incoming paths.
The lower row shows the replacements that make the graph cubic.}
\label{fig:cubic-unit}
\end{figure}

\emph{Make every degree three.} Replace each degree-$2$ vertex by a diamond
$K_4-e$ whose two degree-$2$ vertices are attached to the two former
neighbours, and replace each leaf by a copy of $K_4$ with one edge
subdivided, the subdivision vertex being joined to the mark.  The result is
a simple cubic graph. Each path has one mark, leaving $10$ and $12$
internal vertices to replace. The number of vertices per point is
\[
 \underbrace{4}_{\text{square}}+
 \underbrace{2}_{\text{marks}}+
 \underbrace{2\cdot5}_{\text{leaf gadgets}}+
 \underbrace{(10+12)\cdot4}_{\text{path diamonds}}=104.
\]

The \emph{unit} of $x$ consists of its square and the two outgoing paths with
their gadgets.  Define $\Psi\nu$ as the law of the uncoloured rooted
component when the root is uniform among the $104$ vertices of the unit of a
$\nu$-distributed root.  Each fixed-radius frequency of the output is a
linear function of finitely many coordinates of $\mathrm T(\bsigma)$, so
$\Psi$ extends continuously to $\cX_2$.

\paragraph{Decoding.}
Keep only edges lying on triangles.  The non-trivial components are exactly
diamonds: those of the paths and the $K_4-e$ inside each leaf gadget (the
subdivision vertex lies on no triangle, and no triangle crosses gadgets).  A
diamond whose two terminals have the same outside neighbour is in a leaf
gadget. In every other diamond the terminals have distinct outside
neighbours. Contract the five vertices of each leaf gadget to a leaf
and each remaining diamond to a degree-$2$ vertex.

In the recovered graph the only $4$-cycles are the squares, since all
connecting paths have length at least $12$. From a square vertex, following its path
to the mark gives the distance $5,6,7$ or $8$, which identifies the position
$1,2,3,4$; this recovers the letters and the directions of arrows.  All of
this is done within a fixed radius $b$.

\begin{proof}[Proof of Theorem~\ref{thm:cubic-gadget}]
\emph{Counting exact codes.}  Let $S\subseteq\Sym_M^2$ be closed under
simultaneous conjugation and let $n=104M$.  The labelled cubic graphs on
$[n]$ that are codes of tuples in $S$ number
\begin{equation}\label{eq:cubic-count}
 |S|\cdot\frac{n!}{M!}\cdot e^{O(n)}.
\end{equation}
To see this, count the $|S|n!$ choices of an input pair and a
labelling of its expanded graph. Each output admits all $M!$
numberings of the squares, since $S$ is invariant under relabelling.
A numbering determines the input by decoding. It also identifies the
vertices of each unit as a set, leaving at most $104!$ ways to assign
the positions in that unit. Thus the multiplicity lies between $M!$
and $M!(104!)^M$, even for disconnected inputs with automorphisms.
With $s_M/s_n\to1/104$, continuity of
$\Psi$ and \eqref{eq:cubic-count} give the lower bounds in
\eqref{eq:cubic-identity}.

\emph{Repairing nearby graphs.}  Call a vertex good if its ball of radius
$10b+10$ occurs in some exact code. Here $b$ is chosen in advance
to bound both the diameter of a unit and the radius needed to read
the unit and all its ports from any of its vertices. If $L(\Gamma)$ is
sufficiently close to $\Psi\nu$, at least $(1-\delta)n$ vertices are good.
Keep every unit identified by a good vertex. If two such units meet,
the good vertices are at distance at most $2b$. Their decoding balls
lie inside one witnessed exact-code ball, so the units coincide.
The same argument for adjacent units verifies that every edge between
them joins an outgoing port to the matching incoming terminal. This
also verifies arrows with both ends in the same unit. The retained
arrows therefore form partial bijections, one for each letter.

At most $\delta n$ vertices remain and their number is divisible by $104$.
They are regrouped into new units, and the two partial
bijections are completed.  This deletes the at most $3\delta n$ edges at
the remaining vertices. The completed graph is cubic on the same
vertices, so the number of additions equals the number of deletions.
Thus at most $6\delta n$ edges change.  Given the repaired graph, the original is
specified by the set of added edges and the list of removed vertex pairs,
at most $2^{3n/2}(1+3\delta n)n^{6\delta n}$ possibilities,
i.e.\ a loss of at most $6\delta+o(1)$ in the exponent normalized
by $s_n$.

The decoded tuple has local law in a prescribed neighbourhood of
$\nu$: two-permutation balls are read from uncoloured balls of fixed radius
conditionally on the root being vertex $x^1$ of a square (probability
$1/104$), and the edits affect $O_R(\delta n)$ balls.  Applying
\eqref{eq:cubic-count} to the set of tuples in that neighbourhood, taking
$\limsup$ or $\liminf$ in $M$ and then shrinking the neighbourhoods gives the
upper bounds.
\end{proof}

\subsection{Proof of the main theorem}

\begin{theorem}\label{thm:main-proof}
For any fixed $J>0$, the following assertions are equivalent.
\[
 (\mathrm Z),\quad (\mathrm Z_J),\quad (\mathrm P_2),\quad
 (\forall r\ge1,\ \mathrm P_r),\quad (\mathrm R),\quad
 (\mathrm G_3),\quad (\forall d\ge3,\ \mathrm G_d).
\]
\end{theorem}

\begin{proof}
Theorem~\ref{thm:Z-P} and Proposition~\ref{prop:two-permutations} give the
equivalence of the first four assertions.  Theorem~\ref{thm:P-R} gives
$(\mathrm P_2)\Leftrightarrow(\mathrm R)$.  By
Proposition~\ref{prop:involutions}, $(\mathrm P_2)$ implies
$(\mathrm G_d)$ for all $d\ge3$, which includes $(\mathrm G_3)$.
Conversely, assume $(\mathrm G_3)$.  The LDP over all even $n$ holds along the subsequence
$n=104M$ with the same rate (Lemma~\ref{lem:ldp-compact}), so
$a^+_{3,104}=a^-_{3,104}$ everywhere, in particular at $\Psi\nu$, and
\eqref{eq:cubic-identity} gives $h^+(\nu)=h^-(\nu)$ for every
$\nu\in\cX_2$, which is $(\mathrm P)$.
\end{proof}

\section{Unconditional results on the exponents}
\label{sec:partial}

The four statements of the main theorem are open.  This section collects
what can be proved about $h^\pm$ without them: a formula for laws of slow
growth, a formula when short cycles form finite blocks, and a gap in the
sizes of good approximations that any counterexample must exhibit.

\subsection{Slow growth}

For a rooted Schreier graph let $C$ be the component of the root, $B_j$ the
ball of radius $j$ in the underlying undirected graph, and $1/|C|=0$ if $C$
is infinite.

\begin{proposition}\label{prop:slow-growth}
For every $\nu\in\cX_r$, $h^-(\nu)\ge1-\E_\nu[1/|C|]$.  If
$\liminf_jj^{-1}\log|B_j|=0$ $\nu$-almost surely, then
$h^+(\nu)=h^-(\nu)=1-\E_\nu[1/|C|]$.  For $r=2$, $h^+(\nu)=2$ holds only for
the free law $\delta_{\{1\}}$.  Consequently, if $(\mathrm P)$ fails there is
an ergodic $\nu\in\cX_2$ whose components have exponential growth almost
surely and with $1\le h^-(\nu)<h^+(\nu)<2$.
\end{proposition}

\begin{proof}
\emph{Lower bound.}  For tuples near $\nu$ the number of orbits divided by
$M$ is close to $\E_\nu[1/|C|]$ (components of size larger than $L$
contribute at most $1/L$, and the rest is local).  The stabilizer of a tuple
under simultaneous conjugation is determined by the image of one point in
each orbit, so it has at most $M^{\#\text{orbits}}$ elements, and the
conjugacy class of a good tuple, which consists of good tuples, has at least
$M!/M^{\#\text{orbits}}$ elements.

\emph{Upper bound under slow growth.}  Fix $\delta>0$.  For $R$ large, in
any tuple close to $\nu$ at least $(1-\delta)M$ points have some $j\le R$
with $|B_j|\le(1+\delta)^j$.  Repeatedly cut out, around a remaining good
point, the ball just inside the first radius at which the ball of the
remaining induced graph grows by a factor at most $1+\delta$; at most
$2r\delta$ times its size in arrows cross its boundary.  Isolate the
leftover bad points.  After removing $O_r(\delta M)$ arrows and completing
partial bijections separately inside each connected piece, all orbits
have size at most $K(r,R)$, and the number of orbits did not decrease.
Indeed, for each letter the numbers of missing inputs and outputs in
a piece are equal. There are at most $2r\delta M$ crossing arrows from
the ball cuts and at most $2r\delta M$ further arrows at leftover points.  Tuples whose orbits
all have at most $K$ points, with $n_i$ orbits of type $i$ among $D$ types,
number at most $M!/\prod_in_i!\le M!\,D^c/c!$ with $c=\sum n_i$; so the
normalized count is at most $1-\E_\nu[1/|C|]+O_r(\delta)+o(1)$, the
reconstruction of removed arrows costing $M^{O_r(\delta M)}$.

\emph{The value $2$.}  If a non-trivial reduced word fixes a positive
fraction of points, every approximating tuple contains $\delta M$
vertex-disjoint short cycles; hiding one input on each, as in
Proposition~\ref{prop:speed}, shows that such tuples are a fraction
$M^{-\delta M}e^{O(M)}$, so $h^+<2$.  Otherwise $\nu$ is the free law and
$h^-=2$ by exposing balls of uniform permutations.  The last assertion
combines this with Proposition~\ref{prop:ergodic}; growth is a
root-invariant property, and ergodic laws of finite orbits have slow growth.
\end{proof}

\subsection{Finite blocks of short cycles}

Treat each arrow of a Schreier graph as an undirected edge (a loop has
length $1$, two parallel edges form a cycle of length $2$).  For $\ell\ge1$,
call two edges $\ell$-related if they lie on a common simple cycle of length
at most $\ell$; the classes of the transitive closure are the
\emph{$\ell$-blocks}.  For a block $\mathsf B$ put
$b(\mathsf B)=|E(\mathsf B)|-|V(\mathsf B)|+1$ and
\[
 D_\ell(\nu)=\E_\nu\sum_{\mathsf B\ni o}\frac{b(\mathsf B)}{|V(\mathsf B)|},
\]
the sum over the $\ell$-blocks containing the root $o$.

\begin{theorem}\label{thm:blocks}
Let $\nu\in\cX_r$ and suppose that for every $\ell$ all $\ell$-blocks at the
root are finite $\nu$-almost surely (no uniform bound on their size is
assumed).  Then
\[
 h^+(\nu)=h^-(\nu)=r-\sup_{\ell\ge1}D_\ell(\nu).
\]
In particular a counterexample to $(\mathrm P)$ must have, for some fixed
$\ell$, an infinite $\ell$-block at the root with positive probability.
\end{theorem}

\begin{proof}
\emph{Upper bound.}  Let $D_{\ell,K}$ be the contribution of blocks with at
most $K$ edges; it is a local functional.  In a finite model,
$MD_{\ell,K}$ is the sum of $b(\mathsf B)$ over such blocks.  Keep a spanning
tree of each and hide the outputs of the other arrows; each hidden output
is recovered from a word of length at most $K$ along the tree, so the model
is determined by the visible outputs (at most $M$ choices each) and
$e^{O_{r,K}(M)}$ auxiliary data.  Hence $h^+\le r-D_{\ell,K}$; let
$K\to\infty$ and take the infimum over $\ell$.

\emph{Lower bound.}  Fix a neighbourhood given by radius-$R$ frequencies and
put $\ell=2R+1$.  Choose $K\ge1$ so large that with small probability a vertex
within distance $R$ of the root meets an $\ell$-block with more than $K$
edges, and a finite model on $m$ points whose radius-$R$ statistics,
proportion of such bad vertices, and $D_{\ell,K}$ are $\eta$-close to those
of $\nu$. Split each block with more than $K$ edges into single
edges and keep the smaller blocks intact. A loop forms a block by itself,
since it shares no simple cycle with any other edge. Thus every edge
split off has two distinct endpoints and contributes zero cycle rank.
Writing $A$ for the resulting clusters, we obtain
\[
 \sum_A(|V(A)|-1)=\sum_A\big(|E(A)|-b(A)\big)
 =m\big(r-D_{\ell,K}(\text{model})\big).
\]
Replace every vertex by a fibre of size $k$ and, over
each cluster $A$, put a trivial $k$-sheeted cover, the identification of
fibres along $A$ being chosen freely at all but one vertex of $A$,
independently for different clusters.  This gives exactly
$(k!)^{\sum_A(|V(A)|-1)}=(k!)^{m(r-D_{\ell,K}(\text{model}))}$ distinct
tuples.  For a good root, every closed walk of length at most $2R+1$ splits
into simple cycles of length at most $\ell$, each inside a small block and
hence trivial on fibres, and backtracks; so radius-$R$ balls at good roots
are the same for every choice.  Adding fixed points for $M=km+j$ and
letting $M\to\infty$ with $m$ fixed gives the lower bound along all $M$.
\end{proof}

\subsection{A gap in good sizes}

\begin{proposition}\label{prop:size-gap}
Suppose $(\mathrm P)$ fails, and let $\nu\in\cX_2$ be ergodic with infinite
orbits and $1\le a=h^-(\nu)<b=h^+(\nu)<2$.  Let $S_k(\cU)$ be the number of
simultaneous conjugacy classes of transitive pairs in $\Sym_k^2$ with local
law in $\cU$.  For every $(a-1)/(b-1)<\theta<1$ and every $\epsilon>0$ with
$(a-1+\epsilon)/\theta<b-1-\epsilon$, there are a neighbourhood $\cU\ni\nu$
and infinitely many $N$ such that
\[
 \frac{\log S_k(\cU)}{s_k}\le\frac{a-1+\epsilon}{\theta}
 \qquad\text{for all }N^\theta\le k\le N/\log N,
\]
while in every neighbourhood the ratio exceeds $b-1-\epsilon$ for infinitely
many $k$.
\end{proposition}

\begin{proof}
Transitive pairs have conjugacy classes of size between $k!/k$ and $k!$, so
the upper and lower local exponents of $S_k$ are $b-1$ and $a-1$,
respectively, provided we may restrict to transitive pairs. To justify
this restriction, the orbit count divided by $k$ is the empirical
mean of $1/|C|$, a continuous statistic with value zero at $\nu$.
Given $\delta>0$, all pairs in a sufficiently small neighbourhood
therefore have at most $\delta k$ orbits. Choose one point per orbit
and cyclically permute the first-letter images there. Deleting one
arrow in each orbit leaves the underlying graph of that orbit connected
(the arrow belongs to a permutation cycle), and the new arrows join
the orbits. The change affects $O_R(\delta k)$ radius-$R$ balls and
has at most $2^k k^{\delta k}$ preimages by recording the changed
points and old images. Starting inside a smaller neighbourhood and
letting $\delta\downarrow0$ gives the claimed restriction for both
exponents.  Take $N$ in a sequence along which all pairs in some
neighbourhood $\cV$ number at most $\exp((a+\epsilon/3)s_N)$, and $\cU$ so
small that disjoint unions of pairs from $\cU$ plus at most $N/\log N$ fixed
points stay in $\cV$.  For $N=mk+\ell$, $0\le\ell<k$, disjoint unions of $m$
transitive pairs from $\cU$ and $\ell$ fixed points, distributed over the
blocks of $[N]$, give at least
$\frac{N!}{(k!)^mm!\,\ell!}\big(\frac{k!}{k}S_k(\cU)\big)^m$ pairs in $\cV$.
In the stated range $s_m+s_\ell+m\log k=o(s_N)$ and $ms_k/s_N\ge\theta-o(1)$,
uniformly; comparing the two bounds gives the claim.
\end{proof}

Thus, if for every ergodic law with infinite orbits the sizes $k$ at which
the upper exponent is approached to a given accuracy could be chosen along
a sequence with $\log k_{j+1}/\log k_j\to1$, statement $(\mathrm P)$ would
follow.  We do not know how to prove this, nor how to construct a law
exhibiting the gap.  Large deviation principles at speed $n$ for local
statistics \cite{bordenaveCaputo2016neighborhood,baldassoPereiraReis2026marked}
assign infinite rate to non-tree local laws and do not resolve their
costs at the $n\log n$ scale.

\section{Examples: computable costs}
\label{sec:examples}

This section is independent of Sections~\ref{sec:Z-P}--\ref{sec:partial};
the equivalence theorem does not use it.  Section~\ref{sec:rank-one} is
complete.  Sections~\ref{sec:segment} and~\ref{sec:triangle} compute costs of
specific zero measures to two orders; the upper bounds use wiring
counts from companion papers of this series, which we state as inputs.
The local comparison for the triangle and the selection cost are proved in
Appendix~\ref{app:triangle}. Throughout this section and the appendix
we use the continuous endpoint convention $0\log 0=0$.

\subsection{Cycle rank one}
\label{sec:rank-one}

Let $G$ have $r=1$.  Its only connected $j$-sheeted cover is, up to
isomorphism, the cover $H_j$ in which the cycle of $G$ lifts to one cycle of
$j$ times its length; let $\nu_j=\nu_{H_j}$.  Then $\nu_j\to\nu_\infty$.

\begin{theorem}\label{thm:rank-one}
For every base with $r=1$ and every ferromagnetic $J$, $(\mathrm Z_{G,J})$
holds with rate
\[
 I(\nu)=\min\Big\{\sum_{j\ge1}\frac{x_j}{j}:\ x_j\ge0,\ \sum_jx_j\le1,\
   \nu=\nu_\infty+\sum_jx_j(\nu_j-\nu_\infty)\Big\}
\]
($\min\varnothing=+\infty$).  If at a real activity $z>0$ the transfer matrix
around the cycle has eigenvalues $g>g'>0$ and $t=g'/g$, then for every
$\lambda\in\R$
\[
 \lim_M\frac1{s_M}\log\E_0P_H(z)^{\lambda s_M/M}
 =\lambda\log g+\big(\lambda\log(1+t)-1\big)_+ .
\]
\end{theorem}

\begin{proof}
\emph{Cost of a cycle profile.}
After alignment there is one uniform permutation. If it has $m_j$
cycles of length $j$, set $x_j=jm_j/M$. Then $\nu_H=\sum_jx_j\nu_j$
and the profile has probability $\prod_j(j^{m_j}m_j!)^{-1}$.
Writing $p_j=m_j/M$, we have uniformly in the profile
\[
 0\le\Big(\sum_jm_j\Big)\log M-\sum_j\log(j^{m_j}m_j!)
 \le M+M\sum_{j:p_j>0}p_j\log(1/p_j)=O(M).
\]
Indeed $jm_j\le M$ and $m!\ge(m/e)^m$. For the last estimate use
$p_j\log(2^{-j}/p_j)\le 2^{-j}/e$ and $\sum_jjp_j=1$.
Thus the negative log probability divided by $s_M$ differs from
$C(x)=\sum_j x_j/j$ by $o(1)$ uniformly.

\emph{Passage to zero measures.}
On the compact profile space $\{x_j\ge0,\ \sum_jx_j\le1\}$ with the
product topology, $C$ is continuous since its tail past $D$ is at
most $1/(D+1)$. There are at most $2^M$ cycle types, giving the closed
upper bound by summation. For the open lower bound, set
$m_j=\lfloor Mx_j/j\rfloor$ and put all unused sheets, if any, into
a single additional cycle. For each fixed $j$ the resulting sheet
fraction tends to $x_j$ along all sizes. This proves the profile LDP.
Since $\nu_j\to\nu_\infty$, testing against any continuous function
shows that $x\mapsto\nu_\infty+\sum_jx_j(\nu_j-\nu_\infty)$ is continuous.
Contraction gives the stated minimum, including its attainment whenever
the fibre is nonempty.

\emph{The Laplace limit.}
Sum first over the trees attached to the cycle. A circuit of the cycle
then has a two-state transfer matrix, a product of positive diagonal
vertex weights and edge matrices with diagonal entries $1$ and
off-diagonal entries $e^{-2J_e}$. Its entries and determinant are
positive, so $g>g'>0$. Taking the trace of its $j$th power gives
$P_{H_j}(z)=g^j(1+t^j)$. Apply the profile LDP to the bounded continuous
functional $\lambda\sum_j(x_j/j)\log(1+t^j)$. The limiting log moment
equals $\lambda\log g$ plus the maximum of
\[
 \sum_j\frac{x_j}{j}\big(\lambda\log(1+t^j)-1\big).
\]
If $\lambda\log(1+t)>1$ the optimum is $x_1=1$. Below this threshold
all mass escapes to infinity. At equality every mixture of these two
optimizers is optimal.
\end{proof}

The rate is the cost of the cycle structure of a single uniform permutation;
the logarithmically growing replica number $\lambda s_M/M$ is the scale at
which the gain $\lambda\log(1+t)$ per sheet competes with the cost $1$ per
fixed point.

\subsection{The segment between the tree and the base}
\label{sec:segment}

Let $G$ have $r\ge2$ and put
$\nu_x(J')=x\nu_G(J')+(1-x)\nu_\infty(J')$, $0\le x\le1$.  For $0<\alpha<1$
let $d_\alpha(\mu,\nu)=\sum_{j\ge1}\frac{\alpha^j}{j}\big|\int\zeta^{-j}
d(\mu-\nu)\big|$, a metric for the weak topology on conjugation-invariant
measures on $\T$.  Let $A_M(x)$ be the event
$\sup_{J'}d_\alpha(\nu_H(J'),\nu_x(J'))\le w_M$, the supremum over all
ferromagnetic $J'$.

\begin{inputthm}[Two-order wiring count, companion paper I]\label{input:A}
There are couplings $J$ and a real field $h$ with $e^{-2|h|}\le\alpha$ such
that, with $p_B=\log Z_B^*$, $a=\log Z_G-p_B$, $U_H=\log Z_H-Mp_B$,
$X=U_H/(aM)$, $q_0=(r/a)\log M$ and $d\P_{q}\propto e^{qU_H}d\P_0$:
$M^{-1}\log\E_0e^{q_0U_H}\to\max_{[0,1]}g$, and under $\P_{q_0}$ the
variable $X$ satisfies an LDP at speed $M$ with rate $\max g-g$, where
$g(x)=rx-x\log x+(r-1)(1-x)\log(1-x)$.
\end{inputthm}

To apply \cite[Proposition~4.3, Theorem~A(b)]{watanabe2026partI}, fix
$h\ge \tfrac12\log(1/\alpha)$ first and take all $J_e$ sufficiently
large for this $G,h$. Use the all-cover law and zero offset in its
critical window. This gives both assertions, including the normalization.

\begin{theorem}\label{thm:segment}
There is $\kappa=\kappa(G,\alpha)>0$ such that if $M^{-\kappa}\le w_M=
o(1/\log M)$, then for each fixed $x\in[0,1]$
\[
 \log\P_0(A_M(x))\ \ge\ -rxM\log M+Mg(x)-o(M),
\]
and Input~\ref{input:A} gives equality up to $o(M)$.
\end{theorem}

\begin{proof}
\emph{Lower bound} (unconditional).  For $x<1$ let $s=\lfloor xM\rfloor$,
$m=M-s$.  Require exactly $s$ common fixed points of the aligned
permutations, and on the remaining $m$ sheets a uniform cover with no
one-sheet component and with fraction $b_K\le m^{-1/2}$ of vertices whose
ball of radius $K=\lfloor c\log m\rfloor$ is not a tree.  The expected value
of $b_K$ is at most $C^K/m$ by exposing balls, and the expected number of
one-sheet components is $m^{1-r}$, so this has probability $1-o(1)$.  On
that event the first $K$ moments differ from those of the tree law by at
most $2b_K$ uniformly in $J'$ (Lemma~\ref{lem:shares-general}(d); see also
Proposition~\ref{prop:one-point}), so $\sup_{J'}d_\alpha\le
C_\alpha(m^{-1/2}+\alpha^K)=O(m^{-\beta})$.  The zero measure of the union
is the sheet-weighted mixture, so $A_M(x)$ holds if $\kappa<\min(\beta,1)$.
The probability is $\binom Ms(m!/M!)^r(1-o(1))=\frac{(M!/m!)^{1-r}}{s!}
(1-o(1))$, and Stirling's formula gives the bound.  For $x=1$ use the
identity wiring, of probability $(M!)^{-r}$.

\emph{Upper bound} (using Input~\ref{input:A}).  The pressure at a real
field is a continuous affine functional of the zero measure,
$M^{-1}\log P_H(e^{2h})=n\int\log|e^{2h}-\zeta|d\nu_H$, and the kernel
expands in the moments with weights $\le e^{-2|h|j}/j\le\alpha^j/j$; its
value including the factor $n$ on the tree law is
$p_B+nh-\sum_{e\in E(G)}J_e$ by the locally tree-like limit
\cite[Lemma~2.5(b)]{watanabe2026partI}. The same additive shift occurs for every cover and cancels
in differences. Hence $A_M(x)\subseteq\{|X-x|\le
nw_M/a\}$, and tilting by $e^{q_0U_H}$ (which varies by
$e^{O(Mw_M\log M)}=e^{o(M)}$ on this event) gives
$\log\P_0(A_M(x))\le-rxM\log M+\log\E_0e^{q_0U_H}+\log\P_{q_0}(|X-x|\le
nw_M/a)+o(M)\le-rxM\log M+Mg(x)+o(M)$.
\end{proof}

At speed $N=nM$ every such event with $x>0$ has infinite
cost; the two orders $M\log M$ and $M$ distinguish the non-tree-like
samples.  The proportion $x$ of one-sheet components costs $rx$ at the
leading order, while the entropy $g$ of their placement appears at order
$M$.

\subsection{The triangle of a torus}
\label{sec:triangle}

Let $G=C_u\square C_v$ with $5\le u\le v$, and put $T=uv$, so $r=T+1$.
The lower bound on $u$ makes every $4$-cycle a square face. At $u=4$,
a row winding once around the short direction would be another
$4$-cycle. Fix a uniform measuring coupling $J'>0$ and put $w=e^{-4J'}$.

Let $\mathcal T$ be the
$4$-regular tree and $\mathcal C=C_u\square\Z$ the short cylinder.  Their
zero measures $\nu_{\mathcal T},\nu_{\mathcal C}$ are the limits along
locally tree-like covers and along $C_u\square C_{mv}$
(Appendix~\ref{app:tri-shares}); $\nu_{\mathcal T}=\nu_\infty$.  For
$0\le y\le x\le1$ let
\[
 \mu_{x,y}=(1-x)\nu_{\mathcal T}+(x-y)\nu_{\mathcal C}+y\nu_G .
\]
Thus $x$ is the combined weight of the cylinder and the base, and
$y$ is the weight of the base alone (Figure~\ref{fig:torus-mixture}).
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram]
  \begin{scope}[x=4.55cm,y=3.65cm]
    \fill[edgeink!6] (0,0)--(1,0)--(1,1)--cycle;
    \draw[->,thin] (0,0)--(1.13,0);
    \draw[->,thin] (0,0)--(0,1.08);
    \draw[line width=1.1pt] (0,0)--(1,0)--(1,1)--cycle;
    \draw[densely dashed,thin] (0,.30) node[left] {$y$}--(.68,.30)
      --(.68,0) node[below] {$x$};
    \node[vertex,label=below:{$\nu_{\mathcal T}$}] at (0,0) {};
    \node[vertex,fill=cylinderink,label=below:{$\nu_{\mathcal C}$}] at (1,0) {};
    \node[vertex,fill=accentink,label=above:{$\nu_G$}] at (1,1) {};
    \node[port mark,label=above right:{$\mu_{x,y}$}] at (.68,.30) {};
    \node[rotate=38.7,above] at (.49,.49) {$y=x$};
  \end{scope}
  \begin{scope}[shift={(6.65,0)}]
    \node[font=\small\bfseries] at (3.35,3.43) {Weights of the mixture};
    \draw[edgeink!50,thin] (0,2.04)--(0,2.7) (2.01,2.04)--(2.01,2.7)
      (4.556,2.04)--(4.556,2.7) (6.7,2.04)--(6.7,2.7);
    \foreach \x/\lab in {0/0,2.01/y,4.556/x,6.7/1}
      \node at (\x,2.92) {$\lab$};
    \foreach \lo/\hi/\ink/\lab/\mass in
       {0/2.01/accentink/Torus/y,2.01/4.556/cylinderink/Cylinder/x-y,4.556/6.7/edgeink/Tree/1-x}{
       \fill[\ink] (\lo,1.66) rectangle (\hi,2.48);
       \node[text=white,font=\small\bfseries] at ({(\lo+\hi)/2},2.07) {\lab};
       \node at ({(\lo+\hi)/2},1.25) {$\mass$};
    }
    \draw[thin] (0,.89)--(0,.74)--(4.556,.74)--(4.556,.89);
    \node at (2.278,.34) {Closed-square fraction $x$};
  \end{scope}
\end{tikzpicture}
\caption{Mixtures for the rectangular torus. The diagonal gives the
tree--torus segment. The cylinder and torus both close every square,
so their combined weight is $x$. The statistic $Y_*$ separates them
by recovering the torus weight $y$.}
\label{fig:torus-mixture}
\end{figure}

For a probability measure $\mu$ on $\T$ write
\[
 l_j(\mu)=-\frac1j\int\zeta^{-j}\,d\mu,\qquad
 l_j(\nu_H)=\frac1{TM}[z^j]\log P_H(z)
\]
where the second identity follows from \eqref{eq:log-coefficients}.
We will use just the four indices $4,5,6,T$.

A face lift
is \emph{closed} if its boundary walk closes in $H$; $B$ denotes the number
of closed face lifts, and an edge is \emph{one-sided} if exactly one of the
two face lifts through it is closed, \emph{free} if neither is.  A domino is
the union of the two face lifts through an edge closed on both sides.

\begin{lemma}[The coefficients that see the triangle]\label{lem:torus-coefficients}
Let $0<w<1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every finite cover $H$,
$l_4(\nu_H)-l_4(\nu_{\mathcal T})=w^4(1-w)^4\,B/(TM)$.
\item In $l_6(\nu_H)$ the coefficient of $w^5$ is $(2B-I/2)/(TM)$, the
number of dominoes per vertex, where $I$ is the number of one-sided edges;
all other terms of $l_6$ and all terms of $l_5$ have degree at least
$6$ and $5$, respectively.
\item For quotients of the square lattice by subgroups of
$u\Z\times v\Z$ of rank $0$ or $1$ and small $w$,
$l_T(\nu_{\mathcal C})=w^u/u+O_G(w^{u+1})$ and $l_T=O_G(w^{u+1})$ for all other
such quotients, while $l_T(\nu_G)=1/T+O_G(w)$. When $u=v$ either
orientation of the short cylinder is counted as $\mathcal C$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:triangle}
(Lemmas~\ref{lem:tri-first}, \ref{lem:tri-small} and~\ref{lem:tri-flat}): the
logarithmic coefficients are sums of local shares over clusters of
connected vertex sets, a $6$-set spans at most $7$ edges with equality
exactly for dominoes, and a set of $T$ vertices of a cylinder has at least
$2u$ boundary edges, with equality exactly for a band of $v$ rows.

\paragraph{Recovering the two coordinates.}
Part (i) gives the fraction of closed face lifts directly:
\[
 x(\mu)=\frac{l_4(\mu)-l_4(\nu_{\mathcal T})}{w^4(1-w)^4},
 \qquad x(\nu_H)=\frac{B}{TM}.
\]
To distinguish the cylinder from the base, combine the band statistic
$l_T$ with the short-range correction $S$. With $K=K_G$ fixed in
Appendix~\ref{app:tri-proof-Ystar}, set
\[
 S=l_6+\sqrt w\,l_5,\qquad A=l_T+Kw^{-4}S .
\]
Subtract the value on the tree--cylinder edge at the same $x$, then
normalize the residual at the base:
\[
 [A]_\mu=A(\mu)-(1-x(\mu))A(\nu_{\mathcal T})-x(\mu)A(\nu_{\mathcal C}),
 \qquad Y_*(\mu)=\frac{[A]_\mu}{[A]_{\nu_G}} .
\]
For sufficiently small $w$ the denominator is positive
(Appendix~\ref{app:tri-proof-Ystar}). The affine pair $(x,Y_*)$
takes the values $(0,0),(1,0),(1,1)$ on the tree, cylinder and base.
Consequently $(x(\mu_{x,y}),Y_*(\mu_{x,y}))=(x,y)$.

\paragraph{Defects of a finite cover.}
For a finite cover $H$ let $s$ be the number of one-sheet components and
$H'$ the union of the other components, with $m=M-s$ sheets.  On $H'$ we
use the statistics of Part~II, Appendix~C: $I$ as above; $F$, the number
of flat components (all face lifts closed); $D_P$ ($D_Q$), the number of
horizontal (vertical) cycles of length $u$ ($v$) whose northern (eastern)
band of face lifts does not close entirely; and $K_L$, the least number of
free edges meeting all cycles of length at most $L$ that use a free edge.
Put $N'=F+D_P+D_Q+K_L$.  Finally let $V$ be the number of vertices of $H'$
whose north-east face lift is closed and whose ball of radius $T$ is
isomorphic to the ball of a quotient of the square lattice by a subgroup of
$u\Z\times v\Z$ of rank at most one, but not to that of a short cylinder.

\begin{proposition}[Four coefficients detect the defects]\label{prop:Ystar}
There is $w_0=w_0(G)>0$ such that for every $0<w\le w_0$ there are
$\eta_w>0$ and $C_G$ (independent of $w$) with the following property.  For
every finite cover $H$ and every $L\ge2T+1$, $x(\nu_H)=B/(TM)$ and
\begin{equation}\label{eq:Ystar}
 MY_*(\nu_H)\le s-\eta_w(I+V)+C_GwN',
\end{equation}
where $I,V,N'$ are computed on $H'$.  If all components of $H$ are
one-sheeted, $Y_*(\nu_H)=1$ and the defects vanish.  One can take
$\eta_w=w^u/(4u)$.
\end{proposition}

The proof (Appendix~\ref{app:tri-proof-Ystar}) compares each vertex with the
tree or with the short cylinder according to its north-east face.  Away
from $C(I+F+K_L)$ exceptional vertices the ball of radius $T$ is a tree or a
ball of a flat quotient of rank at most one (a local commuting lemma); the
domino count turns the $w^5$ term of $S$ into $-w^5I/2$; among flat
quotients $S$ and $l_T$ are largest on the short cylinder, and $l_T$ is
smaller by at least $w^u/(2u)$ on the others; the constant $K$ makes the
$I$ term of $S$ dominate the $O(w)$ errors of $l_T$.  The one-sheet
components contribute exactly $s$ by affinity.  The inequality is one-sided;
we do not claim that $s$ can be read exactly from the four coefficients.

\begin{inputthm}[Closed-square count, companion paper II]\label{input:B}
Let $b_f$ be the number of closed lifts of the face $f$ in a uniform
$M$-sheeted cover, $R_M(\mathbf b)=\prod_f(M-b_f)!/M!$ and
$E_M(n)=n\log(100eTM/n)$ ($E_M(0)=0$).  There are $\alpha_0>0$ and $C$ such
that for $L=\lfloor\alpha\log M\rfloor$ with $0<\alpha\le\alpha_0$, all large
$M$ and every prescription of $(\mathbf b,I,F,D_P,D_Q,K_L)$ (computed on all
sheets), with $N=F+D_P+D_Q+K_L$,
\[
 \log\P_0(\mathbf b,I,F,D_P,D_Q,K_L)\le\log R_M(\mathbf b)-\tfrac18N\log M
 +C\big[E_M(I+N)+\sqrt M\log(M+1)\big].
\]
This is \cite[Proposition~C.1]{watanabe2026partII}.  The error is $o(M)$ when $I+N=o(M)$ and
$O(M)$ in general.
\end{inputthm}

\begin{theorem}\label{thm:triangle}
Let $0\le y\le x\le1$ and $0<\alpha<1$.  There is $\kappa=\kappa(G,\alpha)>0$
such that the following holds for $M^{-\kappa}\le w_M=o(1/\log M)$.
Fix a uniform measuring coupling $J'$ with $e^{-4J'}\le w_0$.
Let $A_M(x,y)$ be any one of the following events.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $J'$, each $l_j(\nu_H)$ with $j\in\{4,5,6,T\}$ is within $w_M$
of $l_j(\mu_{x,y})$.
\item At $J'$, $d_\alpha(\nu_H(J'),\mu_{x,y}(J'))\le w_M$.
\item For all uniform $J''>0$ simultaneously,
$d_\alpha(\nu_H(J''),\mu_{x,y}(J''))\le w_M$.
\end{enumerate}
In all three cases
\[
 \log\P_0(A_M(x,y))=-(Tx+y)M\log M+M\big\{T[x+(1-x)\log(1-x)]+y-y\log
 y\big\}+o(M).
\]
The lower bound holds without Input~\ref{input:B}.
\end{theorem}

The proof is in Appendix~\ref{app:tri-proof-count}.

\emph{Upper bound.}
In (ii) and (iii) the distance bound implies
$\abs{l_j(\nu_H)-l_j(\mu_{x,y})}\le\alpha^{-j}w_M$ at $J'$.
In all three cases $x(\nu_H)$ and $Y_*(\nu_H)$ are therefore within
$O_{w,\alpha}(w_M)$ of $x$ and $y$, respectively. Now \eqref{eq:Ystar} gives
$My\le s-\eta_wI+C_GwN'+O_{w,\alpha}(Mw_M)$. The error is $o(M/\log M)$, as needed
before multiplying by $\log M$.  Choose the $s$ common fixed points and use
Input~\ref{input:B} on the remaining $m$ sheets; the exact factor is
$\binom Ms(m!/M!)^{T+1}R_m(\mathbf b-s)=R_M(\mathbf b)/s!$.  For $C_Gw<1/16$
the penalty $[\eta_wI+N'/16]\log M$ forces $I+N'=o(M)$ and $s=yM+o(M)$ on the
competitive tables, and Stirling's formula for $R_M(\mathbf b)/s!$ gives the
second term.

\emph{Lower bound.}  Take $\lfloor yM\rfloor$ one-sheet
components, one cylinder $C_u\square C_{m_cv}$ on
$m_c=\lfloor xM\rfloor-\lfloor yM\rfloor$ sheets and a typical connected cover
on the rest.

\begin{remark}
For $y=x$ the formula agrees with that of Theorem~\ref{thm:segment} for
$r=T+1$, although the events and the couplings are different.
The cost of the short cylinder is entirely in the entropy: it raises the
leading term only through the closed squares ($Tx$), while the one-sheet
components cost one extra $\log M$ per sheet.
\end{remark}

\paragraph{Selection.}
The torus also shows that prescribing the pressure does not remove the
$M\log M$ cost of a zero measure.  Let the wiring be selected by
$Z_H(J,h)^q$, $q\in\R$, at a small uniform \emph{selection coupling} $J$
and a fixed real field $h$ (zero field included).  Use the ordinary and
Bethe pressures per sheet of the base,
\[
 p_G=\log Z_G(J,h),\qquad p_B=\log Z_B^*(G;J,h),\qquad
 U_H=\log Z_H(J,h)-Mp_B.
\]
Thus $d\P_q\propto e^{qU_H}d\P_0$.  We use the following bounds and
limits at the selection coupling $J$.

\begin{inputthm}[Selection on the torus, companion paper II]\label{input:C}
Fix $h\in\R$.  For all sufficiently small $J>0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $0\le U_H\le M(p_G-p_B)$ for every $M$-sheeted cover by
\cite[Lemma~2.3]{watanabe2026partI} and \cite{ruozzi2012bethe};
\item writing $z$ for the common BP edge coefficient of Part~II
(Appendix~C), there is an $a$ such that for all $m\ge1$
\[
 \abs{U_{C_u\square C_{mv}}-ma}\le C(Cz)^{mv},
 \qquad b=p_G-p_B-a=Tz^v/v+O(z^{v+1}),\qquad 0<b<a/(4T)
\]
by \cite[Lemma~C.5(d),(e)]{watanabe2026partII}.  Taking $J$ small so
that $Cz<1$ gives the uniform bound $C$ used below and identifies
$a=\lim_m m^{-1}U_{C_u\square C_{mv}}$.
\item $\P_0(U_H\le C)\ge c_0>0$ for all large $M$ \cite[Lemma~C.8]{watanabe2026partII};
\item (first window) with $q_1=(T/a)\log M$ and $X=U_H/(Ma)$, for every
continuous $f$ on $[0,1+b/a]$, use the all-cover case of
\cite[Theorem~4.9(i)]{watanabe2026partII} with the two-variable test
$(x,X)\mapsto f(X)$ independent of the closed-square fraction $x$.
The diagonal value is $f(s)$, giving
\[
 \lim_M\frac1M\log\E_0\exp\{q_1U_H+Mf(X)\}=\max_{0\le s\le1}
 \{T[s+(1-s)\log(1-s)]+f(s)\};
\]
\item (second window) with $q_2=b^{-1}\log M$ and $Y=(U_H/M-a)/b$, for every
continuous $f$ on $[-a/b,1]$, use
\cite[equation~(C.5)]{watanabe2026partII} with a test independent
of the one-sheet fraction to obtain
\[
 \lim_M\frac1M\log\E_0\exp\{q_2(U_H-Ma)+TM\log M+Mf(Y)\}
 =\max_{0\le t\le1}\{T+t-t\log t+f(t)\}.
\]
\end{enumerate}
\end{inputthm}

Let $\mathcal Q_M$ be the set of probability mixtures of the laws $\P_q$,
$q\in\R$. With $t=(d-a)/b$ in the second branch, put
\[
 D(d)=\begin{cases}Td/a,&0\le d\le a,\\ T+t,&a\le d\le a+b,\end{cases}
 \qquad
 S(d)=\begin{cases}Td/a,&0\le d\le a,\\ T+t-t\log t,&a\le d\le a+b.\end{cases}
\]

\begin{theorem}[The cost of selecting a mixture]\label{thm:selection}
Fix $h\in\R$, $0<\alpha<1$ and $0\le y\le x\le1$, and let $J$ be small (for
Input~\ref{input:C} and Lemma~\ref{lem:tri-gap}).  There is
$\kappa_0=\kappa_0(G,\alpha)>0$ such that for $0<\kappa\le\kappa_0$ and
$w_M=M^{-\kappa}$ the following holds for either of the events
\begin{itemize}
\item[(S1)] $d_\alpha(\nu_H(J''),\mu_{x,y}(J''))\le w_M$ for all uniform
$J''>0$;
\item[(S2)] $d_\alpha(\nu_H(J),\mu_{x,y}(J))\le w_M$ at the selection
coupling, and the moments $l_4,l_5,l_6,l_T$ at one measuring coupling $J'$
with $e^{-4J'}\le w_0$ are within $w_M$ of those of $\mu_{x,y}$.
\end{itemize}
Call the event $A_M$ and put $d=ax+by$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\log\P_0(A_M)=-(Tx+y)M\log M+M\,\mathsf H(x,y)+o(M)$, with
$\mathsf H(x,y)=T[x+(1-x)\log(1-x)]+y-y\log y$.
\item $\sup_{H\in A_M}\abs{U_H/M-d}=o(1/\log M)$.
\item The best probability over all real powers and their mixtures, and the
least relative entropy, satisfy
\begin{align*}
 -\log\sup_{Q\in\mathcal Q_M}Q(A_M)
 &=\inf_{Q\in\mathcal Q_M}D_{\rm KL}\big(\P_0(\cdot\mid A_M)\,\Vert\,Q\big)+o(M)\\
 &=M\log M\,[Tx+y-D(d)]+M[S(d)-\mathsf H(x,y)]+o(M).
\end{align*}
\item $Tx+y-D(ax+by)=\min\{(1-Tb/a)y,\ (a/b-T)(1-x)\}$.  This is positive
for $y>0$, $x<1$, and its unique maximum over the triangle is
$(a-Tb)/(a+b)>0$, at $x=y=a/(a+b)$: the mixture of tree and base with the
same pressure as the pure cylinder.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:tri-proof-selection}.  The pressure
estimate (b) needs the observation at the selection coupling: at high
temperature the zeros of every cover avoid a fixed arc around $\zeta=1$
(Lemma~\ref{lem:tri-gap}), so $\log\abs{e^{2h}-\zeta}$, including $h=0$, is
approximated on the support by trigonometric polynomials of degree
$O(\log M)$, and the width $M^{-\kappa}$ controls them.  The four
coefficients at the large measuring coupling alone are not used for (b); we
do not know whether they suffice.  For (c), on $A_M$ the tilt multiplies
probabilities by $e^{M[qd-F_M(q)]+o(M)}$ with
$F_M(q)=M^{-1}\log\E_0e^{qU_H}$ for $\abs q=O(\log M)$; lower bounds for
$F_M$ from explicit wirings bound $qd-F_M(q)$ by $D(d)\log M-S(d)$; the two
windows of Input~\ref{input:C} show that this value is attained at
$q=(T/a)(\log M-1)$ if $d\le a$ and at $q=b^{-1}(\log M+\log t)$ if $d>a$.
For $0<d<a+b$, powers with $\abs q>C_*\log M$ for sufficiently
large $C_*$ cannot improve on $q=0$. At the two endpoints the upper
bound follows from $Q(A_M)\le1$.

\section{Open problems}
\label{sec:open}

\begin{problem}\label{prob:main}
Decide the four equivalent statements of Theorem~\ref{thm:main}.  If the
statements fail, a counterexample can be chosen to be an ergodic $\nu\in\cX_2$ with exponential growth,
$1\le h^-(\nu)<h^+(\nu)<2$, an infinite block of cycles of bounded length
at the root with positive probability (Theorem~\ref{thm:blocks}), and gaps
in the sizes of good approximations (Proposition~\ref{prop:size-gap}).
\end{problem}

\begin{problem}
Prove $(\mathrm P)$ for natural classes not covered by
Theorem~\ref{thm:blocks} or by treeability, for instance for Bernoulli laws
of residually finite one-relator groups or of lattices in higher rank.
\end{problem}

\begin{problem}\label{prob:single-base}
For a single base and a single coupling, does $(\mathrm Z_{G,J})$ hold?  The
reduction of Section~\ref{sec:Z-P} varies the base with the test.
Each individual moment on a fixed base uses only a finite radius,
but the full measure provides infinitely many such moments. Which
local laws can they distinguish?
\end{problem}

\begin{problem}
Statement $(\mathrm Z)$ implies a necessary condition on approximate
relation counts (Appendix~\ref{app:relations}): for every finitely presented
group, the numbers of tuples satisfying the relations up to a fraction
$\delta$ of moved points have equal upper and lower exponents as
$\delta\downarrow0$.  Is this weaker condition true?
\end{problem}

\begin{problem}
For the segment of Section~\ref{sec:segment}, suppose we observe the
zero measure at just one fixed coupling vector. Does the two-term cost
of Theorem~\ref{thm:segment} persist, or can mixtures involving other
finite cover types lower it?
\end{problem}

\appendix
\section{Relations, finite quotients and computability}
\label{app:relations}

This appendix separates three questions that are easily conflated: whether a
finitely presented group has finite quotients, whether approximate
solutions of its relations by permutations exist, and whether the numbers of
such approximate solutions have equal upper and lower exponents.  Only the
last is related to $(\mathrm Z)$, and only as a necessary condition.

\subsection{Approximate relation counts}

For a finite presentation $\mathcal Q=\langle S\mid\mathsf R\rangle$ and
$\bsigma\in\Sym_M^S$ let $p_v(\bsigma)$ be the fraction of points moved by
the relator $v$, and
\[
 F_{\mathcal Q,M}(\delta)=\frac1{s_M}\log\#\{\bsigma:\max_{v\in\mathsf R}
 p_v(\bsigma)\le\delta\}.
\]
Let $\overline F_{\mathcal Q}$ and $\underline F_{\mathcal Q}$ be the
$\limsup$ and $\liminf$ in $M$ followed by $\delta\downarrow0$.  Both depend
only on the group.  Indeed, if $\mathcal Q'=\langle S'\mid\mathsf R'\rangle$
presents the same group, fix words $\phi(s')$ over $S$ for $s'\in S'$ and
$\psi(s)$ over $S'$ for $s\in S$ inducing inverse isomorphisms.  Each
$\phi(v')$, $v'\in\mathsf R'$, and each $s^{-1}\phi(\psi(s))$ is, as a word,
a fixed product of conjugates of relators in $\mathsf R$; since the fraction
of points moved by a product is at most the sum of the fractions, and
conjugation does not change it, substituting $\bsigma$ into $\phi$ maps
$\{\max_vp_v\le\delta\}$ for $\mathcal Q$ into $\{\max_{v'}p_{v'}\le
C\delta\}$ for $\mathcal Q'$, and the original tuple is recovered from the
image up to changing each permutation at $C\delta M$ points, i.e.\ in at most
$M^{O(\delta M+1)}=e^{O(\delta)s_M+O(\log M)}$ ways.  Unlike the sofic
dimension, no condition is imposed on non-trivial words.

\begin{proposition}\label{prop:relations-necessary}
If $(\mathrm P_{|S|})$ holds then $\overline F_{\mathcal Q}=\underline
F_{\mathcal Q}$ for every finite presentation; hence $(\mathrm Z)$ implies
this equality.
\end{proposition}

\begin{proof}
The set of local laws with $\max_vp_v\le\delta$ is a closed set $F_\delta$
defined by finitely many coordinates, and $\{\max_vp_v<\delta\}$ is open.
Under $(\mathrm P)$ the LDP gives, between the two, $\sup_{F_\delta}h$ and
$\sup_{\{\max p_v<\delta\}}h$ as upper and lower exponents, and these
coincide in the limit $\delta\downarrow0$ by upper semicontinuity of $h$.
\end{proof}

\paragraph{A test at one activity.}
Equality of the two exponents for every presentation also follows if
$s_M^{-1}\log\E_0 Z_H(J,0)^{\lambda\log M}$ converges on every base
for all sufficiently small fixed uniform $J>0$ and every fixed
$\lambda>0$. To see this, realize the group as the fundamental group
of a finite connected flag complex by the triangulation and barycentric
subdivision in the proof of Lemma~\ref{lem:construction}. Take its
$1$-skeleton as base, align a spanning tree, and use the presentation
by the $r$ non-tree edges and all triangle words. Let $T$ count base
triangles, and put $D=\sum_v p_v$ over these relators. There are
$M(T-D)$ triangles in the cover.

Put $t=\tanh J$. Uniformly in the cover,
\[
 \frac{\log Z_H(J,0)}M
 =n\log 2+|E|\log\cosh J+t^3(T-D)+O_G(t^4).
\]
Indeed, expanding each edge weight gives a sum over even edge sets
after factoring out $2^{nM}(\cosh J)^{M|E|}$. Decomposing such sets into
edge-disjoint simple cycles bounds this sum above by the product of
$1+t^{|C|}$ over all simple cycles. The number of length-$k$ cycles
is at most $M C_G^k$. For a lower bound keep only vertex-disjoint
triangles. Start with no allowed triangles and add the $M(T-D)$
triangles of $H$ to the allowed set one at a time. The weighted count
of vertex-disjoint subfamilies increases at each step by a factor of
at least $1+t^3/(1+t^3)^{C_G'}$. Indeed, to include the new triangle
we may use any old subfamily avoiding its at most $C_G'$ neighbours.
Deleting these neighbours from the allowed set reduces the old
weighted count by a factor of at most $(1+t^3)^{C_G'}$.

Fix $\alpha>0$ and set $\lambda=\alpha/t^3$. After subtracting the
deterministic terms (including $t^3T$) and passing from the expectation
to the sum, the upper and lower limits in $M$ of
\[
 L_M(\alpha)=s_M^{-1}\log\sum_{\bsigma}\exp(-\alpha s_M D)
\]
differ by at most $O_G(\alpha t)$. Here $M\log M/s_M\to1$, $D$ is
bounded and replacing the expectation by the sum adds $r$.
The expression $L_M(\alpha)$ is independent of $t$, so sending
$t\downarrow0$ proves that $L(\alpha)=\lim_M L_M(\alpha)$ exists.

On $\{\max_v p_v\le\delta\}$ we have $D\le T\delta$, and on its
complement $D>\delta$. Hence
\[
 F_{\mathcal Q,M}(\delta)-\alpha T\delta
 \le L_M(\alpha)
 \le \max\{F_{\mathcal Q,M}(\delta),r-\alpha\delta\}
      +\frac{\log 2}{s_M}.
\]
Take the upper limit on the left and then $\delta\downarrow0$ to get
$\overline F_{\mathcal Q}\le L(\alpha)$ for every $\alpha>0$.
On the right take the lower limit in $M$, then $\alpha\to\infty$
at fixed $\delta$, and finally $\delta\downarrow0$. This gives
$\limsup_{\alpha\to\infty} L(\alpha)\le\underline F_{\mathcal Q}$,
proving equality.

\subsection{Moments of zeros on regular bases}

In the rest of this appendix the base $G$ is $d$-regular with a uniform
coupling $J>0$, $a=e^{-2J}$, and for a cover $H$ we write
$\Delta_j=m_j(H)-m_j(G)$, $m_j(H)=\int\zeta^{-j}d\nu_H$, for the difference of
the $j$-th cosine moments.  Let $b=(1-a^2)a^{d-2}$ and $u=a^{-2}-1$.  For a
simple closed walk $c$ of $G$ let $p_c$ be the fraction of points moved by its
monodromy (the permutation of a fibre obtained by lifting $c$); it does not
depend on the base point or the orientation.  For a graph $X$ let $T(X)$,
$C_4(X)$, $D(X)$, $K(X)$ be the numbers of subgraphs isomorphic to $K_3$,
$C_4$, $K_4$ minus an edge, and $K_4$, and $\partial A=MA(G)-A(H)$.

\begin{lemma}\label{lem:moment-loops}
Let $x(z)$ be the power series with $x(0)=0$ and
$x=z\big((a+x)/(1+ax)\big)^{d-1}$, and
$\beta=(1-a^2)x/((1+ax)(a+x))$, so that $[z]\beta=b$.  For every cover $H$
of $G$ with $M$ sheets,
\[
 nM\Delta_3=3b^3\,\partial T,\qquad
 nM\Delta_4=4\big([z^4]\beta^3\big)\partial T+4b^4\big(\partial C_4+u\,\partial
 D+u^2\partial K\big),
\]
$\partial T=M\sum_{\text{triangles }c}p_c$,
$\partial C_4=M\sum_{\text{squares }c}p_c$, and
$0\le\partial D+\partial K\le C_G\,\partial T$.  Consequently
\[
 \Delta_3=\frac{3b^3}{n}\sum_{\text{triangles }c}p_c,\qquad
 \Big|\Delta_4-\frac{4b^4}{n}\sum_{\text{squares }c}p_c\Big|\le
 C_{G,J}\Delta_3 .
\]
\end{lemma}

\begin{proof}
\emph{A loop expansion.}  Let $X$ be any finite $d$-regular graph with $N$
vertices, and let $0<z$ be small; $x$ is then a small positive number.  Put
$X_1=x(a+x)/(1+ax)$, $B=1+2ax+x^2$, $f=\frac d2\log B-(d-1)\log(1+X_1)$, and
let $\pi$ be the law on $\{0,1\}$ with $\pi(1)=X_1/(1+X_1)$, and $\pi_{12}$
the law on $\{0,1\}^2$ with weights $B^{-1}(1,ax,ax,x^2)$ at
$(0,0),(0,1),(1,0),(1,1)$.  Its marginals are $\pi$, because
$(1+ax)/B=1/(1+X_1)$.  For independent $\xi_y\sim\pi$, $y\in V(X)$, writing
$S=\{y:\xi_y=1\}$ and using that every vertex lies on $d$ edges,
\[
 \E\prod_{yy'\in E(X)}\frac{\pi_{12}(\xi_y,\xi_{y'})}{\pi(\xi_y)\pi(\xi_{y'})}
 =\sum_{\xi}\prod_{yy'\in E(X)}\pi_{12}(\xi_y,\xi_{y'})\prod_y\pi(\xi_y)^{1-d}
 =\sum_{S}\frac{a^{\abs{\partial S}}x^{d\abs S}}{B^{Nd/2}}\,
 \frac{(1+X_1)^{N(d-1)}}{X_1^{(d-1)\abs S}},
\]
which is $e^{-Nf}\sum_Sa^{\abs{\partial S}}(x^dX_1^{1-d})^{\abs S}=e^{-Nf}P_X(z)$,
since $x^dX_1^{1-d}=x((1+ax)/(a+x))^{d-1}=z$.  For any law on
$\{0,1\}^2$ with both marginals $\pi$, the ratio
$\pi_{12}/(\pi\otimes\pi)$ equals $1+\beta U U'$, where
$U=(\xi-\pi(1))/\sqrt{\pi(0)\pi(1)}$ is the standardized variable and
$\beta$ the correlation coefficient; here
$\beta=(1-a^2)x/((1+ax)(a+x))$ by direct computation.  Expanding the product
over the edges,
\begin{equation}\label{eq:loop-expansion}
 e^{-Nf}P_X(z)=\sum_{F\subseteq E(X)}\beta^{\abs F}\prod_{y}\E U^{\deg_F(y)},
\end{equation}
and $\E U=0$, $\E U^2=1$, $\E U^k=O(z^{1-k/2})$ for $k\ge3$ (as
$\pi(1)\asymp z$).  So only edge sets $F$ without vertices of degree one
contribute, and since $\sum_y\deg_F(y)=2\abs F$ the term of $F$ is
$O(z^{v(F)})$, $v(F)$ the number of non-isolated vertices of $F$.  Every
term is a rational function of $x$ (the half-integer powers of $\pi(0)\pi(1)$
combine to integer powers), hence a power series in $z$.  The graphs with
minimum degree at least two on at most four vertices are $K_3$, $C_4$,
$K_4^-$ and $K_4$, and a disjoint union of two of them has at least six
vertices.  For $K_3$ and $C_4$ all degrees are $2$; $K_4^-$ has two vertices
of degree $3$ and $K_4$ four.  Since $[z]\pi(1)=[z]X_1=a^d$ and
$\E U^3=(\pi(0)-\pi(1))/\sqrt{\pi(0)\pi(1)}$, the leading term of
$\beta^5(\E U^3)^2$ is $b^5z^4/a^d=b^4uz^4$, and that of $\beta^6(\E U^3)^4$
is $b^4u^2z^4$.  Taking logarithms (products of two non-constant terms are
$O(z^6)$),
\[
 \log P_X(z)\equiv Nf(z)+T(X)\beta^3+C_4(X)\beta^4+u\,b^4D(X)z^4+u^2b^4K(X)z^4
 \pmod{z^5}.
\]
Apply this to $X=H$ and to $X=G$ (with $N=nM$ and $N=n$): $f$ and $\beta$
depend only on $(d,a)$, and $N m_j=-j[z^j]\log P$, which gives the two
identities.

\emph{Counting lifts.}  A covering map is injective on every set of
vertices at pairwise distance at most two (a vertex has exactly one
neighbour over each neighbour of its image), so every copy of $K_3$, $C_4$,
$K_4^-$ or $K_4$ in $H$ maps isomorphically onto a copy in $G$; for $C_4$
note that a $4$-cycle of $H$ maps to a closed non-backtracking walk of
length four in the simple graph $G$, i.e.\ a $4$-cycle.  A copy of $K_3$ or
$C_4$ in $G$ has as many lifts as its monodromy has fixed points, which
gives the formulas for $\partial T$ and $\partial C_4$.  For a copy $Q$ of
$K_4^-$ or $K_4$ in $G$ pick a vertex $v$ adjacent to all others; a lift
through a given vertex over $v$ exists, and is then unique, if and only if
the monodromies of the triangles of $Q$ through $v$ fix that vertex.  Hence
$0\le M-\#\{\text{lifts of }Q\}\le M\sum_{c}p_c$ over these (at most three)
triangles, and summing over $Q$ gives $0\le\partial D+\partial K\le
C_G\,\partial T$.  The last display follows, with $b>0$.
\end{proof}

\begin{lemma}\label{lem:exact-implication}
Let $\Gamma_G=\pi_1(X(G))$, where $X(G)$ is the $2$-complex obtained from
$G$ by filling every triangle with a $2$-cell.  The following are
equivalent: \textup{(i)} for every $M$ and every $M$-sheeted cover,
$\Delta_3=0$ implies $\Delta_4=0$; \textup{(ii)} for every $4$-cycle $c$ of
$G$, the element of $\Gamma_G$ represented by $c$ (well defined up to
conjugacy and inversion) is trivial in every finite quotient of $\Gamma_G$.
\end{lemma}

\begin{proof}
Use aligned covers: $\pi_1(G)$ is free on the non-tree edges, an aligned
tuple $\bsigma$ is a homomorphism $\pi_1(G)\to\Sym_M$, and the monodromy of a
closed walk $c$ is the image of its class, so $p_c$ is the fraction of points
moved by it.  By Lemma~\ref{lem:moment-loops}, $\Delta_3=0$ if and only if
all triangle classes act trivially, i.e.\ $\bsigma$ factors through
$\Gamma_G=\pi_1(G)/\langle\!\langle\text{triangles}\rangle\!\rangle$; then
$\partial T=\partial D=\partial K=0$ and
$\Delta_4=(4b^4/n)\sum_{\text{squares}}p_c$ exactly.  So (i) fails iff some
homomorphism $\Gamma_G\to\Sym_M$ moves a point by some square class.  Such a
homomorphism has finite image, in which the square class is non-trivial;
conversely, if a square class survives in a finite quotient $Q$, the left
regular action of $Q$ on itself gives a homomorphism $\Gamma_G\to\Sym_{\abs
Q}$, realized by an aligned cover, in which that class moves every point.
\end{proof}

\subsection{A construction}

\begin{lemma}\label{lem:construction}
Given a finite presentation $\langle S\mid\mathsf R\rangle$ of a group
$\Gamma$ and a word $w$ over $S$, one can effectively construct a finite
connected $2$-dimensional simplicial complex $K$, whose $1$-skeleton $G_K$ is
a simple graph, and an isomorphism $\pi_1(K)\cong\Gamma$, given on generators
by explicit words in both directions, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every $3$-cycle of $G_K$ is null-homotopic in $K$;
\item every $4$-cycle of $G_K$ is null-homotopic in $K$ or freely homotopic
to a loop representing $w$ or $w^{-1}$;
\item at least $\abs{V(K)}/5$ of the $4$-cycles are of the second kind.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: a simplicial presentation complex.}  Add a generator $t$ and
the relator $t^{-1}w$; this presents the same group, with $t\mapsto w$.
Discard empty relators.  Let $Y_0$ be the graph with one vertex $*$ and, for
each generator, a cycle of length $4$ through $*$, these cycles sharing only
$*$; it is a simplicial $1$-complex with $\pi_1(Y_0)$ free on the
generators.  Each relator $v=x_1\cdots x_m$ ($x_i$ generators or inverses,
$m\ge1$) determines a closed edge path $o_0,o_1,\dots,o_{4m}=o_0$ in $Y_0$,
running around the cycle of $x_i$ in the direction given by the sign.
Consecutive vertices $o_i,o_{i+1}$ are distinct, but the path may revisit
vertices and edges, and may traverse an edge back and forth.

For each relator $v$ take an abstract triangulated disc $D_v$ as follows.
Its vertices are \emph{new} boundary vertices $o'_0,\dots,o'_{4m-1}$,
pairwise distinct, interior vertices $\iota_0,\dots,\iota_{4m-1}$ and a
centre $\kappa$ (indices mod $4m$); its triangles are
$\{o'_i,o'_{i+1},\iota_{i+1}\}$, $\{o'_i,\iota_i,\iota_{i+1}\}$ and
$\{\kappa,\iota_i,\iota_{i+1}\}$, $i\in\Z/4m$.  As $4m\ge4$, these are
$12m$ distinct triangles on $8m+1$ distinct vertices, forming an annulus
between the cycles $(o'_i)$ and $(\iota_i)$ and a cone over $(\iota_i)$, so
$\abs{D_v}$ is a closed disc with boundary the cycle $(o'_i)$.  The disjoint
union of the discs for different relators is taken, so interior vertices of
different relators are different.  The map $f_v:o'_i\mapsto o_i$ on the
boundary is simplicial from the boundary cycle of $D_v$ to $Y_0$ (it sends
the edge $o'_io'_{i+1}$ to the edge $o_io_{i+1}$), and we let
\[
 Y=\Big(\abs{Y_0}\sqcup\bigsqcup_v\abs{D_v}\Big)\Big/\big(p\sim f_v(p),\
 p\in\partial\abs{D_v}\big)
\]
be the space obtained by gluing each disc along the edge path of its
relator.  It is a CW complex with one $2$-cell per relator, attached along
a loop representing that relator, so $\pi_1(Y)$ is the presented group.
The gluing identifies only boundary points; points in the interior of a
disc are never identified with anything.

Let $K_0$ be the abstract simplicial complex on the vertex set
$V(Y_0)\sqcup\bigsqcup_v\{\iota_i,\kappa\}$ whose simplices are the
simplices of $Y_0$ and the images of the simplices of the $D_v$ under the
vertex map $F$ that is $f_v$ on boundary vertices and the identity on
interior vertices.  We check that $F$ is injective on each simplex and that
it maps distinct simplices of $\bigsqcup_vD_v$ not contained in a boundary
cycle to distinct simplices.  A simplex of $D_v$ not contained in the
boundary contains an interior vertex, and its boundary vertices are either
at most one vertex, or one of the pairs $\{o'_i,o'_{i+1}\}$ (in
$\{o'_i,o'_{i+1},\iota_{i+1}\}$); in the latter case $o_i\ne o_{i+1}$.
The vertex $\iota_j$ is joined in $D_v$ exactly to $\iota_{j\pm1}$,
$\kappa$, $o'_{j-1}$ and $o'_j$, and $o_{j-1}\ne o_j$.  Hence the image
of a simplex with an interior vertex determines its interior vertices (they
are not identified with anything) and its relator, and then the simplex:
the edges $\{o'_{j-1},\iota_j\}$ and $\{o'_j,\iota_j\}$ have different
images, the only triangle with exactly one interior vertex $\iota_j$ is
$\{o'_{j-1},o'_j,\iota_j\}$, and the two triangles containing
$\{\iota_i,\iota_{i+1}\}$ differ in $\kappa$.  Thus the open simplices of
$\abs{K_0}$ not in $\abs{Y_0}$ are in bijection with the open simplices of
the discs not in their boundaries, and $K_0$ is a $2$-dimensional
simplicial complex; its $1$-skeleton is a simple graph.

The affine extensions of $F$ and of the identity of $Y_0$ define a
continuous map $Y\to\abs{K_0}$.  It is surjective, injective on every
closed simplex (as $F$ is injective on vertices of a simplex), and it maps
the interiors of distinct disc simplices, which are not identified in $Y$,
to disjoint open simplices of $\abs{K_0}$, while points of the disc
boundaries are already identified with points of $\abs{Y_0}$ in $Y$.  So it
is a continuous bijection from a compact space to a Hausdorff space, hence a
homeomorphism, and $\pi_1(K_0)\cong\pi_1(Y)$ is the presented group, the
isomorphism being read off along a spanning tree of the $1$-skeleton.  We
do not claim that the image of $D_v$ is an embedded disc in $\abs{K_0}$:
when the relator revisits a vertex of $Y_0$, boundary points of $D_v$ are
identified with each other.

\emph{Step 2: barycentric subdivision.}  Let $K_1$ be the barycentric
subdivision of $K_0$: its vertices are the simplices of $K_0$, and its
simplices are the chains for inclusion.  It is homeomorphic to $K_0$.  Its
$1$-skeleton is a \emph{flag} graph: pairwise comparable simplices form a
chain, so every $3$-cycle is a $2$-simplex.  Every $4$-cycle
$\sigma_1\sigma_2\sigma_3\sigma_4$ of $K_1$ is null-homotopic: if it has a
chord it is the union of two $2$-simplices; otherwise $\sigma_1,\sigma_3$ and
$\sigma_2,\sigma_4$ are incomparable, so, up to renaming,
$\sigma_1,\sigma_3\subsetneq\sigma_2,\sigma_4$, and $\tau=\sigma_2\cap\sigma_4$ is a simplex
with $\sigma_1,\sigma_3\subseteq\tau\subsetneq\sigma_2,\sigma_4$; $\tau$ differs from
$\sigma_1,\sigma_3$ (which are incomparable), so the cycle lies in the cone
formed by the four $2$-simplices $\{\sigma_i,\tau,\sigma_{i+1}\}$.  Hence
every closed edge walk of length at most $4$ in $K_1$ is null-homotopic
(remove backtracks; a closed non-backtracking walk of length $3$ or $4$ in a
simple graph is a $3$- or $4$-cycle).  The cycle of $t$ becomes a cycle
$\gamma=g_0g_1\cdots g_7$ of length $8$ in $K_1$, representing $t=w$.

\emph{Step 3: a tube.}  Attach to $\gamma$ the triangulated annulus $A$
consisting of: vertices $a_{i,j}$, $i\in\Z/8$, $1\le j\le5$, with $a_{i,0}=g_i$,
and triangles $\{a_{i,j},a_{i+1,j},a_{i+1,j+1}\}$, $\{a_{i,j},a_{i,j+1},a_{i+1,j+1}\}$
for $0\le j<5$; a $4$-cycle $q_0q_1q_2q_3$ with triangles
$\{q_k,\ell_{2k},\ell_{2k+1}\}$, $\{q_k,\ell_{2k+1},\ell_{2k+2}\}$,
$\{q_k,q_{k+1},\ell_{2k+2}\}$, where $\ell_i=a_{i,5}$ and indices are cyclic;
and vertices $c_{k,m}$, $k\in\Z/4$, $1\le m\le L$, with $c_{k,0}=q_k$ and
triangles $\{c_{k,m},c_{k+1,m},c_{k+1,m+1}\}$, $\{c_{k,m},c_{k,m+1},c_{k+1,m+1}\}$ for
$0\le m<L$.  (The two families $a_{i,j}$ and $c_{k,m}$ are disjoint sets of
vertices.)  Let $K_2=K_1\cup A$.  All vertices of $A$ other than the $g_i$
are new, $A$ meets $K_1$ exactly in $\gamma$, and one checks as before that
$K_2$ is a simplicial complex with simple $1$-skeleton $G_K$.  $A$
deformation retracts onto $\gamma$, so $\pi_1(K_2)=\pi_1(K_1)\cong\Gamma$,
and the circle $(c_{k,m})_{k\in\Z/4}$ at every level $m$ is freely homotopic in
$K_2$ to $\gamma$, i.e.\ represents a conjugate of $w^{\pm1}$.

Let $r$ be the simplicial map from the subcomplex of $K_2$ spanned by $V(K_1)\cup\{a_{i,j}\}$ to
$K_1$ that is the identity on $K_1$ and sends $a_{i,j}$ to $g_i$; it is homotopic to the
identity (collapse the first five levels of the tube vertically).  A closed
walk of length at most $4$ meeting $K_1$ stays within distance $2$ of
$K_1$, hence in the domain of $r$; its image is a closed walk of length at
most $4$ in $K_1$, null-homotopic by Step~2, so the walk is null-homotopic.
A closed walk of length at most $4$ not meeting $K_1$ lies in $A$ (its
vertices outside $A$ would be in $K_1$).  Let $\phi:A\to C_4$ be the
simplicial map to the $4$-cycle with $\phi(a_{i,j})=\lfloor i/2\rfloor$,
$\phi(q_k)=\phi(c_{k,m})=k$; it maps every edge of $A$ to an edge or a vertex,
and it induces an isomorphism $\pi_1(A)\cong\pi_1(C_4)\cong\Z$, since a
level circle of the second part of the tube is mapped isomorphically.  A
closed walk of length $3$ has image of winding number $0$, so it is
null-homotopic in $A$; a closed walk of length $4$ has winding number $0$
or $\pm1$, so it is null-homotopic in $A$ or freely homotopic to a level
circle, hence to $\gamma^{\pm1}$.  This proves (a) and (b) for $K=K_2$.

Finally the $L+1$ level circles of the second part are $4$-cycles of the
second kind.  With $V_0=\abs{V(K_1)}+44$ we have $\abs{V(K_2)}=V_0+4L$, so
$L=V_0$ gives (c).  Every step is effective, and the isomorphism
$\pi_1(K_2)\cong\Gamma$ is the one of the presentation complex, read off
along a spanning tree.
\end{proof}

\begin{lemma}\label{lem:regularize}
Let $K$ be as in Lemma~\ref{lem:construction}, let $d$ exceed the maximal
degree of $G_K$, and let $D=\sum_{x\in V(K)}(d-\deg x)\ge3$.  One can
effectively construct a finite connected simple $d$-regular graph $G$, made
of $h\ge1$ disjoint copies of $G_K$ joined by additional edges, such that
every $3$-cycle and every $4$-cycle of $G$ lies in one copy, and
$\pi_1(X(G))\cong\pi_1(X(G_K))^{*h}*\Fr_s$ for some $s\ge0$, the factors
being the fundamental groups of the copies.
\end{lemma}

\begin{proof}
Choose a prime $p\ge D$ and a set $\Xi\subseteq\mathbb F_p$ of size $D$.
The bipartite graph on points $(\xi,y)$ and lines $(\alpha,\eta)$,
$\xi,\alpha\in\Xi$, $y,\eta\in\mathbb F_p$, with $(\xi,y)$ on $(\alpha,\eta)$
iff $y=\alpha\xi+\eta$, is $D$-regular, and two distinct points lie on at
most one common line; it has no $4$-cycles, and being bipartite no odd
cycles.  Let $Y$ be a connected component; it is connected, simple,
$D$-regular, of girth at least $6$.  Take a copy of $G_K$ for every vertex
of $Y$, list the $D$ missing edge ends of each copy, and for every edge of
$Y$ join one missing end in each of the two copies, using each end once.
The result $G$ is $d$-regular and simple (two copies are joined by at most
one edge).  A cycle of $G$ that uses joining edges uses each of them at most
once, so the joining edges it uses form a non-empty edge set of $Y$ with all
degrees even, which contains a cycle of $Y$; hence it has length at least
$6$.  So all triangles and $4$-cycles of $G$ lie in copies, $X(G)$ is the
union of the copies of $X(G_K)$ and the joining edges.  This is a graph of
spaces over $Y$ whose edge spaces are points (the joining edges), so by van
Kampen's theorem $\pi_1(X(G))$ is the free product of the
$h=\abs{V(Y)}$ copies of $\pi_1(X(G_K))$ with the free group of rank
$s=\abs{E(Y)}-\abs{V(Y)}+1$.
\end{proof}

By Lemma~\ref{lem:construction}(a), filling the triangles of $G_K$ that are
not $2$-simplices of $K$ does not change the fundamental group, so
$\pi_1(X(G_K))\cong\pi_1(K)\cong\Gamma$, and (b) continues to hold in
$X(G_K)$.

\subsection{Undecidability and tolerance}

\begin{theorem}\label{thm:undecidable}
Fix $a=e^{-2J}\in(0,1)$.  There is no algorithm that decides, for a finite
connected simple regular base $G$, whether $\Delta_3=0$ implies $\Delta_4=0$
for all covers of $G$.
\end{theorem}

\begin{proof}
Given a finite presentation $\langle S\mid\mathsf R\rangle$ of a group
$\Gamma$ and $s\in S$, Lemmas~\ref{lem:construction} (with $w=s$)
and~\ref{lem:regularize} produce a regular base $G_s$ with
$\Gamma_{G_s}\cong\Gamma^{*h}*\Fr_{s'}$ in which every $4$-cycle represents
the identity or a conjugate of $s^{\pm1}$ in one of the copies of $\Gamma$,
and every copy contains such a $4$-cycle.  By
Lemma~\ref{lem:exact-implication}, the implication holds for $G_s$ if and
only if the copies of $s$ are trivial in every finite quotient of
$\Gamma^{*h}*\Fr_{s'}$, i.e.\ if and only if $s$ is trivial in every finite
quotient of $\Gamma$ (a finite quotient of $\Gamma$ extends to the free
product by killing the other factors, and a finite quotient of the free
product restricts to one of each copy).  Hence the implication holds for all
$G_s$, $s\in S$, if and only if $\Gamma$ has no non-trivial finite quotient.
By \cite[Theorem~A]{bridsonWilton2015profinite}, there is no algorithm
that decides whether a finitely presented group has a proper subgroup of
finite index.  This is the same as having a non-trivial finite quotient: the
action on the cosets of a proper subgroup of finite index is a
homomorphism onto a non-trivial (transitive) finite permutation group, and
conversely the kernel of a surjection onto a non-trivial finite group is a
proper subgroup of finite index.  So an algorithm deciding the
implication, applied to the finitely many bases $G_s$, $s\in S$, would
decide whether $\Gamma$ has a non-trivial finite quotient, and no such
algorithm exists.
\end{proof}

The degree of $G_s$ in this proof depends on the presentation; a uniform
degree bound would require a more economical layout of the presentation
complex, which we do not pursue.  Undecidability of exact implications says
nothing about the existence of an LDP.  The following example shows why exact
solution counts cannot replace approximate ones in a rate formula.

\begin{lemma}\label{lem:BS-approx}
Let $\Lambda=\langle A,B\mid AB^2A^{-1}=B^3\rangle$ and
$u=[ABA^{-1},B]$, $[x,y]=xyx^{-1}y^{-1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $u$ is trivial in every finite quotient of $\Lambda$, and the number
of homomorphisms $\Lambda\to\Sym_M$ is $M!$ times the number of partitions of
$M$ into parts prime to $6$, hence between $M!$ and $2^MM!$.
\item There is $C_0$ such that for every $M$ there are $(A,B)\in\Sym_M^2$
with $AB^2A^{-1}B^{-3}$ moving at most $C_0$ points and all but at most
$C_0$ points lying in $3$-cycles of $u(A,B)$; moreover $B$ can be any
permutation with one cycle of length $6\lfloor M/6\rfloor$ and the other
points fixed (for $M<6$ this is the identity).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In a homomorphism to a finite group let $B$ have order $m$.  Since
$B^2$ and $B^3$ are conjugate they have the same order, so
$\gcd(2,m)=\gcd(3,m)$, hence both are $1$.  Then $B\in\langle B^2\rangle$, so
$ABA^{-1}\in\langle B^3\rangle$ commutes with $B$ and $u=1$.  For the count:
if $B\in\Sym_M$ has order prime to $6$, then $B^2$ and $B^3$ have the cycle
type of $B$ and are conjugate, and the solutions $A$ form a coset of the
centralizer $Z(B^2)=Z(B)$; otherwise there is no solution.  Summing
$\abs{Z(B)}$ over the conjugacy classes of $B$ gives $M!$ per cycle type
with parts prime to $6$, and the number of partitions of $M$ is at most
$2^{M-1}$.

(b) Let $M=6l+e$, $0\le e\le5$.  If $l\le2$, i.e.\ $M\le17$, every pair
$(A,B)$ satisfies the bounds once $C_0\ge17$; for $l=0$ the stated $B$ is
the identity.  Let $l\ge3$; the last $e$ points are fixed by $A$ and $B$.
Write the other points as $(h,r,i)\in\{0,1\}\times\Z/3\times\Z/l$.  Let
$B(h,r,i)=(h,r+1,i)$ for $r\ne2$, and $B(h,2,i)=(h',0,i')$, where
$h'l+i'\equiv hl+i+1\pmod{2l}$; $B$ is a $6l$-cycle and $B^3(h,r,i)=(h,r,i+1)$
unless $i=l-1$.  Let $C(h,r,i)=(1-h,-r,i+h)$.  Then $C^2(h,r,i)=(h,r,i+1)$,
which differs from $B^3$ at $6$ points, and $C$ has three cycles of length
$2l$; let $C'=C\circ\theta$, $\theta$ a $3$-cycle on one point of each, a
$6l$-cycle differing from $C$ at $3$ points.  Choose $A$ with $ABA^{-1}=C'$
(any of the $6l$ choices).  Then $C'^2$ differs from $C^2$ in at most $6$
points, so $AB^2A^{-1}B^{-3}$ moves at most $12$ points.  Let $\tilde B$ agree
with $B$ except $\tilde B(h,2,l-1)=(h,0,0)$ (two points).  A direct
computation gives
$C\tilde BC^{-1}\tilde B^{-1}(h,r,i)=(h,r+1,i-\one_{r=0}+\one_{r=2})$, all of
whose cycles have length $3$; and $u(A,B)=C'BC'^{-1}B^{-1}$ differs from
$C\tilde BC^{-1}\tilde B^{-1}$ at a bounded number of points.  Finally,
conjugating $(A,B)$ simultaneously, $B$ can be any permutation of the stated
cycle type.
\end{proof}

\begin{proposition}\label{prop:tolerance}
For every $K>0$ there are a finite connected simple regular base and
$C<\infty$ such that, for all $M$, $\Delta_3=0$ forces $\Delta_4=0$, and for
all large $M$
\[
 \P\big(0<\Delta_3\le C/M,\ \Delta_4\ge 2b^4/5\big)\ge(M!)^K\,\P(\Delta_3=0).
\]
\end{proposition}

\begin{proof}
\emph{The group.}  Fix $k>4K$ and a finite presentation $\langle
x,y\mid\mathsf R_4\rangle$ of $A_4$ in which $x$ is a $3$-cycle (e.g.\ the
multiplication table).  Let $\Gamma_k$ be presented by $A,B$, generators
$x_i,y_i$ ($1\le i\le k$), the relator of $\Lambda$, the relators
$\mathsf R_4$ in $(x_i,y_i)$ for each $i$, and $x_iu^{-1}$.  In a
homomorphism to a finite group, $u\mapsto1$ by Lemma~\ref{lem:BS-approx}(a),
so $x_i\mapsto1$, and since the normal closure of a $3$-cycle in $A_4$ is
$A_4$ the whole $i$-th factor is killed.  Hence
$\#\mathrm{Hom}(\Gamma_k,\Sym_M)=\#\mathrm{Hom}(\Lambda,\Sym_M)\le2^MM!$, and $u$
and its conjugates are trivial in every finite quotient.

\emph{Approximate solutions.}  Let $\mathcal B_M$ be the set of permutations
with one cycle of length $6\lfloor M/6\rfloor$ and the other points fixed;
for $M\ge6$,
$\abs{\mathcal B_M}=M!/(6\lfloor M/6\rfloor(M-6\lfloor M/6\rfloor)!)\ge
M!/(120M)$.  For $B\in\mathcal B_M$ take $A$ as in
Lemma~\ref{lem:BS-approx}(b), and let $U$ be obtained from $u(A,B)$ by
keeping $4q$ of its $3$-cycles, $q$ maximal, and fixing all other points;
$U$ differs from $u(A,B)$ at $O(1)$ points and $M-12q=O(1)$.  Grouping the
$3$-cycles of $U$ into $q$ bundles of four and identifying each bundle of
$12$ points with $A_4$ so that left multiplication by $x$ is the given four
$3$-cycles defines a homomorphism $\rho:A_4\to\Sym_M$ with $\rho(x)=U$ (regular
on each bundle, trivial elsewhere).  Conjugating $\rho$ by the centralizer of
$U$, of order $3^{4q}(4q)!\,(M-12q)!$, gives homomorphisms with $x\mapsto U$;
the stabilizer is the centralizer of $\rho(A_4)$, of order
$12^qq!\,(M-12q)!$.  So there are at least
$3^{4q}(4q)!/(12^qq!)=(M!)^{1/4+o(1)}$ such homomorphisms, chosen
independently for $i=1,\dots,k$.  All relators of $\Gamma_k$ then move
$O(1)$ points and $u$ moves $M-O(1)$ points, and we obtain at least
$(M!)^{1+k/4-o(1)}$ distinct tuples.

\emph{The base.}  Apply Lemmas~\ref{lem:construction} (to $\Gamma_k$ and
$w=u$) and~\ref{lem:regularize}; let $G$ be the resulting $d$-regular base,
$\Gamma_G\cong\Gamma_k^{*h}*\Fr_s$.  By Lemma~\ref{lem:exact-implication},
$\Delta_3=0$ forces $\Delta_4=0$.  Aligned tuples of $G$ with $\Delta_3=0$
are the homomorphisms $\Gamma_G\to\Sym_M$, at most $(2^MM!)^h(M!)^s$ of
them.  Fix words realizing the isomorphism $\Gamma_G\cong\Gamma_k^{*h}*\Fr_s$
in both directions.  Substituting, in each copy independently, an
approximate solution as above, and arbitrary permutations for the free
generators, into the words for the non-tree edges of $G$ gives aligned
tuples of $G$ in which every triangle class moves $O(1)$ points (it is a
fixed product of conjugates of relators of the copies) and every
$4$-cycle of the second kind moves $M-O(1)$ points (it is a conjugate of
$u^{\pm1}$ times a fixed product of conjugates of relators); and, as in the
first subsection, each aligned tuple arises from at most $M^{O(1)}$
substitutions.  By Lemma~\ref{lem:moment-loops}, these tuples have
$\Delta_3\le C/M$, and, since at least $n/5$ of the $4$-cycles of $G$ are of
the second kind (Lemma~\ref{lem:construction}(c) in each copy),
$\Delta_4\ge(4b^4/n)(n/5)(1-O(1/M))-C_{G,J}\Delta_3\ge2b^4/5$ for large $M$.
In particular $\Delta_4\ne0$, so $\Delta_3>0$.  The number of these tuples is
at least $(M!)^{h(1+k/4)+s-o(1)}$, and aligned tuples are uniform under
$\P_0$; the ratio of the two probabilities is at least
$(M!)^{hk/4-o(1)}\ge(M!)^K$ for large $M$.
\end{proof}

Whether a
finitely presented group with a non-trivial finite quotient has many
approximate actions is a different matter; on the existence side see
\cite{kharlampovichMyasnikovSapir2013complex} for residually finite groups
with algorithmically complex word problems, and
\cite{beckerLubotzkyThom2018stability,bowenEtAl2024subgroup,bowenChapmanVidick2025undecidability}
for the question which invariant random subgroups are co-sofic.

\section{The limiting zero measure and free probability}
\label{app:free}

This appendix describes the limit $\nu_\infty$ of Proposition~\ref{prop:speed}
in operator terms.  We distinguish three objects: the limit of the zero
measures of typical covers (a statement about one sample), the zero measure
of the average polynomial $\E P_H$, and finite free convolutions of
polynomials.

Let $G$ be a base with couplings $a_e=e^{-2J_e}\in(0,1)$, and let
$\mu^\circ_G=(-\mathrm{id})_*\nu_\infty$ be the half-turned limit measure,
with moments $p_k(\mu^\circ_G)=\int u^k\,d\mu^\circ_G$.  Since $\nu_\infty$
is conjugation-invariant, Lemma~\ref{lem:shares-general}(d) gives
\begin{equation}\label{eq:free-moments}
 p_k(\mu^\circ_G)=(-1)^k\int\zeta^{-k}d\nu_\infty
 =-\frac{(-1)^k}n\sum_{v\in V}\tau_k(v),\qquad k\ge1,
\end{equation}
where $\tau_k(v)$ is the $k$-th Taylor coefficient of the occupation
probability of the root of the ball of radius $k$ of the universal cover tree
$\mathcal T=\mathcal T_G$ at a vertex over $v$.  (For a cover $H$,
$p_k((-\mathrm{id})_*\nu_H)=-\frac k{nM}[z^k]\log P_H(-z)$, and
\eqref{eq:free-moments} is its limit along locally tree-like covers.)

\paragraph{Rotations.}  For an edge $e=xy$ of a graph, oriented from $x$ to
$y$, let $R_e$ be the unitary of $\ell^2$ of the vertex set that acts on
$\operatorname{span}\{\delta_x,\delta_y\}$ by
$\delta_x\mapsto a_e\delta_x+s_e\delta_y$,
$\delta_y\mapsto-s_e\delta_x+a_e\delta_y$, $s_e=\sqrt{1-a_e^2}$, and fixes
every other $\delta_z$.  A \emph{proper colouring} of the edges of
$\mathcal T$ with colours $1,\dots,q$ is one in which every colour class is a
matching; for each colour $c$ the rotations of the edges of colour $c$
commute and their product $U_c$ is a well-defined unitary of
$\ell^2(V(\mathcal T))$.  Put $U=U_1\cdots U_q$.  The colouring is not
required to be invariant under the deck group.

\begin{lemma}\label{lem:tree-det}
Let $T$ be a finite tree with couplings, and let $U$ be the product, in any
order, of the rotations $R_e$ of all edges of $T$, each edge taken once and
with any orientation.  Then $\det(I-D_\bx U)=P_T(-\bx)$, where $D_\bx$ is
the diagonal matrix of the vertex variables, and for every vertex $v$ and
$k\ge1$,
\[
 (U^k)_{vv}=-(-1)^k\,[t^k]\rho_v(t),
\]
$\rho_v$ the occupation probability of $v$ in $T$ at the common activity
$t$.
\end{lemma}

\begin{proof}
Expanding the determinant in principal minors,
$\det(I-D_\bx U)=\sum_{S\subseteq V(T)}(-1)^{\abs S}\bx^S\det U[S]$, where
$U[S]$ is the principal submatrix on $S$.  We show
$\det U[S]=\prod_{e\in\partial S}a_e$.  With $e_W=\bigwedge_{x\in W}\delta_x$
(in a fixed order), $\det U[S]=\langle e_S,\Lambda^{\abs S}(U)e_S\rangle$
and $\Lambda^{\abs S}(U)$ is the product of the operators
$\Lambda^{\abs S}(R_e)$.  For $e=xy$ and $\abs W=\abs S$:
$\Lambda(R_e)e_W=e_W$ if $\abs{W\cap\{x,y\}}\in\{0,2\}$ (if both ends are in
$W$, the factor is $\det R_e=1$), and
$\Lambda(R_e)e_W=a_ee_W\pm s_ee_{W\triangle\{x,y\}}$ if $e\in\partial W$.
Expanding the product, $\langle e_S,\Lambda(U)e_S\rangle$ is a sum over
the sets $F\subseteq E(T)$ of edges at which the second term is chosen; a
term is non-zero only if the final set
$S\triangle\bigtriangleup_{e\in F}\{x_e,y_e\}$ equals $S$, i.e.\ every
vertex has even degree in $F$.  Each edge occurs once, so $F$ is an even
subgraph of a tree, hence empty.  The remaining term has the current set
equal to $S$ at every step and equals $\prod_{e\in\partial S}a_e$.  This
proves the identity, since
$P_T(-\bx)=\sum_S(-1)^{\abs S}\bx^S\prod_{e\in\partial S}a_e$.

For the second statement, as formal power series,
$-x_v\partial_{x_v}\log\det(I-D_\bx U)=x_v\operatorname{tr}\big((I-D_\bx
U)^{-1}E_{vv}U\big)=\sum_{m\ge0}x_v\big(U(D_\bx U)^m\big)_{vv}$, which at
$\bx=t\one$ is $\sum_{k\ge1}t^k(U^k)_{vv}$.  On the other side,
$x_v\partial_{x_v}[P_T(-\bx)]=(y_v\partial_{y_v}P_T)(-\bx)$, so the left side
at $\bx=t\one$ is $-\rho_v(-t)$.  Compare coefficients.
\end{proof}

\begin{proposition}\label{prop:rotations}
For every proper edge colouring of $\mathcal T$ with finitely many colours,
every product order, every choice of orientations, every $v\in V$, every
$\tilde v$ over $v$ and every $k\ge1$,
\[
 \langle\delta_{\tilde v},U^k\delta_{\tilde v}\rangle=-(-1)^k\tau_k(v),
 \qquad\text{hence}\qquad
 p_k(\mu^\circ_G)=\frac1n\sum_{v\in V}\langle\delta_{\tilde v},U^k
 \delta_{\tilde v}\rangle .
\]
In particular the right side does not depend on the colouring, the order
of the product, or the orientations.
\end{proposition}

\begin{proof}
If $G$ has no edges, $U=I$, $n=1$, $\rho=t/(1+t)$ and both sides equal $1$.
Otherwise let $q\ge1$ be the number of colours, $R\ge qk$, $T_R$ the ball of
radius $R$ around $\tilde v$ in $\mathcal T$, and $U^{(R)}=U_1^{(R)}\cdots
U_q^{(R)}$ the corresponding product of the rotations of the edges of $T_R$.
For a vertex $y$ at distance less than $R$ from $\tilde v$, the edge of colour
$c$ at $y$ (if any) lies in $T_R$, so $U_c\delta_y=U_c^{(R)}\delta_y$, and
both are supported within distance $1$ of $y$.  Starting from
$\delta_{\tilde v}$, before each of the $qk$ factors of $U^k$ is applied the
vector is supported within distance $qk-1<R$, so
$U^k\delta_{\tilde v}=(U^{(R)})^k\delta_{\tilde v}$.  Lemma~\ref{lem:tree-det}
gives $((U^{(R)})^k)_{\tilde v\tilde v}=-(-1)^k[t^k]\rho_{\tilde v}(T_R)$, and
since $R\ge k$ the ball of radius $k$ around $\tilde v$ in $T_R$ is that of
$\mathcal T$, so by Lemma~\ref{lem:shares-general}(c) this coefficient is
$\tau_k(v)$.  Average over $v$ and use \eqref{eq:free-moments}.
\end{proof}

\paragraph{Freeness with amalgamation.}  Now let the colouring, couplings and
orientations be lifted from a proper edge colouring of $G$, so that they are
invariant under the deck group.  Let $\mathcal D\cong\C^V$ be the algebra of
bounded functions on $V(\mathcal T)$ that are constant on the fibres, acting
diagonally, let $\mathcal A_c$ be the $*$-algebra generated by $\mathcal D$,
$U_c$ and $U_c^*$, and $\mathcal A$ the one generated by all of them.  Every
element of $\mathcal A$ commutes with the deck group, which acts transitively
on each fibre, so $E(B)_v=\langle\delta_{\tilde v},B\delta_{\tilde v}\rangle$
does not depend on the lift $\tilde v$.  $E:\mathcal A\to\mathcal D$ is
positive, $\mathcal D$-bimodular and the identity on $\mathcal D$, i.e.\ a
conditional expectation.

\begin{proposition}\label{prop:amalgamated}
The algebras $\mathcal A_1,\dots,\mathcal A_q$ are free with amalgamation over
$\mathcal D$ with respect to $E$: if $l\ge1$, $B_i\in\mathcal A_{c_i}$,
$c_i\ne c_{i+1}$ and $E(B_i)=0$ for all $i$, then $E(B_1\cdots B_l)=0$.
\end{proposition}

\begin{proof}
$U_c$ preserves the plane spanned by the two ends of every edge of colour $c$
and fixes every other basis vector, and $\mathcal D$ is diagonal; so every
$B\in\mathcal A_c$ is block-diagonal for the partition of $V(\mathcal T)$
into the edges of colour $c$ and the remaining singletons.  If $E(B)=0$, the
diagonal of $B$ vanishes (by deck invariance it vanishes on every fibre), so
$B\delta_y$ is a multiple of $\delta_{y'}$, where $y'$ is the neighbour of $y$
along the edge of colour $c$ at $y$, and $B\delta_y=0$ if there is no such
edge.  Hence $B_1\cdots B_l\delta_{\tilde v}$ is a multiple of $\delta_y$,
where $y$ is the end of the walk from $\tilde v$ along edges of colours
$c_l,c_{l-1},\dots,c_1$.  Consecutive edges have different colours, hence
are different, so the walk is non-backtracking of positive length in a
tree, and $y\ne\tilde v$.
\end{proof}

This is the mechanism used for sums of Jacobi operators in
\cite[Theorem~5.8]{garzaVargasKulkarni2023spectra}; here it is applied to
products of rotations.  In general the scalar distribution of $U$ is then
an operator-valued free multiplicative convolution over $\mathcal D$.  When
all vertices look alike it becomes scalar:

\begin{proposition}\label{prop:free-product}
If every vertex is incident to the same multiset of couplings
$\{J_1,\dots,J_d\}$, then
\[
 \mu^\circ_G=\rho_{J_1}\boxtimes\cdots\boxtimes\rho_{J_d},\qquad
 \rho_J=\tfrac12(\delta_{e^{\mathrm i\alpha}}+\delta_{e^{-\mathrm i\alpha}}),
 \ \cos\alpha=e^{-2J},\ 0<\alpha<\pi/2,
\]
where $\boxtimes$ is free multiplicative convolution of probability measures
on $\T$ (the distribution of a product of free unitaries with the given
distributions; see \cite[\S2.6]{kabluchko2024zeroes}) and the empty product is
$\delta_1$.
\end{proposition}

\begin{proof}
If $d=0$, then $G$ is one vertex, $P_H=(1+z)^M$ and $\mu^\circ_G=\delta_1$.
Let $d\ge1$; $\mathcal T$ is $d$-regular.  Colour its edges with colours
$1,\dots,d$ so that every vertex sees every colour exactly once and every
edge of colour $i$ has coupling $J_i$: colour the $d$ edges at a root
accordingly, and proceed outwards; a vertex reached through an edge of
colour $i$ (coupling $J_i$) has its other $d-1$ edges carrying the multiset
$\{J_1,\dots,J_d\}\setminus\{J_i\}$ and receives the other colours
accordingly.  This colouring need not be lifted from $G$, but
Proposition~\ref{prop:rotations} applies to it.

Fix a vertex $x$ of $\mathcal T$ and the vector state
$\varphi(B)=\langle\delta_x,B\delta_x\rangle$ on $B(\ell^2(V(\mathcal T)))$.
Let $\mathcal B_i$ be the algebra of Laurent polynomials in $U_i$.  On every
block (an edge of colour $i$), $U_i$ acts by a rotation by the angle $\alpha_i$,
$\cos\alpha_i=a_i=e^{-2J_i}$, written in one of the two orders of the basis,
and the two diagonal entries of $R^m$ and of $R^{-m}$ equal
$\cos(m\alpha_i)$.  Every vertex is incident to an edge of colour $i$, so
for every Laurent polynomial $f$ all diagonal entries of $f(U_i)$ equal
$\int f\,d\rho_{J_i}$.  Thus the distribution of $U_i$ in $\varphi$ is
$\rho_{J_i}$, and $\varphi(B)=0$ for $B\in\mathcal B_i$ forces the diagonal
of $B$ to vanish.  The argument of Proposition~\ref{prop:amalgamated} then
shows that $\mathcal B_1,\dots,\mathcal B_d$ are free in
$(B(\ell^2),\varphi)$.  For free unital subalgebras the joint moments of
elements of the different subalgebras are determined by the moments within
each subalgebra (this is a consequence of the definition alone, valid for any
unital linear functional), so
$\varphi(U^k)$, $U=U_1\cdots U_d$, is the $k$-th moment of
$\rho_{J_1}\boxtimes\cdots\boxtimes\rho_{J_d}$ for $k\ge1$; negative moments
are the complex conjugates.  The distribution of the unitary $U$ in the vector
state $\varphi$ is a probability measure on $\T$, determined by its moments,
and by Proposition~\ref{prop:rotations} its $k$-th moment equals
$-(-1)^k\tau_k(v)$ for the base vertex $v$ under $x$.  Since this does not
depend on $x$, averaging over $v$ and \eqref{eq:free-moments} give the claim.
\end{proof}

For limit theorems for free multiplicative convolution on $\T$ see
\cite{bercoviciWang2006limit}, and for the $S$-transform
\cite{raoSpeicher2007multiplication}.

\paragraph{Averages versus samples.}
For the average polynomial, finite free multiplicative convolution
\cite{marcusSpielmanSrivastava2019finite} gives exact formulas at fixed $M$
in special cases (bouquets of loops), and its $M\to\infty$ limit is a free
multiplicative convolution; for polynomials with all roots on $\T$ this
passage to the limit is \cite[Proposition~2.17]{kabluchko2024zeroes}.  This concerns $\E P_H$, not the zero
measure of a typical sample, and the two limits need not coincide; their
equality is a separate statement which we do not use.

\section{Lee--Yang coefficients on covers of the torus}
\label{app:triangle}

This appendix proves Proposition~\ref{prop:Ystar} and
Theorems~\ref{thm:triangle} and~\ref{thm:selection}.  Sections
\ref{app:tri-shares}--\ref{app:tri-local} are local and hold for every cover;
the probabilistic arguments are in Sections
\ref{app:tri-proof-count}--\ref{app:tri-proof-selection}.

Throughout, $G=C_u\square C_v$ with $5\le u\le v$, vertex set
$\Z/u\times\Z/v$, $T=uv$ and $L_0=u\Z\times v\Z$. As in
Section~\ref{sec:triangle}, $u\ge5$ excludes winding $4$-cycles:
every nonzero vector of $L_0$ has length at least five.
For $\lambda\in\Z^2$ we
write $\abs\lambda=\abs{\lambda_1}+\abs{\lambda_2}$.  A \emph{cover} of $G$
is a (finite or infinite, possibly disconnected) graph $X$ with a covering
map $\pi:X\to G$; it is $4$-regular, and every vertex $x$ has exactly one
neighbour over each neighbour of $\pi(x)$.  Moving one step east or north
defines permutations $P,Q$ of $V(X)$, and $X$ is the Schreier graph of
$\langle P,Q\rangle$.  For a subgroup $\Lambda\le L_0$ we write
$X_\Lambda=\Z^2/\Lambda$ for the quotient of the square lattice, a cover of
$G$ on which the translations act transitively; $X_0=\Z^2$ is the plane,
$\mathcal C=X_{\langle(u,0)\rangle}=C_u\square\Z$ the short cylinder, and
$G=X_{L_0}$.  When $u=v$ the cylinder $X_{\langle(0,u)\rangle}$ is
isomorphic to $\mathcal C$ as an unlabelled graph, and we call both
\emph{best cylinders}.  $\mathcal T$ is the $4$-regular tree, the universal
cover of $G$.  Balls $B_R(x)$ are induced subgraphs on the vertices at
distance at most $R$, rooted at $x$.

There are only finitely many isomorphism types of rooted balls of a fixed
radius in $4$-regular graphs.  All constants $C,C_R,w_0,\ldots$ below depend
only on $G$ (and on $R$ where indicated); statements ``for small $w$'' mean
for $0<w\le w_0(G)$.

\subsection{Local shares of the logarithmic coefficients}
\label{app:tri-shares}

Fix $0<w<1$ (later $w=e^{-4J'}$) and put $\varepsilon=w^{-1}-1$.  For a
$4$-regular graph $X$ a \emph{polymer} is a pair $\gamma=(S,F)$ with $S$ a
finite nonempty vertex set and $F\subseteq E(X[S])$ such that the graph
$(S,F)$ is connected.  Two polymers are \emph{incompatible} if their vertex
sets meet.  A \emph{cluster} is a finite sequence
$\Gamma=(\gamma_1,\dots,\gamma_n)$ of polymers whose incompatibility graph
$g(\Gamma)$ on $[n]$ is connected; its Ursell coefficient is
$\phi^T(\Gamma)=\sum_{g'}(-1)^{\abs{E(g')}}$, the sum over connected spanning
subgraphs $g'$ of $g(\Gamma)$.  Its \emph{size} is
$\abs\Gamma=\sum_i\abs{S_i}$, its multiplicity at a vertex $x$ is
$n_x(\Gamma)=\#\{i:x\in S_i\}$, its \emph{used graph} is
$(\bigcup_iS_i,\bigcup_iF_i)$, which is connected, and its weight is
\[
 \omega(\Gamma)=\prod_{i=1}^n w^{2\abs{S_i}}\varepsilon^{\abs{F_i}}
 =\prod_{i=1}^n w^{2\abs{S_i}-\abs{F_i}}(1-w)^{\abs{F_i}} .
\]
For a vertex $x$ and $j\ge1$ put
\begin{equation}\label{eq:tri-share}
 \ell_j(X,x)=\sum_{n\ge1}\frac1{n!}\sum_{\substack{\Gamma=(\gamma_1,\dots,\gamma_n)\\
 \abs\Gamma=j,\ n_x(\Gamma)\ge1}}\frac{n_x(\Gamma)}{j}\,
 \phi^T(\Gamma)\,\omega(\Gamma).
\end{equation}
The used graph of a cluster of size $j$ through $x$ has at most $j$ vertices
and is connected, so it lies in $B_{j-1}(x)$; the sum is finite.  For a
finite graph let $P_X(t)=\sum_{S\subseteq V(X)}t^{\abs S}w^{\abs{\partial S}/2}$;
for a cover of $G$ with the uniform coupling $J'$ this is the activity
polynomial \eqref{eq:activity}, since $w^{1/2}=e^{-2J'}$ and every cut of a
$4$-regular graph has an even number of edges.

\begin{lemma}[Local shares]\label{lem:tri-shares}
Let $X$ be a $4$-regular graph and $x\in V(X)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\ell_j(X,x)$ depends only on the isomorphism class of the rooted ball
$B_{j-1}(x)$, and it is a polynomial in $w$ in which every cluster
contributes a polynomial whose lowest degree is
$\sum_i(2\abs{S_i}-\abs{F_i})\ge\sum_i\abs{\partial S_i}/2$.  A single
polymer $(S,E(X[S]))$ contributes $w^{\abs{\partial S}/2}(1-w)^{\abs{E(X[S])}}$.
\item If $X$ is finite, then $\ell_j(X,x)=\frac1j[t^j]\rho_x(t)$, where
$\rho_x(t)=\sum_{S\ni x}t^{\abs S}w^{\abs{\partial S}/2}/P_X(t)$ is the
occupation probability of $x$, and
$\sum_{x}\ell_j(X,x)=[t^j]\log P_X(t)$.
\item If $X$ is finite, then $\abs{\ell_j(X,x)}\le1/j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The cluster sum through $x$ is determined by the induced graph on
$B_{j-1}(x)$, since the polymers are subgraphs of it.  The degree statements
follow from $2\abs S-\abs F\ge2\abs S-\abs{E(X[S])}=\abs{\partial S}/2$.

(b) Give every vertex its own activity $x_y$.  Since
$\abs{\partial S}/2=2\abs S-\abs{E(X[S])}$ and $w^{-1}=1+\varepsilon$,
\[
 P_X(\bx)=\sum_S\prod_{y\in S}x_yw^2\prod_{e\in E(X[S])}(1+\varepsilon)
 =\sum_S\sum_{F\subseteq E(X[S])}\Big(\prod_{y\in S}x_y\Big)w^{2\abs S}
 \varepsilon^{\abs F}.
\]
Splitting $(S,F)$ into its connected components identifies the pairs $(S,F)$
bijectively with the families of pairwise vertex-disjoint (compatible)
polymers, and the summand is the product of the polymer weights
$\tilde\omega(\gamma)=\bx^{S}w^{2\abs S}\varepsilon^{\abs F}$.  All these
weights lie in the maximal ideal of the formal power series ring in the
variables $x_y$. For an ordered tuple, repetitions allowed, expand
$\prod_{i<j}(1-\mathbf 1[S_i\cap S_j\ne\varnothing])$ over the edge
subsets of the incompatibility graph. Summing with the polymer weights
and dividing by $n!$ gives $P_X$, including the empty tuple. Each edge
subset factors over its connected components on the index set. The
exponential formula therefore gives, as a formal identity,
\[
 \log P_X(\bx)=\sum_{n\ge1}\frac1{n!}\sum_{(\gamma_1,\dots,\gamma_n)}
 \phi^T(\gamma_1,\dots,\gamma_n)\prod_i\tilde\omega(\gamma_i)
\]
(no convergence is needed: each monomial in $\bx$ receives finitely many
terms).  The operator $x_x\partial/\partial x_x$ multiplies the term of a
cluster by $n_x(\Gamma)$; setting all $x_y=t$ and comparing with
$x_x\partial_{x_x}\log P_X=\rho_x$ on the diagonal gives
$j\ell_j(X,x)=[t^j]\rho_x(t)$.  Summing over $x$ gives
$t\frac{d}{dt}\log P_X(t)$, whence the second identity.

(c) Fix $x$ and write $P_X(\bx)=A+x_xB$, where $A,B$ do not involve $x_x$,
and put $A(t),B(t)$ for their values at $x_y=t$ $(y\ne x)$.  By the
Lee--Yang theorem (Theorem~\ref{thm:lee-yang}) $P_X$ does not vanish on the
open polydisc, so for $\abs t<1$ the function $z\mapsto A(t)+zB(t)$ has no
zero in $\abs z<1$; hence $A(t)\ne0$ and $\abs{B(t)}\le\abs{A(t)}$.  The
function $g(t)=tB(t)/A(t)$ is analytic in the unit disc with $\abs{g(t)}<1$,
and $\rho_x=g/(1+g)$ satisfies $\operatorname{Re}\rho_x<\frac12$ and
$\rho_x(0)=0$.  Thus $1-2\rho_x$ has positive real part and value $1$ at
$0$. The Fourier estimate in the proof of
Lemma~\ref{lem:shares-general}(b) now gives $\abs{[t^j]\rho_x}\le1$.
\end{proof}

For an infinite $X$ we use \eqref{eq:tri-share} as the definition.  If $X$
is vertex-transitive (the tree and every $X_\Lambda$) we write
$\ell_j(X)$.  Every ball of $\mathcal T$ or of $X_\Lambda$ ($\Lambda$ of rank at most
one) also occurs in finite covers of $G$ (locally tree-like covers, and the
quotients $X_{\Lambda'}$ with $\Lambda\le\Lambda'$ of finite index whose
other vectors are long), so (c) holds for these graphs as well.

\paragraph{Zero measures of the models.}  For $X\in\{\mathcal T\}\cup
\{X_\Lambda:\operatorname{rank}\Lambda\le1\}$ choose finite covers $H_k$ of
$G$ in which, for every fixed $R$, all but a vanishing fraction of the
vertices have their $R$-ball isomorphic to that of $X$.  By
Lemma~\ref{lem:tri-shares}(b),(c) and \eqref{eq:log-coefficients},
$\int\zeta^{-j}d\nu_{H_k}=-j\,l_j(H_k)\to-j\,\ell_j(X)$, where
$l_j(H)=(TM)^{-1}\sum_x\ell_j(H,x)$ for an $M$-sheeted cover.  Measures on
$\T$ are determined by their moments, so $\nu_{H_k}$ converges to a measure
$\nu_X$ with $l_j(\nu_X):=-\frac1j\int\zeta^{-j}d\nu_X=\ell_j(X)$.  We
write $\nu_{\mathcal T},\nu_{\mathcal C}$; $\nu_{\mathcal T}$ is the
measure $\nu_\infty$ of Proposition~\ref{prop:speed}.

\subsection{Unfolding}
\label{app:tri-unfold}

A covering map $\phi:\tilde X\to X$ of connected graphs is \emph{normal} if
its deck group acts transitively on the fibres.  Then whether a closed walk
of $X$ lifts to a closed walk does not depend on the lift of its starting
point, and the closed walks at a vertex $y$ that lift to closed walks form a
normal subgroup of $\pi_1(X,y)$.  Consequently, if every cycle of a
connected subgraph $\Gamma\subseteq X$ lifts to a closed walk, so does every
closed walk in $\Gamma$ ($\pi_1(\Gamma,y)$ is generated by conjugates of the
fundamental cycles of a spanning tree), and then, for every $\tilde y$ over
$y\in\Gamma$, $\Gamma$ has a unique lift through $\tilde y$, mapped
isomorphically onto $\Gamma$ by $\phi$.  The universal covering
$\mathcal T\to X$ and the coverings $X_\Lambda\to X_{\Lambda'}$
($\Lambda\le\Lambda'$, deck group $\Lambda'/\Lambda$) are normal.

\begin{lemma}[Unfolding]\label{lem:tri-unfold}
Let $\phi:\tilde X\to X$ be a normal covering of connected $4$-regular
graphs, $\phi(\tilde x)=x$, and $d\ge3$.  Suppose that every closed walk of
length less than $d$ starting within distance $d$ of $x$ lifts to a closed
walk.  Then $\ell_j(X,x)=\ell_j(\tilde X,\tilde x)$ for $j<d$, and
\[
 \ell_d(X,x)-\ell_d(\tilde X,\tilde x)=\frac{c_d(x)}{d}\,w^d(1-w)^d,
\]
where $c_d(x)$ is the number of cycles of length $d$ through $x$ that do not
lift to closed walks.
\end{lemma}

\begin{proof}
Let $j\le d$.  Let $\tilde\Gamma$ be a cluster of size $j$ through $\tilde x$
in $\tilde X$, with used graph $\tilde U$ ($\le j$ vertices, within distance
$j-1$ of $\tilde x$).  If two vertices of $\tilde U$ had the same image, a
path between them in $\tilde U$ of length at most $j-1<d$ would project to a
closed walk of length less than $d$ that does not lift to a closed walk.  So
$\phi$ is injective on $\tilde U$, the image polymers
$(\phi(\tilde S_i),\phi(\tilde F_i))$ are polymers of $X$ (edges of
$\tilde X[\tilde S_i]$ map to edges of $X[\phi(\tilde S_i)]$), they form a
cluster $\phi(\tilde\Gamma)$ with the same incompatibility graph, size,
multiplicity at $x$ and weight, and its used graph $\phi(\tilde U)$ is
isomorphic to $\tilde U$, so all its closed walks lift to closed walks.
Conversely a cluster $\Gamma$ of size $j$ through $x$ whose used graph has
this property lifts uniquely to a cluster through $\tilde x$, and the two
operations are inverse.  Therefore $\ell_j(X,x)-\ell_j(\tilde X,\tilde x)$
is the contribution of the clusters $\Gamma$ through $x$ of size $j$ whose
used graph $U$ contains a cycle that does not lift to a closed walk.  Such a
cycle has length at most $\abs{V(U)}\le j$ and, by hypothesis, at least $d$.
Hence $j=d$ and $\abs{V(U)}=d=\sum_i\abs{S_i}$, so the $S_i$ are disjoint;
since the incompatibility graph is connected, $\Gamma$ is a single polymer
$(S,F)$ with $\abs S=d$, and $F$ contains a Hamiltonian cycle $C$ of $S$ that
does not lift to a closed walk.  An edge of $F$ outside $C$ would be a chord
splitting $C$ into two shorter cycles, both lifting to closed walks, and then
$C$ would lift to a closed walk (normality).  So $F=E(C)$, and the
contribution of this polymer to $\ell_d(X,x)$ is
$\frac1dw^{2d}\varepsilon^d=\frac1dw^d(1-w)^d$.
\end{proof}

\subsection{Small vertex sets}
\label{app:tri-small}

Let $X$ be a cover of $G$.  Two distinct vertices of $G$ have at most two
common neighbours and $G$ has no closed walk of length three (a closed walk
of length $k\le4$ has displacement in $L_0$ of length at most $4<u$, hence
zero).  In $X$, two vertices over distinct base vertices have at most two
common neighbours, two vertices over the same base vertex have none, and $X$
has no triangles.  A cycle of length four in $X$ projects to a closed walk
of length four with zero displacement and without backtracking, that is, to
the boundary of a face; so the $4$-cycles of $X$ are exactly the closed face
lifts.  Every lifted edge lies on exactly two face lifts, one on each side.
The \emph{domino} $D(e)$ of a lifted edge $e$ closed on both sides is the
union of these two closed face lifts; its six vertices lie over six distinct
base vertices ($u,v\ge5$).

\begin{lemma}[Small sets]\label{lem:tri-small}
Let $S$ be a set of $k$ vertices of a cover $X$ of $G$.  Then
$\abs{E(X[S])}\le0,1,2,4,5,7$ for $k=1,\dots,6$.  For $k=6$ equality holds if and
only if $S$ is the vertex set of a domino, and then $X[S]=D(e)$ for a unique
$e$.
\end{lemma}

\begin{proof}
For $k\le4$ this is the absence of triangles (Mantel's bound
$\lfloor k^2/4\rfloor$).  For $k=5$ Mantel gives $6$, with equality only for
$K_{2,3}$, which has two vertices with three common neighbours; so at most
$5$.  Let $k=6$ and suppose $X[S]$ has at least $7$ edges.  If a vertex has
degree $4$ in $X[S]$, its four neighbours are pairwise non-adjacent and the
sixth vertex is adjacent to at most two of them, so there are at most $6$
edges; hence all degrees are at most $3$.  Let $\Gamma\subseteq X[S]$ have
exactly $7$ edges.  A vertex of $\Gamma$-degree at most one would leave at
least $6$ edges on five vertices; so $\Gamma$ has two vertices $p,q$ of degree
$3$ and four of degree $2$.  It is connected (each component with minimum
degree two has at least four vertices), so it is a subdivision of a theta
graph or of a dumbbell; a dumbbell needs two disjoint cycles, hence at least
eight vertices.  So $\Gamma$ consists of three internally disjoint $p$--$q$
paths of lengths $l_1\le l_2\le l_3$ with $l_1+l_2+l_3=7$, at most one of
length one, and all sums $l_i+l_{i'}\ge4$.  This leaves $(1,3,3)$ and
$(2,2,3)$.  In the second case the two short paths form a $4$-cycle, i.e.\ a
face lift, with $p,q$ at opposite corners, and with the third path they form
a closed walk of length $5$; its displacement lies in $L_0$, is nonzero
because the length is odd, so it has length $5$ and all five steps point in
the same direction, which is impossible because the two steps along the face
lift turn.  In the first case $pq$ is an edge and the two other paths
complete it to two $4$-cycles, i.e.\ to the two face lifts on the two sides of
$pq$, both closed: $\Gamma=D(pq)$.  An eighth edge of $X[S]$ would join two
vertices of the domino at distance two (a triangle) or two opposite corners,
whose projections differ by $(\pm2,\pm1)$ or $(\pm1,\pm2)$ and are not
adjacent in $G$.  So $X[S]=D(pq)$, and $pq$ is recovered as the edge joining
the two vertices of degree three.  Conversely, every domino has these
properties.
\end{proof}

For a vertex $x$ let $q_x$ be the number of closed face lifts through $x$
and $\delta_x$ one sixth of the number of dominoes containing $x$.  In a
finite cover with $B$ closed face lifts and $I$ one-sided edges,
$\sum_xq_x=4B$, and since every closed face lift has four edges,
\begin{equation}\label{eq:tri-domino-count}
 \sum_x\delta_x=\#\{\text{edges closed on both sides}\}=2B-I/2 .
\end{equation}
In every $X_\Lambda$ all faces close, and by transitivity $\delta_x=2$.

\begin{lemma}[The first coefficients]\label{lem:tri-first}
For every cover $X$ of $G$ and every vertex $x$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\ell_j(X,x)=\ell_j(\mathcal T)$ for $j\le3$, and
$\ell_4(X,x)=\ell_4(\mathcal T)+\frac{q_x}{4}w^4(1-w)^4$;
\item every term of $\ell_5(X,x)$ has degree at least $5$ in $w$;
\item every term of $\ell_6(X,x)-\delta_xw^5$ has degree at least $6$.
\end{enumerate}
In particular, for a finite cover with $M$ sheets,
$l_4(H)=\ell_4(\mathcal T)+w^4(1-w)^4B/(TM)$.
\end{lemma}

\begin{proof}
(a) Apply Lemma~\ref{lem:tri-unfold} to the universal covering with $d=4$:
a closed walk of length at most $3$ in a graph without cycles of length at
most $3$ reduces to the trivial walk and lifts to a closed walk, and no
$4$-cycle lifts to a closed walk in the tree.

(b), (c) Let $m(k)$ be the least value of $2k-\abs{E(X[S])}$ over
$k$-sets; by Lemma~\ref{lem:tri-small}, $m(1),\dots,m(6)=2,3,4,4,5,5$.  A cluster of
size $j$ has lowest degree at least $\sum_im(\abs{S_i})$ by
Lemma~\ref{lem:tri-shares}(a).  For $j=5$ this is at least $5$.  For $j=6$ a
cluster with at least two polymers has lowest degree at least
$\min\{m(5)+m(1),m(4)+m(2),m(3)+m(3),\dots\}=7$, a single polymer has lowest
degree $12-\abs F\ge5$, and equality forces $\abs F=7$, i.e.\ $S$ a domino and
$F=E(X[S])$; its term is $w^5(1-w)^7$, with share $1/6$ at each vertex.
\end{proof}

\subsection{Flat quotients}
\label{app:tri-flat}

For $\Lambda\le L_0$ put $S(\Lambda)=\ell_6(X_\Lambda)+\sqrt w\,\ell_5(X_\Lambda)$.

\begin{lemma}[Flat quotients]\label{lem:tri-flat}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Lambda\le\Lambda'\le L_0$ and every vector of
$\Lambda'\setminus\Lambda$ has length at least $d$, then
$\ell_j(X_\Lambda)=\ell_j(X_{\Lambda'})$ for $j<d$ and
$\ell_d(X_{\Lambda'})-\ell_d(X_\Lambda)=\frac cd\,w^d(1-w)^d$, where $c\ge0$ is
the number of $d$-cycles through a vertex of $X_{\Lambda'}$ with
displacement in $\Lambda'\setminus\Lambda$.
\item For small $w$ and every $\Lambda$ of rank at most one,
$S(\Lambda)\le S(\langle(u,0)\rangle)$.
\item For small $w$:
$\ell_T(\mathcal C)\ge w^u/u-Cw^{u+1}$; $\ell_T(X_\Lambda)\le Cw^{u+1}$ for
every $\Lambda$ of rank at most one that is not a best cylinder;
$\abs{\ell_T(G)-1/T}\le Cw$.
\item If $X$ is a finite cover of $G$ all of whose connected components have
more than $T$ vertices, then $\abs{\ell_T(X,x)}\le Cw$ for all $x$; the same
holds for $\mathcal T$ and every $X_\Lambda$ of rank at most one.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A closed walk of length less than $d$ in $X_{\Lambda'}$ has displacement
in $\Lambda'$ of length less than $d$, hence in $\Lambda$, and lifts to a
closed walk in $X_\Lambda$.  Apply Lemma~\ref{lem:tri-unfold}.

(b) By Lemma~\ref{lem:tri-first} and $\delta\equiv2$, $S(\Lambda)-S(\Lambda')$
has only terms of degree at least $5.5$ for any two $\Lambda,\Lambda'$.  If
$u\ge7$, every nonzero vector of $L_0$ has length at least $7$, and (a) with
$0\le\Lambda$ gives $S(\Lambda)=S(0)$ for all $\Lambda$.  If $u=6$, the
vectors of length $6$ in $L_0$ are $\pm(6,0)$ and, if $v=6$, $\pm(0,6)$; a
subgroup of rank at most one containing one of them is a best cylinder, and
(a) gives $S(\Lambda)=S(0)$ for the others and $S(\text{best})-S(0)=
\frac c6w^6(1-w)^6\ge0$.  If $u=5$ and $\Lambda$ is not a best cylinder,
$\Lambda$ contains no vector of length $5$, so by (a)
$\ell_5(X_\Lambda)=\ell_5(X_0)$ and
$\ell_6(X_\Lambda)-\ell_6(X_0)=\frac c6w^6(1-w)^6\le Cw^6$.  For the best
cylinder, (a) with $d=5$ gives $\ell_5(\mathcal C)-\ell_5(X_0)=\frac c5
w^5(1-w)^5$ with $c\ge1$ (the row through the vertex), while
$\ell_6(\mathcal C)-\ell_6(X_0)\ge-Cw^6$ by the first remark.  Hence
$S(\mathcal C)-S(\Lambda)\ge\frac15w^{11/2}(1-w)^5-2Cw^6>0$ for small $w$.
The constants are uniform in $\Lambda$ because only finitely many ball types
occur.

(c) Let $\Lambda$ have rank at most one and consider a cluster of size $T$
in $X_\Lambda$.  Call a finite connected set $S$ \emph{winding} if $X[S]$
contains a closed walk whose displacement is a nonzero element of $\Lambda$.

\emph{Non-winding sets.}  Then $S$ lifts isomorphically to a set
$\tilde S\subset\Z^2$ (Section~\ref{app:tri-unfold}), and
$\abs{\partial S}=4\abs S-2\abs{E(X[S])}=\abs{\partial\tilde S}$.  If $\tilde S$
meets $a$ rows and $b$ columns of $\Z^2$, each contributes at least two
boundary edges, so $\abs{\partial S}\ge2(a+b)\ge4\sqrt{ab}\ge4\sqrt{\abs S}$.

\emph{Winding sets.}  Let $\Lambda=\langle(p,q)\rangle$ and let $X[S]$
contain a closed walk with displacement $k(p,q)\ne0$.  Let $\tilde S$ be the
connected component of the preimage of $S$ in $\Z^2$ containing a lift of
the walk; it is invariant under translation by $k(p,q)$.  If $q\ne0$, it
meets every horizontal line of $\Z^2$; the images of the horizontal lines
are $\abs q$ distinct rows of $X_\Lambda$, each an infinite path, and $S$
meets each of them in a finite nonempty set, which has at least two
boundary edges along the row.  Likewise, if $p\ne0$, $S$ has at least two
vertical boundary edges in each of the $\abs p$ columns.  Hence
$\abs{\partial S}\ge2(\abs p+\abs q)$; and if $q=0$ (so $p\ne0$), equality
forces no horizontal boundary edge and exactly two vertical boundary edges
in each column.

\emph{Degrees.}  By Lemma~\ref{lem:tri-shares}(a) the cluster has lowest
degree at least $\sum_i\abs{\partial S_i}/2$, and every $S_i$ has
$\abs{\partial S_i}/2\ge2$.  If no $S_i$ is winding, this is at least
$\sum_i2\sqrt{\abs{S_i}}\ge2\sqrt T\ge2u$.  Otherwise it is at least
$\abs p+\abs q+2(n-1)$.  Since $(p,q)\in L_0\setminus\{0\}$, $\abs p+\abs q\ge
u$, with equality only for $\pm(u,0)$ and, if $u=v$, $\pm(0,u)$, i.e.\ for
best cylinders.  So for $\Lambda$ not a best cylinder every cluster has
lowest degree at least $u+1$, which gives the second claim.  For
$\mathcal C$ ($p=u,q=0$) degree $u$ requires a single winding polymer
$(S,E(X[S]))$ with $\abs S=T$ and $\abs{\partial S}=2u$; by the equality case
every row (a $u$-cycle) is either contained in $S$ or disjoint from it, and
every column meets $S$ in an interval, so $S$ is a band of $T/u=v$
consecutive rows.  Its term is $w^u(1-w)^{2T-u}$ with share $1/T$, and
$v$ bands contain a given vertex; so the coefficient of $w^u$ in
$\ell_T(\mathcal C)$ is $v/T=1/u$.  Finally, a polymer with
$2\abs S-\abs F=0$ has $\abs{E(X[S])}=2\abs S$, so $S$ is a union of
connected components of $X$.  In $G$ the only cluster of size $T$ and
degree $0$ is the single polymer $(V(G),E(G))$, with term $(1-w)^{2T}$ and
share $1/T$; this gives the third claim.

(d) Under the hypothesis no cluster of size $T$ has a polymer of degree
zero, so every term has degree at least one; the coefficients are bounded
by finiteness of ball types.
\end{proof}

\subsection{Local structure of a cover}
\label{app:tri-local}

Let $H$ be a finite cover of $G$ with permutations $P,Q$.  For $x\in V(H)$
put $\xi_x=1$ if the north-east face lift at $x$ closes, i.e.\
$PQx=QPx$.  Each vertex is a corner of four face lifts, and consecutive
corners share one of its four edges.  As in Input~\ref{input:B} let $I$ be
the number of one-sided edges, $F$ the number of flat components (all face
lifts closed), and $K_L$ the least number of free edges (closed on neither
side) meeting every cycle of length at most $L$ that uses a free edge.

\begin{lemma}[Local commuting lemma]\label{lem:tri-commuting}
Let $N\ge1$ and let $\omega\in V(H)$ be such that $\xi_y=1$ for every $y$ at
distance at most $30N$ from $\omega$.  Every word of length at most $20N$ in
$P^{\pm1},Q^{\pm1}$ moves $\omega$ to $F(v)=P^{v_1}Q^{v_2}\omega$, where $v$
is the vector of exponent sums.  Moreover either
\textup{(i)} the component of $\omega$ has at most $(8N+1)^2$ vertices, all
within distance $4N$ of $\omega$; or \textup{(ii)} there is a subgroup
$\Lambda\le L_0$ of rank at most one such that for $\abs v,\abs{v'}\le N/2$,
$F(v)=F(v')$ if and only if $v-v'\in\Lambda$.
\end{lemma}

\begin{proof}
If $\xi$ equals $1$ at all points within distance two of $y$, then all four
relations $P^{\pm1}Q^{\pm1}y=Q^{\pm1}P^{\pm1}y$ hold at $y$: for instance
$PQy'=QPy'$ at $y'=P^{-1}y$ gives $QP^{-1}y=P^{-1}Qy$, and at
$y''=Q^{-1}P^{-1}y$ it gives $P^{-1}Q^{-1}y=Q^{-1}P^{-1}y$.  Along a word of
length $k\le20N$ all intermediate points are within distance $k$ of
$\omega$; cancelling adjacent inverse letters and swapping adjacent letters
$P^{\pm1}Q^{\pm1}$ do not change the endpoint, do not lengthen the word, and
use only relations at points within distance $20N+2\le30N$.  These moves
bring the word to $P^{v_1}Q^{v_2}$.  In particular, if $F(\lambda)=\omega$
with $\abs\lambda\le2N$, then $F(v+\lambda)=F(v)$ for $\abs v\le15N$.  Also
$F(\lambda)=\omega$ implies $\lambda\in L_0$, since the walk returns to the
same base vertex.

Let $R_0=\{\lambda:\abs\lambda\le2N,\ F(\lambda)=\omega\}$.  Suppose $R_0$
contains two independent vectors $\lambda,\lambda'$, and let $\Pi$ be the set
of integer points of the half-open parallelogram they span ($\abs v\le4N$ on
$\Pi$).  For $v\in\Pi$ and a unit vector $e$, write $v+e=v'+\alpha\lambda+
\beta\lambda'$ with $v'\in\Pi$ and integers $\alpha,\beta$. To perform these
subtractions even when the parallelogram is thin, follow
$z(t)=v+e-t(\alpha\lambda+\beta\lambda')$, $0\le t\le1$. Track the
integer point obtained by replacing $t\alpha,t\beta$ by their truncations
towards zero. Take simultaneous jumps one at a time. Each point is
within $\abs\lambda+\abs{\lambda'}\le4N$ of the segment, hence within
$9N$ of zero. Each jump is a signed period and preserves $F$.  So $F(v+e)=F(v')\in F(\Pi)$ for each signed unit vector $e$. Thus the set
$F(\Pi)$ is invariant under $P^{\pm1},Q^{\pm1}$, and it is the component of
$\omega$: case (i).  Otherwise $R_0$ lies on a line $\Z p_0$, $p_0$
primitive.  If $R_0=\{0\}$ take $\Lambda=0$.  Otherwise fix
$a_0p_0\in R_0$, $a_0\ne0$; if $ap_0,a'p_0\in R_0$ then
$F((a+a')p_0)=\omega$, and adding or subtracting $a_0p_0$ while the length
exceeds $2N$ (intermediate lengths stay below $4N$) gives an element of
$R_0$ congruent to $a+a'$ modulo $a_0$; and $ap_0\in R_0$ implies
$(a\pm a_0)p_0\in R_0$ as long as the length is at most $2N$.  The window
$\{a:\abs{ap_0}\le2N\}$ is an interval containing a full residue system
modulo $a_0$, so $\{a:ap_0\in R_0\}$ is the intersection of the window with
a subgroup $g\Z$, $g\mid a_0$.  With $\Lambda=\Z gp_0\le L_0$ this means
$R_0=\{\lambda\in\Lambda:\abs\lambda\le2N\}$.  For $\abs v,\abs{v'}\le N/2$,
$F(v)=F(v')$ if and only if $F(v-v')=\omega$ (read the word of $-v'$ after
that of $v$, or that of $v'$ after that of $v-v'$), i.e.\ iff $v-v'\in
R_0\subseteq\Lambda$; this is (ii).
\end{proof}

\begin{lemma}[Local structure]\label{lem:tri-local}
For every $R\ge1$ there is $C_R$ such that for every finite cover $H$ and
every $L\ge2R+1$, all but at most $C_R(I+F+K_L)$ vertices $x$ satisfy
either $\xi_x=0$ and $B_R(x)$ is a tree, or $\xi_x=1$ and $(B_R(x),x)$ is
isomorphic, with the projections to $G$, to the ball of radius $R$ about $0$
in $X_\Lambda$ for some $\Lambda\le L_0$ of rank at most one, using
the projection $[v]\mapsto\pi(x)+v$ modulo $L_0$.
\end{lemma}

\begin{proof}
\emph{Corners.}  If the four corners of a vertex do not all have the same
status, one of its edges is one-sided.  If $y,y'$ are adjacent, the two
face lifts through $yy'$ are corners of both.  Hence, along a path all of
whose vertices have corners of a single status, that status is constant;
so if $B_\rho(x)$ contains a vertex with a closed corner and a vertex with
an unclosed corner, a one-sided edge has an endpoint within distance $\rho$
of $x$.  At most $C^\rho I$ vertices are within distance $\rho$ of a
one-sided edge.

\emph{$\xi_x=0$.}  Suppose no vertex of $B_{R+1}(x)$ has a closed corner
and $B_R(x)$ is not a tree.  A breadth-first tree from $x$ and an edge
outside it give a cycle of length at most $2R+1\le L$ in $B_R(x)$; its edges
have no closed side (their endpoints have no closed corner), so it uses a
free edge and meets the minimal cutting set of $K_L$ free edges.  So $x$ is
within distance $3R+1$ of a cutting edge: at most $C^RK_L$ such $x$.

\emph{$\xi_x=1$.}  Let $N=2R+2$.  If some vertex within distance $30N+1$ of
$x$ has an unclosed corner, $x$ is counted above.  Otherwise
Lemma~\ref{lem:tri-commuting} applies at $x$.  In case (i) the component of
$x$ lies within distance $4N$ and is flat, with at most $(8N+1)^2$ vertices:
at most $(8N+1)^2F$ such $x$.  In case (ii) the vertices of $B_R(x)$ are the
$F(v)$, $\abs v\le R$, the vertex $F(v)$ lies over $\pi(x)+v$, and
$F(v),F(v')$ are adjacent iff $F(v')=F(v\pm e)$ for a unit vector $e$, i.e.\
iff $v'-v\mp e\in\Lambda$ (here $\abs{v\pm e}\le R+1\le N/2$).  The same
description holds in $X_\Lambda$, which gives the isomorphism.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:Ystar}}
\label{app:tri-proof-Ystar}

Let $H$ be a finite $M$-sheeted cover with $s$ one-sheet components and
let $H'$ be the union of the other components, with $m=M-s$ sheets; all
statistics $I,F,K_L,V$ refer to $H'$, and $L\ge2T+1$.  For a vertex $x$ of a
cover write $A(x)=\ell_T(x)+Kw^{-4}S(x)$ with
$S(x)=\ell_6(x)+\sqrt w\,\ell_5(x)$, and $A(X)$ for transitive $X$.

\emph{Affine reduction.}  $G$ is vertex-transitive, so the vertices of a
one-sheet component have $A(x)=A(G)$.  By Lemma~\ref{lem:tri-first} the
moment $l_4$ of $\nu_H$ gives $x(\nu_H)=B/(TM)$, and $B=Ts+B'$ where $B'$ is
the number of vertices of $H'$ with $\xi_x=1$.  Hence, with
$\mathrm m(x)=\mathcal T$ if $\xi_x=0$ and $\mathrm m(x)=\mathcal C$ if
$\xi_x=1$,
\[
 TM[A]_{\nu_H}=Ts\big(A(G)-A(\mathcal C)\big)+\Delta,\qquad
 \Delta=\sum_{x\in V(H')}\big(A(x)-A(\mathrm m(x))\big),
\]
and since $[A]_{\nu_G}=A(G)-A(\mathcal C)$,
\begin{equation}\label{eq:tri-affine}
 MY_*(\nu_H)=s+\frac{\Delta}{T[A]_{\nu_G}} .
\end{equation}

\emph{The denominator.}  By Lemma~\ref{lem:tri-flat}(c),(d),
$T(\ell_T(G)-\ell_T(\mathcal C))=1+O(w)$, and by Lemma~\ref{lem:tri-first}
and $\delta\equiv2$ on flat quotients, $S(G)-S(\mathcal C)=O(w^{11/2})$.  So
$T[A]_{\nu_G}=1+O(w)+O(Kw^{3/2})\in[\frac12,2]$ once $w$ is small for the
chosen $K$.

\emph{Good and exceptional vertices.}  Apply Lemma~\ref{lem:tri-local} to
$H'$ with $R=T$.  A vertex is \emph{good} if it satisfies the conclusion
there; at most $C_T(I+F+K_L)$ vertices are exceptional.  Since $\ell_j$ for
$j\le T$ depends on $B_{T-1}$ (Lemma~\ref{lem:tri-shares}(a)), a good vertex
with $\xi_x=0$ has $\ell_j(x)=\ell_j(\mathcal T)$ and $\delta_x=0$, and a good
vertex with $\xi_x=1$ has $\ell_j(x)=\ell_j(X_\Lambda)$ and $\delta_x=2$ for
some $\Lambda$ of rank at most one.  Let $V$ be the number of good vertices
with $\xi_x=1$ whose ball $B_T(x)$ is not isomorphic to that of a best
cylinder.

\emph{The coefficient $S$.}  Write $S(x)=\delta_xw^5+\varrho(x)$; by
Lemma~\ref{lem:tri-first} every term of $\varrho$ has degree at least $11/2$,
so $\abs{\varrho(x)-\varrho(\mathrm m(x))}\le C_1w^{11/2}$.  By
\eqref{eq:tri-domino-count} applied to $H'$,
$\sum_{x\in H'}(\delta_x-\delta_{\mathrm m(x)})w^5=(2B'-I/2-2B')w^5=-w^5I/2$.
At good vertices $\varrho(x)-\varrho(\mathrm m(x))$ is $0$ or
$S(\Lambda)-S(\mathcal C)\le0$ (Lemma~\ref{lem:tri-flat}(b)).  Hence
\[
 \Delta_S:=\sum_{x\in H'}\big(S(x)-S(\mathrm m(x))\big)\le-\tfrac12w^5I
 +C_1C_Tw^{11/2}(I+F+K_L).
\]

\emph{The coefficient $\ell_T$.}  Every component of $H'$ has at least $2T$
vertices, so Lemma~\ref{lem:tri-flat}(d) gives
$\abs{\ell_T(x)-\ell_T(\mathrm m(x))}\le2C_2w$ at exceptional vertices.  At
good vertices the difference is $0$, except at the $V$ vertices, where
$\ell_T(X_\Lambda)-\ell_T(\mathcal C)\le2Cw^{u+1}-w^u/u\le-w^u/(2u)$ by
Lemma~\ref{lem:tri-flat}(c).  Hence
\[
 \Delta_T:=\sum_{x\in H'}\big(\ell_T(x)-\ell_T(\mathrm m(x))\big)\le
 -\frac{w^u}{2u}V+C_0w(I+F+K_L),\qquad C_0=2C_2C_T .
\]

\emph{Conclusion.}  Fix $K=2C_0+2$, which depends only on $G$, and then $w$
so small that $KC_1C_Tw^{1/2}\le\frac12$ and the denominator bound holds.
Then $\Delta=\Delta_T+Kw^{-4}\Delta_S\le-\frac{w^u}{2u}V-\frac w2I+
(C_0+1)w(F+K_L)$, because the coefficient of $wI$ is at most
$C_0-(C_0+1)+\frac12$.  Dividing by $T[A]_{\nu_G}\in[\frac12,2]$ in
\eqref{eq:tri-affine} and using $w/2\ge w^u/(2u)$ gives
\[
 MY_*(\nu_H)\le s-\frac{w^u}{4u}(I+V)+2(C_0+1)w(F+K_L),
\]
which is \eqref{eq:Ystar} with $\eta_w=w^u/(4u)$ and $C_G=2(C_0+1)$,
since $F+K_L\le N'$.  If $s=M$, then $H'$ is empty, $\Delta=0$ and
$Y_*(\nu_H)=1$.  The values of $x(\cdot),Y_*$ at
$\nu_{\mathcal T},\nu_{\mathcal C},\nu_G$ follow from
Lemma~\ref{lem:tri-first}(a) ($q\equiv0$ on the tree, $q\equiv4$ on flat
quotients) and the definitions. \qed

\subsection{Proof of Theorem~\ref{thm:triangle}}
\label{app:tri-proof-count}

Put $h(d)=d+(1-d)\log(1-d)$ and $k(y)=y-y\log y$, so that the second term in
Theorem~\ref{thm:triangle} is $M\,\mathsf H(x,y)$ with
$\mathsf H(x,y)=Th(x)+k(y)$.

\emph{Reduction of the events.}  Since
$\abs{\int\zeta^{-j}d(\nu-\mu)}\le j\alpha^{-j}d_\alpha(\nu,\mu)$,
$\abs{l_j(\nu)-l_j(\mu)}\le\alpha^{-T}d_\alpha(\nu,\mu)$ for $j\le T$.  So
each of the three events is contained in the event $A'_M$ that
$l_4,l_5,l_6,l_T$ at the measuring coupling are within
$w'_M=\alpha^{-T}w_M$ of those of $\mu_{x,y}$, and $w'_M=o(1/\log M)$.  The
lower bound will be proved for the smallest event (all couplings), with
$d_\alpha\le\alpha^Tw_M$, which implies all three.

\emph{Upper bound.}  The functionals $x(\cdot)$ and $Y_*$ are affine in
$(l_4,l_5,l_6,l_T)$ with coefficients depending on $w$; they take the values
$x$ and $y$ at $\mu_{x,y}$.  So on $A'_M$
\[
 \abs{B/(TM)-x}\le C_ww'_M,\qquad My\le MY_*(\nu_H)+C_wMw'_M .
\]
Fix $\alpha_1\le\alpha_0$ in Input~\ref{input:B} and $m_0$ such that
$L_m=\lfloor\alpha_1\log m\rfloor\ge2T+1$ and the bound of
Input~\ref{input:B} holds on $m$ sheets for all $m\ge m_0$.  Decompose
according to the number $s$ of one-sheet components and the statistics
$\tau=(\mathbf b',I,F,D_P,D_Q,K)$ of the remainder $H'$ on $m=M-s$ sheets,
computed with $L=L_m$ (with $L=2T+1$ and $\tau$ ignored if $m<m_0$).  There
are at most $(CM)^{T+6}$ such tables.  Choosing the set of $s$ sheets that
are common fixed points of the $T+1$ aligned permutations (probability
$(m!/M!)^{T+1}$ for a given set), the restrictions to the other sheets are
independent and uniform, so for $m\ge m_0$, by Input~\ref{input:B} on $m$
sheets,
\[
 \P_0(s,\tau)\le\binom Ms\Big(\frac{m!}{M!}\Big)^{T+1}R_m(\mathbf b')\,
 m^{-N'/8}e^{C[E_m(I+N')+\sqrt m\log(m+1)]},
\]
where $\mathbf b=\mathbf b'+s$ are the closed counts of $H$, and we dropped
the requirement that $H'$ has no further one-sheet component.  The prefactor
equals $R_M(\mathbf b)/s!$ because $R_m(\mathbf b')=\prod_f(M-b_f)!/(m!)^T$.
For $1\le m<m_0$ bound the residual probability by $1\le(m_0!)^TR_m(\mathbf
b')$; for $m=0$ the prefactor is $(M!)^{-T-1}=R_M(\mathbf b)/M!$.  Since
$E_m\le E_M$ and $N'\le(1+u+v+2T)m\le100Tm$, in all cases
\[
 \log\P_0(s,\tau)\le\log R_M(\mathbf b)-\log s!-\tfrac18N'\log M
 +\tfrac18N'\log\tfrac Mm+C\big[E_M(I+N')+\sqrt M\log(M+1)\big]+C,
\]
with $N':=0$ when $m<m_0$ and $N'\log(M/m):=0$ for $m=0$.  By Stirling's formula
$\log R_M(\mathbf b)=-B\log M+M\sum_fh(b_f/M)+O(\log M)$ and
$-\log s!=-s\log M+Mk(s/M)+O(\log M)$.  On $A'_M\cap\{s,\tau\}$
Proposition~\ref{prop:Ystar} gives $s\ge My+\eta_wI-C_GwN'-C_wMw'_M-C$, and
since $C_G$ does not depend on $w$, we may shrink $w_0$ in
Proposition~\ref{prop:Ystar} so that $C_Gw\le1/16$ for all $w\le w_0$.  Therefore
\[
 B+s+\tfrac18N'\ge(Tx+y)M+\eta_wI+\tfrac1{16}N'-C_wMw'_M-C,
\]
and, since $Mw'_M\log M=o(M)$ and $h,k\le1$,
\begin{multline}\label{eq:tri-table}
 \log\P_0(A'_M\cap\{s,\tau\})\le-(Tx+y)M\log M-\Big(\eta_wI+\frac{N'}{16}\Big)
 \log M\\
 +M\Big[\sum_fh\Big(\frac{b_f}M\Big)+k\Big(\frac sM\Big)\Big]
 +\frac{N'}8\log\frac Mm+CE_M(I+N')+o(M).
\end{multline}
The last two error terms are at most $CM$ in all cases ($m\log(M/m)\le M$).
Let $\delta_M=(\log M)^{-1/2}$.  Tables with $\eta_wI+N'/16\ge\delta_MM$, or
with $s\ge(y+\delta_M)M$ (then $B+s\ge(Tx+y+\delta_M)M-o(M)$), contribute at
most $\exp\{-(Tx+y)M\log M-\delta_MM\log M+CM\}$ each, which is negligible
against the lower bound below because $\delta_M\log M\to\infty$.  On the
remaining tables $I+N'=o(M)$, so $E_M(I+N')=o(M)$, and
$N'\log(M/m)=o(M)$ (if $m\ge\theta M$ it is at most $N'\log(1/\theta)$,
otherwise at most $C\theta M\log(1/\theta)$; let $\theta\to0$).  Moreover
$My-o(M)\le s\le(y+\delta_M)M$ by Proposition~\ref{prop:Ystar}, so
$k(s/M)=k(y)+o(1)$.  If two faces share an edge of $G$, their closed counts
differ by at most the number of one-sided lifts of that edge, so
$\abs{b_f/M-B/(TM)}\le TI/M=o(1)$ and $\sum_fh(b_f/M)=Th(x)+o(1)$ by uniform
continuity.  Summing \eqref{eq:tri-table} over the polynomially many tables
gives $\log\P_0(A'_M)\le-(Tx+y)M\log M+M\mathsf H(x,y)+o(M)$.

\emph{Lower bound.}  Let $s=\lfloor yM\rfloor$, $m_c=\lfloor xM\rfloor-s$ and
$n'=M-\lfloor xM\rfloor$; each of them is either $0$ for all $M$ or tends to
infinity.  Consider aligned tuples for which a partition
$[M]=S\sqcup C\sqcup R$ with these sizes is preserved by all $T+1$
permutations, all permutations are the identity on $S$, the restriction to
$C$ is a copy of $C_u\square C_{m_cv}$, and the restriction to $R$ is
connected and has at most $(n')^{1/2}$ vertices whose ball of radius
$K'=\lfloor c\log n'\rfloor$ is not a tree (parts of size zero are omitted).
The probability that a given partition is preserved is
$(s!\,m_c!\,n'!/M!)^{T+1}$, after which the restrictions are independent and
uniform.  The identity on $S$ has probability $(s!)^{-T-1}$.  A connected
cover with $m_c$ sheets has at most $m_c$ automorphisms, so its type has
probability at least $(m_c!)^{-T}/m_c$.  For $R$: the expected number of
cycles of length $j\le n'/2$ in a uniform $n'$-sheeted cover is at most
$8T3^j$. Indeed simplicity is invariant under sheet relabelling, so for
this estimate use independent uniform permutations on \emph{all} edges
before alignment. Each of the at most $4T3^j$ cyclically non-backtracking
closed walks of $G$
lifts, from each of the $n'$ starting sheets, to a simple cycle with
probability at most $1/(n'-j)\le2/n'$. Stop if the first $j-1$ steps
repeat a vertex. Otherwise the last departure uses an unexposed half-edge
(the arrival edge cannot be reversed), and at most one of the remaining
outputs closes the walk. A non-tree $K'$-ball contains a cycle of length
at most $2K'+1$, by adding an edge to a breadth-first tree. Each such
cycle of length $j$ accounts for at most $Cj3^{K'}$ roots, so the expected
number of bad roots is at most $C_1^{K'}\le(n')^{1/4}$ for small $c$.
Returning to the aligned model, since a
disconnected cover has a set of $1\le j\le n'/2$ sheets invariant under
all $T+1$ aligned permutations, it has probability at most
$\sum_{1\le j\le n'/2}\binom{n'}j^{-T}=O(1/n')$; with Markov's inequality
the required properties of $R$ hold with probability $1-o(1)$.  A tuple of the event determines its partition up to
exchanging $C$ and $R$, so summing over the $M!/(s!m_c!n'!)$ partitions,
\[
 \P_0\ge\tfrac12\,c\,\frac{(n'!)^T}{(M!)^T\,s!\,\max(1,m_c)} ,
\]
and Stirling's formula gives $\log\P_0\ge-(Tx+y)M\log M+M\mathsf H(x,y)-
O(\log M)$.  On this event, for every uniform $J''>0$,
$\nu_H=\frac sM\nu_G+\frac{m_c}M\nu_{C_u\square C_{m_cv}}+\frac{n'}M\nu_R$.
The cylinder $C_u\square C_{m_cv}=X_{\langle(u,0),(0,m_cv)\rangle}$ has
$\ell_j=\ell_j(\mathcal C)$ for $j<m_cv$ by Lemma~\ref{lem:tri-flat}(a), so
its distance from $\nu_{\mathcal C}$ is at most
$2\sum_{j\ge m_cv}\alpha^j/j\le C\alpha^{m_cv}$.  For $R$, by
Lemma~\ref{lem:tri-shares}(c) and \eqref{eq:log-coefficients}, the moments
of order $j\le K'$ differ from those of $\nu_{\mathcal T}$ by at most
$2(n')^{-1/2}$, so $d_\alpha(\nu_R,\nu_{\mathcal T})\le C((n')^{-1/2}+
\alpha^{K'})$.  The weights differ from $(1-x,x-y,y)$ by $O(1/M)$.  Hence
$d_\alpha(\nu_H(J''),\mu_{x,y}(J''))\le CM^{-\beta}$ uniformly in $J''$,
with $\beta=\min(\frac12,c\log(1/\alpha))$, and the event holds for
$\kappa<\beta$ and large $M$. \qed

\subsection{Proof of Theorem~\ref{thm:selection}}
\label{app:tri-proof-selection}

\begin{lemma}[A zero-free arc at high temperature]\label{lem:tri-gap}
There is $J_1(G)>0$ such that for $0<J\le J_1$ and every finite cover $H$ of
$G$ with uniform coupling $J$, $P_H(z)\ne0$ whenever $\abs{z-1}\le\frac12$.
Consequently $\nu_H(J)$, and every weak limit of such measures, is
supported in $\T_*=\{\zeta\in\T:\abs{\zeta-1}\ge\frac12\}$.
\end{lemma}

\begin{proof}
Put $a=e^{-2J}$ and $\lambda=\tanh J=(1-a)/(1+a)$, so that
$a^{\mathbf 1[\sigma_x\ne\sigma_y]}=\frac{1+a}2(1+\lambda\sigma_x\sigma_y)$
for $\sigma_x,\sigma_y=\pm1$.  Summing over spins with plus spins weighted by
$z$,
\[
 P_H(z)=\Big(\frac{1+a}2\Big)^{\abs{E(H)}}(1+z)^{\abs{V(H)}}
 \sum_{E'\subseteq E(H)}\lambda^{\abs{E'}}\prod_xm_{\deg_{E'}x}(z),\qquad
 m_k(z)=\frac{z+(-1)^k}{1+z}.
\]
For $\abs{z-1}\le\frac12$, $\abs{1+z}\ge\frac32$, $m_k=1$ for even $k$ and
$\abs{m_k}\le\frac13$ for odd $k$.  The sum is a polymer gas whose
polymers are the connected edge sets $\gamma$, compatible when
vertex-disjoint, with weights of modulus at most $\lambda^{\abs\gamma}$.  A
connected set of $k$ edges containing a given vertex is traced by a closed
walk of length $2k$ from it, so there are at most $16^k$ of them, and a
polymer $\gamma$ has at most $2\abs\gamma$ vertices.  Hence
$\sum_{\gamma'\not\sim\gamma}\lambda^{\abs{\gamma'}}e^{\abs{\gamma'}}\le
2\abs\gamma\sum_{k\ge1}(16e\lambda)^k\le\abs\gamma$ for $\lambda\le1/(48e)$,
and the Koteck\'y--Preiss criterion \cite[\S2, Theorem]{koteckyPreiss1986cluster}
with $a(\gamma)=\abs\gamma$ and $d(\gamma)=0$ shows
that the sum does not vanish.  The other factors do not vanish either.
\end{proof}

For a real field $h$ let $k_h(\zeta)=\log\abs{e^{2h}-\zeta}$.  Since $P_H$
is monic with all zeros on $\T$ and $P_H(e^{2h})>0$,
\begin{equation}\label{eq:tri-pressure}
 \frac1M\log Z_H(J,h)=2TJ-Th+T\int k_h\,d\nu_H(J).
\end{equation}

\begin{lemma}[Pressure from the zero measure]\label{lem:tri-kernel}
Let $\mu,\nu$ be conjugation-invariant probability measures on $\T_*$,
$0<\alpha<1$ and $K\ge1$.  Then for every real $h$
\[
 \Big|\int k_h\,d(\nu-\mu)\Big|\le\frac{2\rho^{K+1}}{1-\rho}
 +(1+\log K)\,K\alpha^{-K}d_\alpha(\nu,\mu),\qquad\rho=\tfrac{\sqrt{15}}4 .
\]
\end{lemma}

\begin{proof}
For $h\le0$ put $r=e^{2h}\le1$, so $k_h(\zeta)=\log\abs{1-r\bar\zeta}$; for
$h>0$, $k_h=2h+\log\abs{1-e^{-2h}\zeta}$, and by conjugation invariance the
integral of the second term is that of $\log\abs{1-e^{-2h}\bar\zeta}$.  So
let $r\in(0,1]$.  Put $q=(1+r\bar\zeta)/2$; on $\T_*$,
$\cos\arg\zeta\le\frac78$ and $\abs{1+r\bar\zeta}^2\le2+\frac74$, so
$\abs q\le\rho$.  Then $\log\abs{1-r\bar\zeta}=\log2-\operatorname{Re}
\sum_{k\ge1}q^k/k$, and the tail beyond $K$ is at most
$\rho^{K+1}/(1-\rho)$ on $\T_*$.  The truncation
$\sum_{k\le K}q^k/k=\sum_{i=0}^Kc_i\bar\zeta^{\,i}$ has $\sum_i\abs{c_i}\le
\sum_{k\le K}1/k\le1+\log K$, and the constant term cancels against the
probability measures.  Finally
$\abs{\int\zeta^{-i}d(\nu-\mu)}\le i\alpha^{-i}d_\alpha(\nu,\mu)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:selection}]
\emph{(a)} For (S1) apply Theorem~\ref{thm:triangle}(iii) directly.
For (S2) use the four-coefficient event of
Theorem~\ref{thm:triangle}(i) for the upper bound. The construction
in the lower bound of that theorem gives $d_\alpha\le\alpha^T w_M$
simultaneously at all couplings, so it also satisfies both tests in (S2).

\emph{(b)} Let $J\le J_1$.  For $X\in\{\mathcal T,\mathcal C,G\}$ put
$\varpi(X)=2TJ-Th+T\int k_h\,d\nu_X(J)$.  Then $\varpi(G)=p_G$ by
\eqref{eq:tri-pressure}.  Locally tree-like covers $H_k$ have
$\nu_{H_k}(J)\to\nu_{\mathcal T}(J)$, all supported in $\T_*$ where $k_h$ is
continuous, and $M_k^{-1}\log Z_{H_k}\to p_B$ by
\cite[Lemma~2.5(b)]{watanabe2026partI}. Thus
$\varpi(\mathcal T)=p_B$.  Likewise the covers $C_u\square C_{mv}$ give
$\varpi(\mathcal C)=p_B+a$ by Input~\ref{input:C}(ii).  Hence $\varpi$
extended affinely gives $\varpi(\mu_{x,y})=p_B+ax+by=p_B+d$.  On $A_M$ the
distance $d_\alpha$ at the selection coupling $J$ is at most $w_M=M^{-\kappa}$, so
by \eqref{eq:tri-pressure} and Lemma~\ref{lem:tri-kernel} with
$K=\lfloor c\log M\rfloor$, $c\log(1/\alpha)\le\kappa/2$,
\[
 \sup_{A_M}\Big|\frac{U_H}M-d\Big|\le T\Big(C\rho^{c\log M}+
 C(\log M)^2M^{-\kappa/2}\Big)=:\epsilon_M=o(1/\log M).
\]

\emph{(c)} Let $F_M(q)=M^{-1}\log\E_0e^{qU_H}$.  By (b), for every real $q$,
\begin{equation}\label{eq:tri-tilt}
 \Big|\log\P_q(A_M)-\log\P_0(A_M)-M\big[qd-F_M(q)\big]\Big|\le\abs qM\epsilon_M .
\end{equation}
\emph{Lower bounds for $F_M$.}  Uniformly for $\abs q\le C\log M$ and
$t\in[0,1]$,
\begin{align*}
 F_M(q)&\ge-o(1),\qquad F_M(q)\ge qa-T(\log M-1)-o(1),\\
 F_M(q)&\ge q(a+tb)-(T+t)\log M+g_2(t)-o(1),\qquad g_2(t)=T+t-t\log t.
\end{align*}
The first follows from $U_H\ge0$ for $q\ge0$ and from
$\P_0(U_H\le C)\ge c_0$ (Input~\ref{input:C}(iii)) for $q<0$.  For the third,
let $s=\lfloor tM\rfloor$ (replaced by $M$ if $M-s=1$) and $m=M-s$.
If $m=0$, use the identity wiring, of probability $(M!)^{-T-1}$ and
$U_H=M(a+b)$. If $m\ge2$, the wirings with $s$ common fixed points and a copy of $C_u\square C_{mv}$ on the
other sheets have probability at least $\binom Ms(m!/M!)^{T+1}(m!)^{-T}/m=
1/(s!\,(M!)^T m)$ and $U_H=s(a+b)+ma+O(1)$ by Input~\ref{input:C}(ii).
In both cases Stirling's
formula gives the bound, the rounding costing $O(\abs q/M+\log M/M)$.  The
case $t=0$ is the second bound.

\emph{Upper bound.}  First let $0<d<a+b$.  If $\abs q\le C_*\log M$, then by
\eqref{eq:tri-tilt} $\log\P_q(A_M)\le\log\P_0(A_M)+M\sup_q\Phi_M(q)+o(M)$,
where for $d\le a$, with $K_M=T(\log M-1)$,
\[
 \Phi_M(q)=qd-\max\{0,qa-K_M\}\le K_Md/a=(Td/a)(\log M-1)=D(d)\log M-S(d),
\]
and for $a<d\le a+b$, using the third bound with $t=t_d=(d-a)/b\in(0,1]$,
$\Phi_M(q)=qd-q(a+t_db)+(T+t_d)\log M-g_2(t_d)=D(d)\log M-S(d)$.  If
$q>C_*\log M$, compare with the identity wiring, for which $U_H=M(a+b)$:
$\E_0e^{qU_H}\ge(M!)^{-T-1}e^{qM(a+b)}$, so
$\log\P_q(A_M)\le\log\P_0(A_M)-qM(a+b-d-\epsilon_M)+(T+1)M\log M
\le\log\P_0(A_M)$ for $C_*$ large.  If $q<-C_*\log M$, then
$\E_0e^{qU_H}\ge c_0e^{qC}$ and
$\log\P_q(A_M)\le\log\P_0(A_M)-\abs q(M(d-\epsilon_M)-C)-\log c_0\le
\log\P_0(A_M)$.  Since $D(d)\log M-S(d)\ge0$ for large $M$, every $q$
obeys the upper bound, and so does every mixture $Q$ since
$Q(A_M)\le\sup_q\P_q(A_M)$.  If $d=0$ or $d=a+b$, then $(x,y)=(0,0)$ or
$(1,1)$, the claimed value of $\log\sup_QQ(A_M)$ is $o(M)$ by (a), and the
upper bound is $Q(A_M)\le1$.

\emph{Lower bound.}  For $d\le a$ take $q_*=(T/a)(\log M-1)$.  By
Input~\ref{input:C}(iv) with $f(X)=-TX$,
$F_M(q_*)\to\max_{s}\{T[s+(1-s)\log(1-s)]-Ts\}=0$, so
$q_*d-F_M(q_*)=(Td/a)(\log M-1)-o(1)$.  For $a<d\le a+b$ take
$q_*=b^{-1}(\log M+\log t_d)$, i.e.\ $q_*=q_2+w_*$ with
$w_*=b^{-1}\log t_d\le0$.  Since $w_*U_H=w_*Ma+w_*bMY$, Input~\ref{input:C}(v)
with $f(Y)=w_*bY=Y\log t_d$ gives
\[
 F_M(q_*)=q_*a-T\log M+\max_{0\le t\le1}\{T+t-t\log t+t\log t_d\}+o(1)
 =q_*a-T\log M+T+t_d+o(1),
\]
the maximum being attained at $t=t_d$.  Hence
$q_*d-F_M(q_*)=t_d(\log M+\log t_d)+T\log M-T-t_d-o(1)=D(d)\log M-S(d)-o(1)$.
In both cases $\abs{q_*}=O(\log M)$, and \eqref{eq:tri-tilt} gives
$\log\P_{q_*}(A_M)\ge\log\P_0(A_M)+M[D(d)\log M-S(d)]-o(M)$.

\emph{Relative entropy.}  For every $Q$, the data-processing inequality for
the partition $\{A_M,A_M^c\}$ gives
$D_{\rm KL}(\P_0(\cdot\mid A_M)\Vert Q)\ge-\log Q(A_M)$.  Conversely
\[
 D_{\rm KL}(\P_0(\cdot\mid A_M)\Vert\P_{q_*})=-\log\P_0(A_M)+MF_M(q_*)
 -q_*\E_0[U_H\mid A_M]\le-\log\P_{q_*}(A_M)+2\abs{q_*}M\epsilon_M ,
\]
by (b) and \eqref{eq:tri-tilt}.  This proves (c).

\emph{(d)} If $d\le a$, $Tx+y-D(d)=y(1-Tb/a)$; if $d\ge a$,
$Tx+y-T-(ax+by-a)/b=(a/b-T)(1-x)$.  Since $a>Tb$
(Input~\ref{input:C}(ii)), $(1-Tb/a)y\le(a/b-T)(1-x)$ is equivalent to
$by\le a(1-x)$, i.e.\ to $d\le a$, which gives the minimum formula.  For fixed
$x$ the minimum is largest at $y=x$, and the increasing and decreasing
linear functions of $x$ meet at $x=a/(a+b)$, with value $(a-Tb)/(a+b)$;
every other point of the triangle gives a smaller value.
\end{proof}

\end{document}